\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.95in,centering,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{microtype,tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Yuto Manaka},pdftitle={What a single confidence interval costs in a Bernoulli experiment}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\clamp}{\operatorname{proj}}
\newcommand{\bst}{\beta_z^*}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\definecolor{oce}{RGB}{0,91,102}
\definecolor{rust}{RGB}{158,68,24}
\title[What a single confidence interval costs]{What a single confidence interval costs\\ in a Bernoulli experiment}
\author{Yuto Manaka}
\date{}
\begin{document}
\lefthyphenmin=3
\righthyphenmin=3
\begin{abstract}
How much power must we give up if the values accepted by a family
of tests are to form a single confidence interval?

We consider independent Bernoulli observations under a uniform bound
on the expected sample size. When the budget lies between one and two,
minimax estimation under squared loss determines the probabilities
of taking one observation or two. We ask what tests this experiment
permits when the size is prescribed at each sample length and
unbiasedness is required overall.

We minimize the largest shortfall in power relative to the best
test of each proposed value. At exact conditional size we characterize zero
loss for every mixing probability. When the two lengths are equally likely, we
determine the loss at every level. It vanishes on two disjoint
intervals of levels. At level $1/4$ the least possible loss is
approximately $0.018854$.

For equal mixing, exact conditional size and $0<\alpha\le1/3$,
every finite nonempty set of interior nulls gives a strictly smaller
minimum. Yet the full value
is the supremum over sets of at most four points. We determine
exactly when three suffice.

For arbitrary finite mixtures of sample lengths we give linear
programs with explicit error bounds. These also allow a prescribed
tolerance on the conditional sizes.
\end{abstract}
\maketitle
\section{Introduction}\label{intro}

An inspector measures the breaking strength of each specimen and
records whether it meets a standard. The inspector can afford
$3/2$ measurements on average. To estimate the failure probability
$p$ with the smallest worst-case mean squared error, the inspector
may flip a fair coin to decide whether to test one specimen or two
\cite[Theorem~2.3]{Manaka}. What if the inspector must also report
a confidence interval for $p$?

Suppose that for each proposed value $z$ an analyst chooses the
most powerful unbiased test. The probability of rejecting a true
value must be $\alpha$ conditional on either sample size.
The inspector would like to report precisely the values that these
tests accept. Can the analyst coordinate the random decisions so
that the reported set is always an interval?

Take $\alpha=1/4$ and write $X_i=1$ if specimen $i$ fails the
standard. Suppose the sample length is $L=1$ and the specimen
meets the standard. Conditional on this stopped word,
the optimal rejection probabilities at three proposed values are
\[
\begin{array}{c|ccc}
z&1/4&2/5&3/5\\ \hline
\PP(\text{reject }z\mid L=1,X_1=0)&1/4&5/12&0 .
\end{array}
\]
We derive these values in \secref{fair}. If an interval misses the
middle point it must miss at least one outer point. The displayed
probabilities would require $5/12\le1/4+0$. This contradiction holds
for every dependence structure among the decisions. It leaves open
how much power must be sacrificed, and how far the conditional sizes
must be allowed to move to avoid any sacrifice.

\subsection{Outline}
We begin with the sampling rule. It may stop before sampling or
after the first observation. We bound the expected sample size and
the mean squared error uniformly in $p$. At $z=1/2$ we determine
the resulting power envelope (\thmref{front}) and show how a loss
in power controls the law of the stopped word (\thmref{stable}).
At any interior null, \thmref{asym} gives the envelope for exact
conditional size. For a prescribed tolerance, \thmref{transport}
reduces the problem to a linear program in three variables.

At minimum risk the budget $B=1+q$, $0<q<1$, fixes the probability
$q$ of drawing twice. We keep this experiment fixed as $z$ varies.
\thmref{threshold} gives a criterion for zero loss in a range that
includes $\alpha=0.05$ for $0.1\le q\le0.9$. For equal mixing at
level $1/4$ with exact conditional size, \thmref{global} and
Appendix~\ref{endapp} give two sharp costs.
\[
\begin{array}{lc}
\toprule
\text{Range of the comparison}&\text{Minimum maximum power loss}\\
\midrule
0<z<1,\quad p=1 &(7-2\sqrt{10})/72\ \simeq\ 0.009381\\
0<z<1,\quad 0\le p\le1 &(1817-690\sqrt6)/6728\ \simeq\ 0.018854\\
\bottomrule
\end{array}
\]
Both problems impose unbiasedness at every alternative. They differ
only in where loss is measured. The second lower bound couples the
interval constraints for two different records.

For equal mixing at levels up to $1/3$, we identify entries shared
by all optimizers (\thmref{rigidity}). The cost at level $0.05$
exceeds that at $0.25$. We determine the effect of excluding nulls
near the endpoints (\thmref{trim}) and the least number of nulls
needed to recover the cost as a supremum (\thmref{thm:minimal}).
Theorems~\ref{thm:high}--\ref{thm:gaplower} cover higher levels,
and \secref{mix} treats unequal mixing.

\secref{other} shows why no fixed number of nulls suffices in
general. Requiring one sampling design for all nulls can itself
cost power (\secref{jointdesign}). With more draws, even at one
null the best tests for two alternatives may be incompatible
(\secref{many}). Section~\ref{mesh} gives linear programs with
error bounds for arbitrary finite mixtures of lengths.
Appendix~\ref{app:three} strengthens the bound in
Theorem~\ref{thm:away} by varying the null.

\subsection{Relation to earlier work}
Randomized intervals obtained by inverting optimal tests have a long
history. For a fixed binomial sample size, Blyth and Hutchinson
\cite{BH} tabulated Neyman-shortest unbiased intervals. Geyer and
Meeden \cite[Sections~1.4 and 2.1]{GM} describe different ways to
couple decisions across nulls while preserving their individual
probabilities. Here we ask when \emph{any} coupling of pointwise
optimal tests can return an interval under constraints on the size
at each sample length. Our obstruction applies to every coupling,
including choices that use different random variables for the two ends.

The loss has an equivalent interpretation in terms of the probability
of covering a false value. Integrating this probability over proposed
values gives expected length \cite{Pratt}. For a single Bernoulli
observation, Felix, Garcia and Sousa \cite{FGS} study minimax expected
length. We minimize the largest \emph{excess} probability of covering
a false value relative to the best test of that value. This is a
version of minimum maximum shortcoming \cite[Section~8.6]{LR}. We
vary both the null and the true parameter, use a constrained unbiased
power envelope and require a common interval rule.

On a finite grid, membership in an interval gives a consecutive-ones
vector, with the zero vector allowed for an empty interval
\cite{Dahl}. For binary functions with at most two switches starting
from zero, Buchheim's closed convex hull description
\cite[Theorem~4.2]{Buchheim} bounds positive variation by one.
Applied to the inclusion probability $1-g$, this gives the
variation bound behind Lemma~\ref{variation} up to the choice of
representatives. We give a pointwise construction because changing
inclusion at a single proposed value can affect the supremum loss.

Cox's mixture of two normal experiments \cite[Section~3]{Cox}
illustrates the cost in unconditional power of imposing conditional
size. For two possible sample sizes and simple hypotheses, Berry and
Viele \cite[Theorem~2.1]{BV} use unequal slopes of conditional error
curves to improve power by reallocating size. We bound each deviation
from the overall level and require two-sided unbiasedness overall.
Sample size is ancillary under independent mixing. For the adaptive
competitors in the design problem its law may depend on $p$.

For random sample sizes, He \cite{He} studies minimax estimation
of multinomial probabilities and Jokiel-Rokita \cite{JR} studies
prediction. Molenberghs et al.~\cite{Molen} discuss the possible
failure of minimum variance unbiased estimation. Medin et al.~\cite{Medin}
study adaptive Bernoulli estimation under a sampling budget.
Yilmaz, Moustakides and Wang \cite{YMW} estimate a random parameter
when the alternative is selected. We require an estimate for every
outcome. Jennison and Turnbull \cite{JT} compare
adaptive and nonadaptive group sequential tests, including numerical
efficiency comparisons. Adusumilli \cite{Ad} matches asymptotic
power functions in a Gaussian limit experiment. Our transfer takes
place within the finite Bernoulli model and preserves a prescribed
bound on conditional size deviations at each length.

The companion paper \cite[Theorem~2.3]{Manaka} determines the
sample-size law at minimum risk and studies simulation from a
near-optimal record. We give the two-observation calculation
directly. Here we ask what a deficit in power tells us about the
law of the stopped word, and what it costs to obtain all the tests
from one confidence interval.

\tableofcontents
\clearpage

\section{Sampling and estimation}\label{sampling}
We use the notation of \cite[Section~2]{Manaka} for the experiment.
Let $Y_1,Y_2$ be independent observations with common law $P$.
For an event $A$ of probability $p=P(A)$ the binary marks are
$X_i=\ind_A(Y_i)$. Here we observe only the marks, so our observations
are independent Bernoulli$(p)$ trials $X_1,X_2$, $0\le p\le1$.
Write $S_l=\sum_{i=1}^l X_i$ and $Z_l=2S_l-l$.

A design $D$ uses a random seed $W$ with fixed law $\eta$,
independent of the observations. The sample length
$L\in\{0,1,2\}$ is a stopping time, with the decision to take no
observations made in advance. The record is
$(W,L,X_1,\ldots,X_L)$. We call $X_1\cdots X_L$ the stopped word,
including the empty word. The word determines its length but need
not determine the seed. The estimator $T$ and the rejection
probability $\phi\in[0,1]$ may use the entire record.

The minimax risk of the design is $R(D)=\inf_T\sup_p\E_p(T-p)^2$.
We fix a budget $1<B<2$ and a risk bound $r$ and require
\begin{equation}\label{cost}
\sup_p \E_p L\le B,\qquad \sup_p\E_p(T-p)^2\le r .
\end{equation}
Bias of $T$ is unrestricted. For $0<z<1$, $0<\alpha<1$ and
$\delta\ge0$ the testing requirements are
\begin{equation}\label{size}
\begin{split}
\beta_z(z)&\le\alpha,\qquad \beta_z(p)=\E_p\phi\ge\alpha\quad(p\ne z),\\
|\E_z(\phi\mid L=n)-\alpha|&\le\delta\qquad
                 \text{whenever }\PP_z(L=n)>0 .
\end{split}
\end{equation}
Only the overall test must be unbiased. Each word probability is
a constant times $p^{S_L}(1-p)^{L-S_L}$, the constant being the measure of
the seeds stopping on that word. The same holds with rejection
inserted. Thus $\beta_z$ is quadratic or of lower degree. Continuity
and the minimum at $z$ give
\begin{equation}\label{quadratic}
\beta_z(p)=\alpha+D_z(p-z)^2,\qquad D_z\ge0.
\end{equation}
Consequently maximizing $D_z$ optimizes power simultaneously against
all alternatives for this null.

\subsection{A scalar risk bound}
Let $\lambda$ be the probability of starting. Let $q_i$ be the
probability over the seed of starting and continuing if the first bit
is $i$, so $0\le q_i\le\lambda$. Put
\[
 w=(q_0+q_1)/2,\quad k=(q_1-q_0)/2,\quad b=\lambda+w .
\]
Then $\E_pL=b+(2p-1)k$, and $b+|k|\le B$. Define
\begin{align}
 w_0&=B-1,\qquad w_1=B/2,\qquad
 \pi_B(u)=(1-B+u,B-2u,u),\label{pi}\\
 H(b,w;c)&=\frac{1}{4(1+c)}
 \left(1-\frac b{1+c}+\frac{2w}{(1+c)(2+c)}\right),\label{H}\\
 R_B(u)&=\max_{c\ge0} H(B,u;c)\qquad(w_0\le u\le w_1).\label{RB}
\end{align}
The law $\pi_B(u)$ assigns probabilities to $0,1,2$ in that order.
For independent sampling we draw the length before observing the bits.
In particular, the reference design $D_*$ of \cite[(2.2)]{Manaka}
draws an independent length $L_*$ with law
\[
 \omega=\pi_B(w_0)=(0,2-B,B-1),\qquad
 V_B=R(D_*)=R_B(w_0).
\]
The $r,m,w$ of \cite[(2.2)]{Manaka} are $1,2,w_0$ here.
We use $r$ for the risk bound and $w$ for the average continuation
mass, which may differ from $w_0$.

\begin{lemma}\label{risklemma}
The independent law $\pi_B(u)$ has minimax risk $R_B(u)$, a continuous
strictly increasing function of $u$. The minimum over all sampling
rules is $R_B(w_0)$. When $r\ge R_B(w_0)$, put
\[
 {\bar u}=\max\{u\in[w_0,w_1]: R_B(u)\le r\}.
\]
Every feasible rule satisfies $w\le {\bar u}$ and
\begin{equation}\label{dominance}
 \max(q_0,q_1)\le {\bar u},\qquad
 \lambda+\max(q_0,q_1)\le B .
\end{equation}
At $r=R_B(w_0)$ the stopped word necessarily has the law of the
independent design $\pi_B(w_0)$ for every $p$.
\end{lemma}

\begin{proof}
Use the $\operatorname{Beta}(c/2,c/2)$ prior for $c>0$ and the
equal mixture of the endpoints when $c=0$. Given the seed and word,
the posterior mean is $M_c=(S_L+c/2)/(L+c)$, taking $M_0=1/2$ if
$L=0$. At $c=0$ this formula need only hold on the prior predictive
support. The seed restricts which words are possible and contributes
no further likelihood factor depending on $p$.
For $c>0$ the estimator has the form
$T_l^0=\tfrac12(1+Z_l/(l+c))$ of \cite[Section~3]{Manaka}
at $l=L$. Here $c$ varies with the prior.

Under this symmetric prior the integrated risk of $M_c$ is unchanged
if all bits and the estimate are complemented. Averaging the stopping
rule with its complement replaces both continuation masses by $w$,
giving independent lengths with mean $b$ and mass $w$ at two.
For fixed $n$ the risk is
\[
 \frac{n+(c^2-n)(2p-1)^2}{4(n+c)^2}
\]
with value $(p-1/2)^2$ at $n=c=0$. Using
$\E(2p-1)^2=1/(1+c)$ gives the integrated risk
$\E[c/(L+c)]/[4(1+c)]=H(b,w;c)$ under the averaged law, by continuity
at zero. The posterior squared-loss identity for the original rule
therefore gives, with $\overline{\E}_c$ denoting joint prior expectation,
\begin{equation}\label{residual}
 r\ \ge\ H(B,w;c)+\frac{B-b}{4(1+c)^2}+\overline{\E}_c(T-M_c)^2 .
\end{equation}

There is also a finite prior certificate for \eqref{residual}.
For $c>0$ take the two equally likely points
$p_\pm=(1\pm1/\sqrt{1+c})/2$. The first three moments agree with
those of the beta prior by symmetry and the second moment identity.
Since the likelihood of each word has degree at most two, the
posterior mean is unchanged. For its average risk, complementing
again gives the same value and the averaged length law uses only
the first two moments. One can equivalently complete the square at
each word. These arguments allow random estimates and intervals on
a common seed. Conditional on a possible word, replacing the estimate
by its mean reduces risk by the conditional variance without changing
any test. Finite risk at $p=1/2$ gives finite second moments on all
possible words. Unused words may be assigned constant reports.

For an independent length distribution the maximum over $c$ exists
since the integrated risk tends to zero at infinity and is positive
somewhere. For $c>0$,
\[
 4(1+c)^2\partial_c H(b,w;c)
   =\E\frac{L-c^2}{(L+c)^2}.
\]
At the reference law, setting this expression to zero gives
\cite[(2.3)]{Manaka}. At a positive maximizer the risk is constant in
$p$. At a zero maximizer the right derivative gives
$\E[1/L\,;\,L>0]\le\PP(L=0)$. The sample mean on positive lengths
and $1/2$ otherwise then have worst risk $\PP(L=0)/4$ at the endpoints.
Both cases attain the lower bound. The slope of $H(B,u;c)$ in $u$ is
$1/[2(1+c)^2(2+c)]\in(0,1/4]$. Evaluating at the smaller argument's
maximizer gives strict increase, and the common slope bound gives
continuity.

If $w\ge w_0$, \eqref{residual} bounds risk below by $R_B(w)$.
If $w<w_0$, then $b\le1+w$. Even $H(1+w,w;c)$ is at least
$H(B,w_0;c)$ since replacing one observation by two decreases
$c/(L+c)$ for $c>0$. The inequality is strict at the maximizer for
$w_0$, which is positive because $\pi_B(w_0)$ has no mass at zero.
This proves the minimum and $w\le {\bar u}$.

Write $U={\bar u}-w$ and $v=B-b\ge |k|$. If $r=R_B({\bar u})$, take a maximizer
$c_*$ at ${\bar u}$ in \eqref{residual} to obtain
\begin{equation}\label{active}
 |k|\le v,\qquad
 v+4(1+c_*)^2\overline{\E}_{c_*}(T-M_{c_*})^2\le\frac{2U}{2+c_*}\le U .
\end{equation}
Otherwise ${\bar u}=B/2$ and $|k|\le\min(v,\lambda-w)=\min(v,2U-v)\le U$.
Thus $w+|k|\le {\bar u}$, proving \eqref{dominance} by the budget constraint.
At the minimum we have $w=w_0$, so \eqref{active} forces $b=B,k=0$,
as claimed.
\end{proof}

\begin{remark}\label{umvu}
At minimum risk the experiment has random length and admits no
uniformly minimum variance unbiased estimator of $p$. Indeed, for
$\mu=\E L$, each $t+(S_L-tL)/\mu$ with fixed $t$ is unbiased and
attains the information bound $p(1-p)/\mu$ at $p=t$ in the interior.
The score $(S_L-Lp)/[p(1-p)]$ and equality in Cauchy--Schwarz would
force a uniformly optimal estimate to equal $p+(S_L-pL)/\mu$ for each
interior $p$. Two distinct values on the common support would force
$L=\mu$ almost surely. This explains the separate roles of a risk
criterion for the estimate and unbiasedness of the test.
\end{remark}

\section{Power under a risk constraint}\label{power}
\subsection{A central null with arbitrary tolerance}
For the rest of the paper assume $r\ge R_B(w_0)$ when the risk
constraint is in force. Set $m=\min(\alpha,1-\alpha)$ and
\[
 F(u)=\min\{m,\ u/2,\ m\,u+\delta\min(u,1-u)\}\qquad(0\le u\le1).
\]

\begin{theorem}\label{front}
For $z=1/2$ the largest power under \eqref{cost}--\eqref{size} is
\begin{equation}\label{envelope}
 \beta_{1/2}^*(p)=\alpha+F({\bar u})(2p-1)^2 .
\end{equation}
The independent design $\pi_B({\bar u})$ works for every $\alpha$ and
$\delta$. For fixed $\delta$ its tests can be realized by one randomized
$P$-value, uniform under the null.
\end{theorem}

\begin{proof}
If $w=0$, power is constant. Otherwise write $t$ for the conditional
size at two and $a=(\alpha-wt)/(1-w)$ for the size on shorter samples.
Both lie in $[0,1]$ within $\delta$ of $\alpha$. Equivalently, with
$\rho=\delta\min(1,(1-w)/w)$,
\[
 H_0=\max\{0,(\alpha+w-1)/w,\alpha-\rho\}\le t\le
 H_1=\min\{1,\alpha/w,\alpha+\rho\}.
\]
At the central null a two-bit word is equally likely to be a match or
a mismatch, even under adaptive sampling, since the second bit is fresh.
Let $x$ and $y$ denote the two conditional rejection probabilities.
Then $t=(x+y)/2$. The quadratic coefficient comes solely from two-bit
words. Expanding their likelihoods gives
\[
 D_{1/2}/4=\E_{1/2}[\ind_{\{L=2\}}\phi(2\ind_{\{X_1=X_2\}}-1)]
           =w(x-y)/2\le w\min(t,1-t).
\]
Projecting $1/2$ onto $[H_0,H_1]$ maximizes the last expression, giving
$w\min(1/2,H_1,1-H_0)=F(w)$. The minimum of the four affine functions
$m,u/2,(m+\delta)u,\delta+(m-\delta)u$ is concave and nondecreasing.
Indeed if $\delta>m$, the last line stays above $m$. Thus $F(w)\le F({\bar u})$.

Use $w={\bar u}$ in this allocation. On independent lengths reject with
probability $a$ at both shorter lengths and use $x=\min(1,2t)$,
$y=\max(0,2t-1)$ at two. Complement symmetry cancels the linear term
about $1/2$. The estimator of Lemma~\ref{risklemma} can be used on
the same record. As $\alpha$ varies from zero to one, $H_0,H_1$ and
the projected $t$ are continuous piecewise affine with slopes in
$[0,1/w]$. Thus $a,x,y$ are continuous nondecreasing, each with
end values zero and one. For the realized word, write $g(\alpha)$ for
its rejection probability. With an independent uniform $V$ on $(0,1)$,
the value $\inf\{\alpha:g(\alpha)\ge V\}$ has exactly the required
rejection events and null distribution.
\end{proof}

\begin{example}\label{ex}
Take $B=3/2$, $\alpha=1/4$, $z=1/2$ and $p=3/4$. The two extreme
choices for ${\bar u}$ give the following powers.
\[
\begin{array}{ccccc}
\toprule
\text{Probabilities of }0,1,2&R_B({\bar u})&\delta=0&\delta=1/8&\delta\ge1/4\\
\midrule
(0,1/2,1/2)&0.05232347\ldots&9/32&19/64&5/16\\
(1/4,0,3/4)&(2-\sqrt3)/4&19/64&39/128&5/16\\
\bottomrule
\end{array}
\]
The power $19/64$ can be obtained by allowing a conditional deviation
of $1/8$ while keeping optimal estimation. With exact conditional
size it requires the second row's larger risk. For a fixed two-sample
probability $u\in(0,1)$ the least deviation that attains unrestricted
power at this null is
$[\min(m,u/2)-m\,u]/\min(u,1-u)$.
\end{example}

\subsection{How power determines the sampling law}
Let $P_p$ and $P_p^{\bar u}$ denote the distributions of the stopped word
under a feasible rule and under $\pi_B({\bar u})$, respectively. Total variation
is the supremum over events, here half the sum of the absolute
mass differences. We compare words prior
to any reconstruction, and omit the external seed.

\begin{theorem}\label{stable}
If the left slope $s=F'_-({\bar u})$ is positive, then
\begin{equation}\label{tv}
 \sup_p\|P_p-P_p^{\bar u}\|_{\TV}
 \le \frac{2}{s}\left(F({\bar u})-\frac{D_{1/2}}4\right).
\end{equation}
The coefficient is best possible when ${\bar u}>w_0$. If $s=0$ and ${\bar u}>w_0$,
distinct stopped-word laws achieve optimal power. For $s>0$,
equality of power with the envelope at any single alternative
forces the stopped-word law of $\pi_B({\bar u})$ for every $p$, even
with slack in the risk constraint. If the risk bound binds at ${\bar u}$
and $c_*>0$, this equality also forces $T=M_{c_*}$ almost surely
for every $p$.
\end{theorem}

\begin{proof}
Recall $U={\bar u}-w$, $v=B-b$, and $|k|\le U$ from Lemma~\ref{risklemma}.
Also $2U-v=\lambda-w+2{\bar u}-B$. For $r=R_B({\bar u})$ we have
$2U-v\ge U$ by \eqref{active}, and otherwise $2U-v=\lambda-w\ge|k|$.
Write $p_i=\PP_p(X_1=i)$. Subtracting the reference masses from the
actual masses gives
\[
\begin{array}{c|c}
\text{word}&\text{difference}\\\hline
\varnothing&v-U\\
i&p_i[2U-v-(2i-1)k]\ge0\\
ij&p_i p_j[-U+(2i-1)k]\le0 .
\end{array}
\]
Summing positive parts and maximizing in $p$ gives
$2U-v+|k|+(v-U)_+\le 2U$, since $|k|\le\min(v,U)$.
Concavity gives $F({\bar u})-D_{1/2}/4\ge F({\bar u})-F(w)\ge sU$.
For sharpness use $\pi_B({\bar u}-\varepsilon)$ on the adjacent affine piece
with its optimal test. The variation is $2\varepsilon$ and the
shortfall $s\varepsilon$. The same argument on a flat piece gives
nonuniqueness. In the last assertion $U=0$ and \eqref{active} forces
zero posterior residual. The positive beta prior gives positive
predictive mass to every possible word and the seed law given the
word is independent of $p$.
\end{proof}

\subsection{An arbitrary null with exact conditional size}
By interchanging successes and failures take $0<z\le1/2$, and write
$h=1-z$. For $u\in[w_0,{\bar u}]$ define
\begin{align}
 K(u)&=\min\{u,\alpha B/(2z),\alpha u/z^2\},\nonumber\\
 G(u)&=
 \begin{cases}
 \min\{\alpha u+(1-2z)K(u),(1-\alpha)(B-u)\},&\alpha\le1/2,\\
 (1-\alpha)(B-u)\ \wedge\ (1-\alpha)hu/z\
       \wedge\ (2h-1+\alpha)u,&\alpha>1/2,
 \end{cases}\label{G}
\end{align}
where $\wedge$ denotes minimum.

\begin{theorem}\label{asym}
For $\delta=0$ the greatest $h^2D_z$ is $\max_{w_0\le u\le {\bar u}}G(u)$.
It is attained by the independent law $\pi_B(u)$ at the following
choice. Write $\clamp$ for projection onto $[w_0,{\bar u}]$.
\[
 u=
 \begin{cases}
 {\bar u},&\alpha\le z,\\
 \clamp((1-\alpha)B/(2h)),&z<\alpha\le1/2,\\
 \clamp(mB/[m+\min(2h-m,mh/z)]),&\alpha>1/2 .
 \end{cases}
\]
\end{theorem}

\begin{proof}
Set $w_z=hq_0+zq_1$. For $\alpha\le1/2$ consider rejection with
conditional probability $t=\alpha$ under the null. For $\alpha>1/2$
consider acceptance with $t=1-\alpha$. Let $A,J,C,E$ be the seed
probabilities of stopping and taking this action on $0,1,00,11$,
respectively. Let $M$ be the average of the analogous probabilities
on $01,10$. For example $0\le J\le\lambda-q_1$ and $0\le M\le w$.
Conditional size and zero derivative at $z$ give
\begin{equation}\label{lin}
\begin{split}
 hA+zJ&=t(\lambda-w_z),\qquad
 h^2 C+2zhM+z^2E=t w_z,\\
 J&=t(\lambda+w_z)-2zE-2hM .
\end{split}
\end{equation}
The last identity follows by eliminating $A,C$ from the derivative
of the action probability. Put $u=\max(w_0,q_0,q_1)$. By
\eqref{dominance}, $u\le {\bar u}$ and $\lambda\le B-u$.

For rejection,
\[
 h^2D_z=\alpha w_z+(1-2z)E-2hM=J+E-\alpha\lambda .
\]
The constraints $E\le q_1$, $J,C\ge0$ imply $E\le K(u)$.
Also $J+E\le\lambda$, giving the first bound in \eqref{G}.
For acceptance the signs reverse, so
\[
 h^2D_z=m\lambda-J-E=-mw_z-(1-2z)E+2hM .
\]
This is at most $m(B-u)$. From $C\ge0$ it is at most
$mh w_z/z-hE$. From $M\le w$ it is bounded by
$(h-mh)q_0+(h-mz)q_1\le(2h-m)u$.

For attainment fix any $u\in[w_0,{\bar u}]$, put $\lambda=B-u$,
$l=B-2u$ and $q_0=q_1=u$. Assign the action probability $t$ to
the empty word. Choose
\[
\begin{array}{c|cc}
 & E & M\\ \hline
\alpha\le1/2&K(u)&(\alpha B-2zE-l)_+/(2h)\\
\alpha>1/2&0&\min\{u,mB/(2h),mu/(2zh)\}.
\end{array}
\]
Recover $J,A,C$ by \eqref{lin}. Divide the one-bit weights by $l$
and the two-bit weights by $u$, using $M$ for either mixed word.
Omit zero-mass rows. Substitution gives exactly $G(u)$.

We check feasibility. In the rejection case with $\alpha\le z$,
$\alpha B-2zE$ lies in $[0,\alpha l]$ since the three candidates for $E$ give respectively
$\alpha l+2u(\alpha-z)$, zero and $\alpha l-2\alpha uh/z$
for this difference, and the largest is selected.
Hence $M=0$. If $z<\alpha\le1/2$, then $E=u$ and $0\le J\le l$,
$M\le u$ since $\alpha B-l\le 2u$. In both cases
$0\le\alpha l-zJ\le hl$. With $M=0$, the possible values of $h^2 C$
are $(\alpha-z^2)u$, $\alpha(u-zB/2)$ and zero, all in $[0,h^2u]$
when selected. Indeed $E\le\alpha u/z^2$ ensures nonnegativity,
$\alpha\le z^2+h^2$, and $B\ge2u$ gives the second upper bound.
If $M>0$ the upper bound still holds, and
$h^2C=[\alpha(1-2z)+z^2]u+(1-\alpha)zl\ge0$.

In the acceptance case the three choices for $M$ give respectively
$J=ml-2(h-m)u$, $0$, or $ml-m(1-2z)u/z$. Thus $0\le J\le ml$
and $0\le A\le l$. The corresponding $h^2C$ are
$(m-2zh)u$, $m(u-zB)$, or zero. The choice of $M$ guarantees
nonnegativity, and $m\le1/2\le h^2+2zh$ and $B\ge2u$ give the
upper bound $h^2u$.

Finally for $\alpha\le z$ the increasing expression in the first
line of \eqref{G} is at most $(1-\alpha)u\le(1-\alpha)(B-u)$.
For $z<\alpha\le1/2$ it is $(\alpha+1-2z)u$. Intersecting the
increasing and decreasing lines in each remaining case and projecting
gives the displayed choices.
\end{proof}

\begin{remark}\label{rm:sim}
A simulation that changes the sample size can preserve unconditional
power while changing the conditional sizes. The bounds above use the
actual stopping events of each competitor. Only after these bounds
are proved do we use independent sampling for attainment.
\end{remark}

\subsection{Every interior null and tolerance}\label{offcenter}

The following reduction retains the full power function at one fixed
null. It requires neither symmetry of that null nor a zero tolerance.
As before take $0<z\le 1/2$, $h=1-z$. Put
$a_-=\max(0,\alpha-\delta)$ and $H=\min(1,\alpha+\delta)$.

\begin{theorem}\label{transport}
For every feasible adaptive procedure at $z$, the independent law
$\pi_B(u)$ with $u=\max(w_0,q_0,q_1)$ admits a feasible procedure
with exactly the same power function. In particular the maximum of
$D_z$ is the maximum of $D$ over the following polytope in
$(u,x,D)$. Use the abbreviations
\[
 \lambda=B-u,\qquad g=B-2u,\qquad
 X=x+z^2D,\quad Y=x+h^2D,\quad Z=x-zhD .
\]
Impose
\begin{align}
 &w_0\le u\le {\bar u},\quad D\ge0,\quad Y\le\lambda,
       \quad a_-\lambda\le x\le H\lambda,\quad
       a_-(1-\lambda)\le\alpha-x\le H(1-\lambda),\label{offbase}\\
 &\max\{0,Y-u,X+Y-2u\}\le 2Z,\label{offpair}\\
 &\max\{z(Y-u),x+zhD-u\}\le\min\{Hg,x-a_-u\},\label{offlow}\\
 &\max\{a_-g,x-Hu\}\le
   \min\{2hZ-(h-z)(Y-u)_+,\ 2zZ+(h-z)\min(X,g)\}.\label{offhigh}
\end{align}
Thus at most $\binom{23}{3}=1771$ triples of bounding planes suffice,
including when some conditional rows are absent.
\end{theorem}

\begin{proof}
First consider the independent experiment. Here $x$ is the joint
probability of starting and rejecting at the null, so the joint
probability of rejection on the empty word is $\alpha-x$.
Use $A,J,C,M,E$ as in \eqref{lin}, for rejection.
Comparing coefficients in the Bernstein basis of degree two gives
\begin{equation}\label{offcoeff}
 A+C=X,\qquad J+E=Y,\qquad A+J+2M=2Z.
\end{equation}
Indeed the nonempty contribution to power is $x+D(p-z)^2$.
The one-bit weights $A,J$ must lie in
\[
 [(X-u)_+,\min(X,g)]\times[(Y-u)_+,\min(Y,g)],
 \qquad A+J\le 2Z .
\]
The omitted inequality $A+J\ge 2Z-2u$ follows from
$X+Y=2Z+D$. The box is nonempty by \eqref{offbase} and
$0\le X\le Y$. Its lower corner meets the sum constraint exactly
when \eqref{offpair} holds.

Write $T=hA+zJ$. The attainable values form an interval, since
the domain is convex. The minimum is
$\max\{0,z(Y-u),x+zhD-u\}$ at the lower corner. For the maximum put
$a_+=\min(X,g)$, $j_+=\min(Y,g)$ and $j_-=(Y-u)_+$.
Increase $A$ first and then $J$, since $h\ge z$. This gives
\[
 \min\{h a_++zj_+,\ 2hZ-(h-z)j_-,\ 2zZ+(h-z)a_+\}.
\]
In fact the maximizing pair is
$A=\min(a_+,2Z-j_-)$, $J=\min(j_+,2Z-A)$.
The size constraints require
\[
 \max\{a_-g,x-Hu\}\le T\le\min\{Hg,x-a_-u\},
\]
an interval nonempty by \eqref{offbase}. Its lower end is at most
$\min(x,g)\le h a_++zj_+$, and its upper end is nonnegative.
Thus intersection is exactly \eqref{offlow}--\eqref{offhigh}.
Interpolate between the two corners giving the extremes of $T$,
use \eqref{offcoeff} to recover the remaining weights, and divide
by the corresponding design masses, skipping zero masses.
Lemma~\ref{risklemma} supplies an estimator.

Now start with an adaptive competitor. By \eqref{dominance},
$u\le {\bar u}$ and its starting probability is at most $B-u$.
If necessary transfer a fraction of the empty-word mass to a single
observation, ignoring its value and retaining the original decision.
This keeps power unchanged and makes the new conditional size at
length one a convex combination of admissible sizes. When an original
length is absent, its weight in this combination is zero. This intermediate step need only preserve the testing
constraints. The resulting starting probability is $\lambda=B-u$.

Keep the notation for the adaptive rejection weights and use
$w_z=hq_0+zq_1$. Then \eqref{offcoeff} holds again, with
$0\le C\le q_0$, $0\le E\le q_1$,
$A\le\lambda-q_0$, $J\le\lambda-q_1$.
In particular $Y\le\lambda$ and $A+J\le2Z$,
$A\ge(X-u)_+$, $J\ge(Y-u)_+$, proving \eqref{offpair}.
The two nonempty conditional sizes give
\[
 a_-(\lambda-w_z)\le T\le H(\lambda-w_z),\qquad
 a_-w_z\le y:=x-T\le Hw_z .
\]
This proves the remaining parts of \eqref{offbase}.

For \eqref{offlow}, $x+zhD=hX+zY=T+hC+zE\le T+w_z$.
Using each upper bound on $T$ and $w_z\le u$ gives
$x+zhD-u\le\min(Hg,x-a_-u)$.
Also $z(Y-u)\le zg$. From $Y=x+y+(1-2z)E-2hM$,
\[
 z(Y-u)\le z(x+y)-2z^2u.
\]
If $H<z$, use $x\le H\lambda$ and $y\le Hu$ to bound
this by $zHg+2z(H-z)u\le Hg$. For $H\ge z$ use $zg$.
If $a_-<z$, use $y\le x$ and $x\ge a_-u$ to bound it by
$x-a_-u+2z(a_--z)u\le x-a_-u$. For $a_-\ge z$ use $zg\le x-a_-u$.

Finally, $T\ge\max(a_-g,x-Hu)$ and
\[
 T\le2hZ-(h-z)(Y-u)_+,\qquad T\le2zZ+(h-z)X .
\]
It remains to bound each of $K=a_-g,x-Hu$ by $2zZ+(h-z)g$.
Pair $K$ with $P=a_-,H$, respectively. In both cases
$K\le Pg$ and $T\ge K+P(u-w_z)$.
If $P\le h$, then $K\le hg$ and $K\le2hZ$, so
$K=(z/h)K+((h-z)/h)K\le2zZ+(h-z)g$.
If $P>h$, use $A\le g+u-q_0$ to obtain
\[
 K\le2zZ+(h-z)g+(h-z)(u-q_0)-P(u-w_z).
\]
The last two terms sum to at most zero since
$u-w_z\ge h(u-q_0)$ and $Ph\ge h^2\ge h-z$.
This proves \eqref{offhigh}.

After expansion the four lines contain respectively $8,3,4,8$ affine
inequalities. The feasible region is bounded since $Y\le\lambda$
and $h>0$. A constant test makes it nonempty. At a vertex the active
normals span three dimensions, even for a lower-dimensional polytope.
Solving the independent triples and keeping feasible solutions
therefore gives the optimum.
\end{proof}

\begin{remark}\label{rm:power}
An unconstrained simulation of the shorter record can change
the realized length, which may alter the size within each stratum.
The construction preserves the power curve and the prescribed
tolerance. The individual conditional sizes can change. The mass
$u$ at length two depends only on the sampling scheme and the budget. Thus for
any collection of separate tests on a common design one can use
the same independent length law. This conclusion concerns the
individual testing problems. It does not preserve an interval
coupling across nulls.
\end{remark}

\section{One interval for a continuum of nulls}\label{invert}
Fix $q\in(0,1)$ and put $f=1-q$. Draw $L=1,2$ with probabilities
$f,q$ independently of the observations. This is the experiment forced
by $B=1+q$ and $r=V_B$. In the notation of Section~\ref{sampling},
$q=w_0=\omega_2$ and $f=\omega_1$. Indeed, the seed given a stopped word is
obtained by restricting its law to the seeds that stop on that word
and normalizing. This kernel is independent of $p$ and preserves $L$.
Thus even the extra seed information in a risk-optimal adaptive
implementation cannot change the comparisons that follow.

Let $\bst(p)$ be the maximum in \eqref{size} for this fixed design,
with $z$ considered separately. It exists by compactness of the
finite table and \eqref{quadratic}. A randomized interval $I$ may have
open or closed ends and may be empty or a singleton. Membership must
be jointly Borel measurable in record, auxiliary randomness and $z$.
We require \eqref{size} at every $z\in(0,1)$ for rejection by
nonmembership, writing $\beta^I_z(p)=\PP_p(z\notin I)$. Thus
coverage at each interior truth is $1-\alpha$ overall. We impose no
test at the boundary nulls. The values $p=0,1$ are always allowed as
alternatives. Define
\begin{equation}\label{loss}
 \ell_z=\bst(1)-\beta^I_z(1),\qquad
 R_1(I)=\sup_{0<z<1}\ell_z,\qquad
 R_{\rm all}(I)=\sup_{\substack{0<z<1\\0\le p\le1}}
   \{\bst(p)-\beta^I_z(p)\}.
\end{equation}
The last supremum in $p$ needs only the endpoints by \eqref{quadratic}.

\subsection{The five conditional probabilities}
In this section and below the letters $a,b,c,d,e$ denote rejection
probabilities given the records $0,1,00,\{01,10\},11$, respectively,
as functions of $z$. The two mixed orders have equal probability, so
$d$ is their average. For an interval rule this average is itself
realizable by choosing either order with a fair coin before forming
the interval. The same averaging applies to all auxiliary randomness.
Let $h=1-z$. If $s$ denotes the joint null rejection mass shifted from
one observation to two, the equations are
\begin{align}
 ha+zb&=\alpha-s/f,\qquad h^2c+2zhd+z^2e=\alpha+s/q,\label{rows}\\
 fb&=(1+q)\alpha+s-2qze-2qhd,\label{brow}\\
 h^2D_z&=q\alpha+s+q(1-2z)e-2qhd,\qquad D_z=q(c+e-2d).\label{Drow}
\end{align}
Here \eqref{brow} follows from zero derivative, as in \eqref{lin}.
Conversely \eqref{rows}--\eqref{brow} with entries in $[0,1]$,
$D_z\ge0$ and $|s|\le\tau:=\min(q,f)\delta$ suffice. The shift can
vary with $z$. It is a joint mass, so the two conditional deviations
are $-s/f$ and $s/q$.

\begin{lemma}[Interval marginals]\label{variation}
For any fixed record the exclusion probabilities $g$ of a random
interval satisfy
\begin{equation}\label{three}
 g(y)\le g(x)+g(z)\qquad (x<y<z).
\end{equation}
More generally a function $g:[0,1]\to[0,1]$ is realizable as such
probabilities if and only if its downward variation
\[
 V^-(t)=\sup_{0=t_0<\cdots<t_n=t}
       \sum_{i=1}^n(g(t_{i-1})-g(t_i))_+
\]
satisfies $V^-(1)\le g(0)$, with $V^-(0)=0$.
\end{lemma}
\begin{proof}
For each realized interval, exclusion at the middle implies exclusion
at an outer point. Its exclusion indicator can fall at most once and
only if it starts at one. Average the partition inequalities using
convexity of the positive part to obtain necessity.

Conversely let $V^+$ denote upward variation. Telescoping shows that
$V^+=g-g(0)+V^-$ is finite. For a uniform $V$ on $[0,1)$ set
\begin{equation}\label{coupling}
 I(V)=\{z:g(0)-V^-(z)\le V<1-V^+(z)\}.
\end{equation}
Both bounds are nonincreasing. They lie in $[0,1]$ in the indicated
order because $0\le g\le1$ and $V^-\le g(0)$. The first inequality
defines a right ray and the second a left ray within $[0,1]$. Their
intersection has membership probability $1-g(z)$. Monotonicity gives
Borel bounds, including at jumps. Each ray endpoint can be found
measurably by testing the rationals and the two domain endpoints,
then evaluating the inequality at the resulting boundary to decide
inclusion. The construction requires no continuity convention at jumps.
\end{proof}

\subsection{The threshold for simultaneous optimality}
\begin{theorem}\label{threshold}
Suppose $0<\alpha\le\min(q,f)/2$. A single randomized interval
attains $\bst(p)$ for all $z\in(0,1)$ and $p\in[0,1]$ if and only if
\begin{equation}\label{crit}
 \delta\ge\delta_{\rm inv}:=\frac{f\alpha}{\min(q,f)} .
\end{equation}
Above or at this threshold one uniform variate gives nested intervals
for all smaller positive levels with the same tolerance. Below the
threshold even $\inf_I R_1(I)$ is strictly positive.
\end{theorem}

\begin{proof}
\emph{Construction.} Assume $\tau\ge f\alpha$. For $0<z\le1/2$
take $a=d=0$ and use
\begin{equation}\label{good}
\begin{array}{c|ccc}
 & b&c&e\\ \hline
z\le\alpha/q& 2(\alpha-qz)/[f(1+z)]&
 (\alpha/q+z^2)/(1-z^2)&1\\[2pt]
\alpha/q\le z\le1/2 &0&\alpha/(qh)&\alpha/(qz).
\end{array}
\end{equation}
Reflect for $z>1/2$ by replacing $z$ by $1-z$ and interchanging
$a,b$ and $c,e$. The two rows agree at the join. The bounds
$2\alpha\le f$ and $\alpha/q\le1/2$ keep all entries in $[0,1]$.
The equations give $s=f\alpha-2z(\alpha-qz)/(1+z)$ on the first
piece and $s=f\alpha$ on the second. On the first,
$s\ge-f\alpha$ follows from
$f\alpha-q\alpha z+qz^2\ge f\alpha-q\alpha^2/4>0$.
In particular the rows are feasible and $D_z\ge0$.

To verify optimality on the first piece, $a\ge0$ in \eqref{rows},
\eqref{brow} and $e\le1$ imply
\[
 s\le f\alpha-\frac{2z(\alpha-qz)}{1+z}
               +\frac{2qzh}{1+z}d .
\]
Substitution in \eqref{Drow} leaves coefficient $-2qh/(1+z)$ on
$d$ and a nonnegative coefficient on $e$. The row attains the bound.
On the second piece use $s\le f\alpha$ and
$2qze\le(1+q)\alpha+s$ in \eqref{Drow}. Again equality holds.
For each record the rejection function is monotone in $z$ and
nondecreasing in $\alpha$, including across the joins. Accepting
where the function is below one common uniform variate gives an
interval, shrinking as $\alpha$ increases.

\emph{Obstruction.} Suppose $\tau<f\alpha$. Define
\[
 A=\alpha-\tau/f,\quad C=\alpha+\tau/q,\quad
 M=(1+q)\alpha+\tau=fA+2qC,
\]
\[
 u=M/(2q),\quad v=1-u,\quad w_*=\sqrt C .
\]
We have $A>0$, $M<2\alpha\le\min(f,q)$, $C<\alpha/q\le1/2$ and
$u<1/2$. At a left-half null for which $s=\tau,d=0,e=1$ is
feasible, this choice is optimal by \eqref{Drow}. For any competitor,
with $\eta=\tau-s\ge0$, its loss is
\begin{equation}\label{cert}
 \ell_z=\eta+q(1-2z)(1-e)+2qhd.
\end{equation}
The choice is feasible near zero, since $(a,b,c)\to(A,M/f,C)$
with all three limits interior. In particular, writing $R=R_1(I)$,
\[
 \limsup_{z\downarrow0}a(z)\le A+R/f,\qquad
 \limsup_{z\downarrow0}c(z)\le C .
\]
We use two different records according to which of $b,c$ reaches
zero first under the proposed pointwise rule.

\smallskip
\noindent\emph{Case $u\le w_*$.}
At $z=u$ the optimal row is $(A/v,0,(C-u^2)/v^2,0,1)$.
It is feasible since $A\le v$ and $u^2\le C\le u^2+v^2$.
Eliminating $e$ gives
\[
 2u\ell_u=\eta+(1-2u)fb(u)+2qv d(u).
\]
Thus $b(u)\le 2uR/[f(1-2u)]$ and
$a(u)\ge[A-2u^2R/(f(1-2u))]/v$. Reflection gives
$a(v)\le2v^2R/[fu(1-2u)]$, since reflection transfers the endpoint
loss at $v$ to a loss larger by $v^2/u^2$ at $u$.
Apply \eqref{three} to $a$ at $0+,u,v$ by taking a limit. Rearranging,
\begin{equation}\label{lb1}
 R\ge \frac{(f\alpha-\tau)u^2(1-2u)}
              {uv(1-2u)+2u^3+2v^3}>0.
\end{equation}

\smallskip
\noindent\emph{Case $u>w_*$.}
Here $C<1/4$. At $z=C$ and $z=w_*$ the optimal triples $(a,b,c)$
with $s=\tau,d=0,e=1$ are respectively
\[
 (A,A,C/(1-C)),\qquad (M/f,(M-2qw_*)/f,0).
\]
The entries lie in $[0,1]$ by $2qw_*<M<f$. With
$c^*(z)=(C-z^2)/h^2$ at these points,
\[
 qh^2(c-c^*)=-\eta+qz^2(1-e)-2qzhd
       \ \in\ [-R,\ z^2R/(1-2z)]
\]
by \eqref{cert}. Applying \eqref{three} to $c$ at $0+,C,w_*$ gives
\begin{equation}\label{lb2}
 R\ge
 \frac{q C^2/(1-C)}{(1-C)^{-2}+C/[(1-2w_*)(1-w_*)^2]}>0 .
\end{equation}
All limits use interior nulls. This proves necessity and the positive
lower bounds.
\end{proof}

For example, if $q=1/4$ and $\alpha=0.05$, then
$\delta_{\rm inv}=0.15$. At the central null the attaining rule uses
conditional sizes zero and $0.20$, while the overall size remains
$0.05$. The second obstruction in the proof is needed for some small
$q$, for instance $q=0.05$, $\alpha=0.025$ and $\delta=0$.

\subsection{The approach to the tolerance threshold}\label{slack}
Let $R(\delta)$ be the infimum of $R_{\rm all}$ over intervals with
the prescribed tolerance, still with independent sampling. Both
the feasible class and its pointwise comparator vary with $\delta$.
Set
\[
 x=f\alpha-\tau,\qquad C=(\alpha-x)/q,\qquad
 M=2\alpha-x=x+2qC,\qquad u=M/(2q).
\]
Here $x$ is the joint mass $fA$ of the preceding proof.

\begin{theorem}\label{tolerance-rate}
Assume $0<2\alpha\le\min(q,f)$ and $0\le\delta<\delta_{\rm inv}$.
Then
\[
 R(\delta)\le
 \min\left\{\frac{x(1-2C)}{2C},\,q(1-\sqrt{2C})^2\right\}.
\]
If $u^2\le C$ and $x\le 2f\alpha^2/(1+\alpha)$, then
\[
 R(\delta)\ge
 \frac{(1-\alpha)x(1-2u)}
 {(1-u)(1+\alpha)(1-2u)+2u(1-\alpha)} .
\]
For fixed $q,\alpha$, as $\delta$ increases to the threshold,
\[
 R(\delta)=\Theta(x)\quad(2\alpha<q),\qquad
 R(\delta)\sim x^2/q\quad(2\alpha=q).
\]
\end{theorem}
\begin{proof}
Take $d=0$. For $0<z\le C$ use $e=1$ and
\[
\begin{aligned}
 a&=\left(\frac{x-z(M-2qz)}{fh}\right)_+,&
 b&=\min\left\{\frac{M-2qz}{f},\frac{2(\alpha-qz)}{f(1+z)}\right\},\\
 c&=\min\left\{\frac{C-z^2}{h^2},\frac{\alpha/q+z^2}{1-z^2}\right\}.&&
\end{aligned}
\]
For $C<z\le1/2$ use $a=b=x/f$, $c=C/h$, $e=C/z$.
Reflect on the right. On the first part, if $z(M-2qz)\le x$,
both minima choose the first term and $s=\tau$. In this case
$a\le x/f$, $b\le M/f<1$, and $0\le c\le C/(1-C)$.
Otherwise both choose the second term, giving the first line of
\eqref{good}. Here $0\le s=f\alpha-2z(\alpha-qz)/(1+z)\le\tau$,
since $2z(\alpha-qz)\le\alpha^2/(2q)\le f\alpha$.
On the last part $s=\tau$. Substitution verifies the equations,
and all entries have the required bounds.

Up to $C$ the first column is the positive part of
$x/f-2qz(C-z)/(fh)$, decreasing and then increasing with its minimum
at $1-\sqrt{1-C}$. The column $b$ decreases and $c$ increases,
since both functions in its minimum increase there. The pieces
join at $C$. At the center $a=b$ and $c=e$. Thus each column is
monotone or has one valley on the full domain and
Lemma~\ref{variation} applies.

There is no loss for $z\le C$. With $s=\tau$ this follows from
\eqref{Drow}, and when $a=0$ it follows from
\[
 (1+z)\beta_z(1)=2\alpha+qh(e-2d)-fh a .
\]
For $C<z\le1/2$ a competitor has $e'\le\min(1,u/z)$ by
\eqref{brow}. Hence the loss is bounded by
$q(1-2z)(\min(1,u/z)-C/z)$. Using $u-C=x/(2q)$ gives the first
bound. The second follows from
$z(1-\sqrt{2C})^2-(1-2z)(z-C)=(2z-\sqrt{2C})^2/2$.

For the lower bound put $w=\alpha$. Our hypotheses ensure
$w\le C<u<1/2$ and the $a=0$ branch applies at $w$, including a
possible tie. By the endpoint identity just given, any interval
of cost $R$ has $(1-w)f a(w)\le(1+w)R$. The comparator
$s=\tau$, $b=d=0$, $e=1$ is feasible at $u$ since $u^2\le C$.
The loss identity at $u$ and its reflection at $1-u$ give
\[
 (1-2u)f b(u)\le 2uR,\qquad (1-2u)f a(1-u)\le 2uR .
\]
Use $x\le f(1-u)a(u)+fu b(u)$ and $a(u)\le a(w)+a(1-u)$.
This yields the stated lower bound. The two extra hypotheses
hold for all sufficiently small $x>0$ because $u,C\to\alpha/q$.
If $2\alpha=q$, then $1-2u=x/q$, $2C=1-2x/q$ and rationalizing
the second upper bound gives $4x^2/[q(1+\sqrt{2C})^2]$.
Both bounds divided by $x^2$ tend to $1/q$. For $2\alpha<q$
the lower bound and the first upper bound divided by $x$ have
strictly positive finite limits.
\end{proof}

\subsection{An exact equation below the tolerance threshold}
Write $f=1-q$, $0<2\alpha\le\min(f,q)$, and use the notation of
\secref{slack}. In particular $x=f\alpha-\min(f,q)\delta$,
$C=(\alpha-x)/q$ and $u=(2\alpha-x)/(2q)$.
For the remainder of this subsection assume
\begin{equation}\label{tol-band}
                   0<x\le f\alpha/3 .
\end{equation}
We use the joint masses $P=fa$, $Q=fb$ and $X=hP+zQ$, $h=1-z$.
The size constraint becomes $x\le X\le 2f\alpha-x$.
For $0\le z<1/2$ define
\[
 Q_0(z)=2q(u-z)_+,\qquad P_0(z)=\frac{x-zQ_0(z)}h,\qquad
 \kappa(z)=\frac{1+z}{1-z}.
\]
For $R>0$ put
\[
 \begin{aligned}
 B_R(z)&=Q_0(z)+\frac{2zR}{1-2z},&
 G_R(z)&=\frac{x-zB_R(z)}h,\\
 H_R(z)&=\frac{x+(1-2z)Q_0(z)+2zR}h,&
 {\mathcal L}_R&=\min B_R,\qquad A_R=\max G_R,\\
 D_R&=\min_{0\le y\le C}\{(P_0(y))_++\kappa(y)R\},&
 N_R&=\min_{0\le z\le 1/2}H_R(z).
 \end{aligned}
\]
The formula for $H_R$ includes its continuous value at the center.
The second minimum $N_R$ results from using both one-observation
records in the interval comparisons.

\begin{theorem}[Exact price for a positive tolerance]\label{tol-exact}
Under \eqref{tol-band}, the minimum maximum loss is the unique
positive solution of
\[
                 A_R=\min\{{\mathcal L}_R+D_R,N_R\}.
\]
At most four fixed interior nulls suffice to certify the value.
\end{theorem}
\begin{proof}
\par\smallskip\noindent\emph{Pointwise tests.}
We have $U=\alpha/q\le1/2$, $2U/3\le C<u\le U$,
$u-C\le U/6$, $u^2\le C$ and $3u/2\le 2C$.
For $z\le u$ the comparator has $d=0$, $e=1$,
$P=(P_0)_+$ and $Q=(2(\alpha-qz)-hP)/(1+z)$.
For $z\le C$ this is the comparator in \secref{slack}. For
$C\le z\le u$ we have $P=P_0$, $Q=Q_0$, $X=x$,
$c=(C-z^2)/h^2$. In particular $0\le P\le2x$,
$0\le Q\le2\alpha\le f$ and $0\le c\le C/(1-C)$ there.
For $u\le z\le1/2$ take $P=x/h$, $Q=d=0$, $X=x$, $e=u/z$,
$c=(C-uz)/h^2$. This is feasible by $u/2\le C$ and $C\le1/2$,
using $c\le C/h$. It is optimal by \eqref{Drow}, since $e\le u/z$
for every competitor.
For $z\le u$ the endpoint identity in \secref{slack} gives
\[
      P(z)\le(P_0(z))_++\kappa(z)R
\]
for any rule of cost $R$. For $C\le z<1/2$ the pointwise
comparator has $X=x$ and $Q=Q_0$. Its advantage $\ell_z$ obeys
\[
 2z\ell_z=X-x+(1-2z)(Q-Q_0)+2qhd.
\]
Consequently $Q\le B_R$, $P\ge G_R$ and $P+Q\le H_R$.

\par\smallskip\noindent\emph{The crossing.}
All extrema are continuous for $R>0$ by compact localization.
At $R=0+$ the limits of ${\mathcal L}_R,A_R$ are $0,2x$, respectively,
whereas $D_{0+}\le x$. As $R$ increases, $A_R$ is nonincreasing
and $D_R$ strictly increasing. Until ${\mathcal L}_R$ reaches $x$, its
minimizer $s=\min\{u,(1-\sqrt{R/q})/2\}$ satisfies $C<s\le u$,
so ${\mathcal L}_R$ strictly increases. This first reach occurs by $R=q$,
when the minimum is at zero. For ${\mathcal L}_R<x$ the increasing majorant
$P_{\mathcal L}=(x-z{\mathcal L}_R)/h$ of $G_R$ is exact at $s$, so any maximizer $w$
of $G_R$ satisfies $s\le w<1/2$ and $x<A_R<2x-{\mathcal L}_R$.
Also $H_R(s)=P_{\mathcal L}(s)+{\mathcal L}_R<2x$, whereas $H_R\ge2x$ on $[0,C]$.
For $z\ge s$, $H_R(z)=G_R(z)+B_R(z)\ge P_{\mathcal L}(z)+{\mathcal L}_R$,
by the nonnegative coefficient of $B_R$ in $H_R$.
Thus $N_R$ has a minimizer in $[C,s]$ and increases strictly
while ${\mathcal L}_R<x$. At and after ${\mathcal L}_R=x$ we have $A_R=x$,
$N_R\ge2x$, and ${\mathcal L}_R+D_R>x$.
This proves the asserted existence and uniqueness.

\par\smallskip\noindent\emph{Necessity.}
For any competing cost $R>0$ with ${\mathcal L}_R<x$, choose $s,w$ as above.
At $w$ we have $P(w)\ge A_R$ and at $1-s$ we have
$P(1-s)\le {\mathcal L}_R$ by reflection. Comparing $P$ at $y,w,1-s$
for $0<y\le C$ gives $A_R\le D_R+{\mathcal L}_R$, with the bound at $y=0$
obtained by taking a limit in the continuous upper estimate.
For $z\in[C,s]$ the two comparisons at $z,w,1-z$ on $P$ and
$z,1-w,1-z$ on $Q$ give
\[
 2A_R\le P(w)+Q(1-w)
 \le (P+Q)(z)+(P+Q)(1-z)\le 2H_R(z).
\]
Equal adjacent locations cause no problem by nonnegativity.
Thus $A_R\le N_R$. These arguments also exclude a cost of zero
by applying them at arbitrarily small positive bounds.

This argument gives fixed grids. At the crossing, if
$A_R=N_R$, let $z\in[C,s]$ minimize $H_R$. Necessarily $z<w$,
as $H_R(w)=G_R(w)+B_R(w)>A_R$. Use $z,w,1-w,1-z$.
If $A_R={\mathcal L}_R+D_R$, a minimizer $y$ in the definition of $D_R$
is positive. Otherwise ${\mathcal L}_R+x+R=A_R<2x$, so $R<x<qC$,
yet the right derivative of the pilot objective at zero is
$2(R-qC)<0$. Use $y,w,1-s$. On either grid a smaller cost
bound strictly increases $G_R(w)$ and does not increase the
corresponding right side, contradicting the same comparison.

\par\smallskip\noindent\emph{Attainment.}
At the crossing abbreviate ${\mathcal L}={\mathcal L}_R,A=A_R$, and put
\[
 m=A-{\mathcal L},\quad j=(A-x)/(A-{\mathcal L}),\quad
 Q_m(z)=\frac{2(\alpha-qz)-hm}{1+z}.
\]
We have $m\le D_R$, $m\le P_{\mathcal L}(s)$, $s\le j<1/2$ and $0<{\mathcal L}<x$.
On $0<z<1/2$ set $d=0$ and take
\[
\begin{split}
 Q&=\max\{{\mathcal L},\min(Q_0,Q_m),A-(A-x)/z\},\\
 P&=\max\{m,\min(P_0,P_{\mathcal L},A)\},\qquad X=hP+zQ,\\
 e&=(2\alpha-X-Q)/(2qz),\qquad
 c=(2\alpha-X-P)/(2qh).
\end{split}
\]
At the center take $P=Q=x$, $c=e=2C$, $d=0$, and reflect on
the right. To check the formulas, note that $Q_0$ and $Q_m$
decrease weakly and $Q_0(s)<{\mathcal L}$. Until their minimum first
reaches ${\mathcal L}$, the rule uses $P=\max(m,P_0)$ and $e=1$.
Indeed $Q_m-Q_0=h(P_0-m)/(1+z)$ there.
On the following stretch until $j$ we have $Q={\mathcal L}$,
$P=\max(m,P_{\mathcal L})$. To see this when $Q_0>{\mathcal L}$ and $Q_m\le {\mathcal L}$,
use $hm\ge x+Q_0-(1+z){\mathcal L}\ge x-z{\mathcal L}$.
After $j$ we have $P=A$, $Q=A-(A-x)/z$ and $X=x$.
All joins before the center are continuous.

The masses satisfy $0<P\le A<2x$, $0<Q\le2\alpha$, and $X\ge x$.
On the first stretch either $X=x$ or
$X=[hm+2z(\alpha-qz)]/(1+z)\le 2x+\alpha^2/(2q)$.
On the remaining stretches $X\le2x$.
Since $\alpha\le fq$, these bounds imply $X\le2f\alpha-x$.
The equations of size and slope follow by substitution.

For the loss, when $e=1$ on the first stretch the advantage is
$h(P-(P_0)_+)/(1+z)\le R$ by the definition of $D_R$.
This bound extends to $C\le z\le u$ whenever needed, since
$P_0$ and $\kappa$ are increasing there and $P_0(C)=x$.
When $Q={\mathcal L}$, the comparator with $X=x,Q=Q_0$ gives an upper bound
on the actual comparator even where its $P_0$ is negative.
Indeed for $z\le u$ this formal row has $e=1$ and the smallest
allowed $X$, which bounds the power by \eqref{Drow}.
Thus $2z\ell_z\le h(P+{\mathcal L})-x-(1-2z)Q_0$.
For $P=P_{\mathcal L}$ this is at most $2zR$ by ${\mathcal L}\le B_R$,
and for $P=m$ it follows from $m+{\mathcal L}=A\le N_R$.
After $j$, $Q\le B_R$ follows from $A\ge G_R$.
The central loss is zero.

\par\smallskip\noindent\emph{Range and variation.}
The first column has at most one valley before $j$, since $P_0$
first decreases and then increases on $[0,u]$
(use $h^2P_0'=x-2qu+4qz-2qz^2$ there), and $P_{\mathcal L}$
is increasing. More precisely $P_0\le P_{\mathcal L}$ until
$z_0=u-{\mathcal L}/(2q)>C$, and $P_0$ is increasing from $C$ onwards.
The second column decreases to ${\mathcal L}$ and then increases.
At the center $P$ passes from $A$ through $x$ to $2x-A$,
then falls to ${\mathcal L}$ before rising by reflection. Its total decrease
is therefore at most $P(0+)-m+A-{\mathcal L}=P(0+)$.

For the equal pairs, $e=1$ initially. On the $Q={\mathcal L}$ stretch it
is the minimum of $z_0/z$ and
$[(2\alpha-m-{\mathcal L})/z+m-{\mathcal L}]/(2q)$, both decreasing.
After $j$ it equals
$[(2\alpha-x-A)/z+(A-x)/z^2]/(2q)$, decreasing to
$2C+(A-x)/q$. In particular $e$ lies in $[0,1]$.
Initially $c$ is the minimum of
\[
       (C-z^2)/h^2,\qquad ((\alpha-m)/q+z^2)/(1-z^2).
\]
The second is increasing. The first increases to $C/(1-C)$ at $C$
then decreases. Any descent occurs between $C$ and $u$ and
costs at most
\[
 \frac{C}{1-C}-\frac{C-u^2}{(1-u)^2}
 =\frac{(u-C)^2}{(1-C)(1-u)^2}
 \le 2U^2/9 < U/3\le c(0+).
\]
On the $Q={\mathcal L}$ stretch, $c$ is the minimum of
$(C-z z_0)/h^2$ and $[(2\alpha-m-{\mathcal L})/h+{\mathcal L}-m]/(2q)$.
Both increase weakly, the first by $2C\ge3u/2$.
After $j$ it increases as $(2\alpha-x-A)/(2qh)$.
The central values are $2C-(A-x)/q,2C,2C+(A-x)/q$,
in increasing order. This gives $0\le c\le1$ and the variation
criterion. Reflection handles $Q,e$. The gain is nonnegative,
so Lemma~\ref{variation} completes the construction.
\end{proof}
\begin{cor}[The linear coefficient]\label{tol-linear}
Let $2\alpha<q$, $U=\alpha/q$. For $0<v<1/2$ and $b\ge1$ define
\[
 \begin{split}
 l&=\frac{2v}{1-2v},\quad D=b+l,\quad
 t_1=\max\{l,\sqrt{1+D}-1\},\qquad
 t_2=l+\sqrt{l^2+2l},\\
 \mathcal K(v,b)&=
 \max\left\{\frac{2(1+t_1)}{t_1^2+D(t_1+2)},
 \frac{2(t_2-l)}{(2+l)t_2^2+2l(t_2+2)}\right\}.
 \end{split}
\]
For all sufficiently small $x>0$, set
$y=(u-\sqrt{u^2-2x/q})/2$. Then
\[
 R(\delta)=x\,\mathcal K(u,\kappa(y)),\qquad
 \lim_{\delta\uparrow\delta_{\rm inv}}R(\delta)/x=\mathcal K(U,1).
\]
At each such $x$ at most four fixed interior nulls suffice for the
exact value.
\end{cor}
\begin{proof}
By Theorem~\ref{tolerance-rate}, $R=O(x)$. Hence
$R<q(1-2u)^2$ for small $x$ and the minimizing $s$ is $u$.
The minimum of $H_R$ is there too, since for $z<u$ its derivative
has the sign of $x+2R-Q_0(z)-2q(1-2z)(1-z)$, strictly negative
for small $x$. The smaller zero $y$ of $P_0$ tends to zero.
For $z\ge y$ in $[0,C]$ the pilot objective is at least
$\kappa(y)R$. For $0\le z\le y$ its excess over that quantity
multiplied by $1-z$ equals
\[
 (y-z)\left[2q(u-y-z)-(1+\kappa(y))R\right]\ge0
\]
for small $x$. Thus $D_R=\kappa(y)R$.

Put $l=2u/(1-2u)$, $D=\kappa(y)+l$ and write
$t=2z/(1-2z)$ for $z\ge u$. We have ${\mathcal L}_R=lR$.
The inequalities $G_R(z)\le {\mathcal L}_R+D_R$ and
$G_R(z)\le H_R(u)$ respectively become
\[
 \frac R x\ge\frac{2(1+t)}{t^2+D(t+2)},\qquad
 \frac R x\ge\frac{2(t-l)}{(2+l)t^2+2l(t+2)}.
\]
One is tight at a maximizer of $G_R$ in $[u,1/2)$.
The derivatives on $t\ge l$ have the signs of
$D-2t-t^2$ and $2l+2lt-t^2$, giving the displayed
$t_1,t_2$. Continuity proves the limit.
For the fixed grids take $w_i=t_i/[2(1+t_i)]$.
Use $y,w_1,1-u$ when the first term controls, or
$u,w_2,1-w_2,1-u$ when the second controls.
The necessity argument on the indicated grid gives the corresponding
inequality for any competing cost.
\end{proof}
\par\smallskip\noindent\emph{Which constraint controls the coefficient?}
At $b=1$ there is exactly one transition. Write $l=2U/(1-2U)$.
The second fraction in $\mathcal K(U,1)$ is the larger one for
$l<l_*$, where $l_*\in(0,1/5)$ is the unique root of
\[
 2(2+l)(l+\sqrt{l^2+2l})+l+1=2\sqrt{2+l}.
\]
The first fraction is larger for $l>l_*$. Indeed the second
fraction simplifies to $1/[(2+l)t_2+l]$. When $l^2+l\le1$,
the first simplifies to $2/[2t_1+1+l]$ and equality reduces
to the displayed equation. Its left side minus its right side
is strictly increasing, with opposite signs at $0$ and $1/5$.
When $l^2+l\ge1$, the first fraction equals
$2(1+l)/(2l^2+3l+2)$, strictly above $1/(3l+l^2)$ since
$l>1/2$. This last number bounds the second fraction from above.

\begin{cor}[A wider band and a direct formula]\label{cor:wider}
Under $0<2\alpha\le\min(f,q)$, the conclusion of
Theorem~\ref{tol-exact} still holds for
\[
 0<x\le\min\left\{\frac{2\alpha}{5},
                   \frac{2f\alpha-\alpha^2/(2q)}3\right\}.
\]
In particular this covers $\delta_{\rm inv}/2\le\delta<\delta_{\rm inv}$
whenever $f\le4/5$. In this entire band the minimum is also
the maximum, over $C\le w\le1/2$, $C\le z\le u$ and $0\le y\le C$,
of the larger of the two fractions
\[
 \frac{(1-2w)\{x-wQ_0(w)-(1-w)T_i\}}
 {2w^2+(1-2w)(1-w)k_i},\qquad i=1,2,
\]
where $T_1=Q_0(z)+(P_0(y))_+$,
$k_1=2z/(1-2z)+\kappa(y)$, $T_2=H_0(z)$ and $k_2=2z/(1-z)$.
\end{cor}
\begin{proof}
Here $\alpha\le fq$, so the second bound on $x$ is at least
$f\alpha/2$. We detail the changes in the proof of
Theorem~\ref{tol-exact}. Now $C\ge3U/5$, $u-C\le U/5$ and
$3u\le4C$, so $u^2\le C$ and $x<qC$. These preserve the pointwise
construction, location of the extrema and exclusion of a zero
pilot location. The upper bound $2x+\alpha^2/(2q)$ on $X$
is at most $2f\alpha-x$ by hypothesis. The decrease of $c$ on
the initial stretch is bounded by
\[
 \frac{(u-C)^2}{(1-C)(1-u)^2}
 \le 8U^2/25 < U/5\le(\alpha-2x)/q\le c(0+).
\]
The other monotonicity and range checks use only $3u\le4C$,
$2x<\alpha$ and the crossing inequalities, and apply unchanged.

At the root $R$ both $G_R(w)\le T_i+k_iR$ hold throughout
the stated box for $w<1/2$. Equality occurs for a maximizing
$w$ and a minimizing $z$ in $[C,u]$, using a minimizing $y$
when the first constraint binds. Solving these inequalities
for $R$ gives the two fractions. Their denominators are positive
and both vanish in value at $w=1/2$ by continuity.
\end{proof}

\section{The exact cost over all alternatives}\label{fair}
We now fix $q=f=1/2$ and $\delta=0$. We first solve the continuum problem
for every $0<\alpha\le1/3$, then extend the solution to higher levels. Both the location of a binding null and
the form of the optimal interval can change with the level.

\subsection{Pointwise optimum}
Put $u=3\alpha/2$, $v=1-u$, and as before $h=1-z$.
The equations in \eqref{rows}--\eqref{brow} become
\begin{equation}\label{rebuild}
 a=\frac{\alpha-zb}{h},\qquad
 c=\frac{3\alpha-a-2zd}{2h},\qquad
 e=\frac{3\alpha-b-2hd}{2z}.
\end{equation}
For $0<z<1/2$ the unique optimal averaged row has
\begin{equation}\label{best}
 d^*=0,\quad e^*=\min\{1,u/z\},\quad b^*=(3\alpha-2z)_+,\quad
 c^*=(\alpha-z^2e^*)/h^2,\quad a^*=(\alpha-zb^*)/h.
\end{equation}
Indeed $e\le e^*$ by \eqref{rebuild}, and \eqref{Drow} is strictly
increasing in $e$ and decreasing in $d$. These entries are feasible.
On $[0,u]$ the formula
\[
 a^*(z)=\alpha-2z(\alpha-z)/h
\]
gives $a^*\ge\alpha-\alpha^2/(2v)\ge2\alpha/3$, and $b^*\le3\alpha$.
On the whole left half $a^*\le2\alpha$ and $0<c^*\le1$.
For the latter bounds use $z^2 e^*\le uz\le3\alpha/4$ and
$2h c^*=3\alpha-a^*\le 1$. Reflect for $z>1/2$. At the center any
feasible row with $d=0$ is optimal. This gives the three values in
the introduction. Values at $0$ and left limits at $1/2$ in formulas
for the left half are used only as limits.

Write $\ell_z^0=\bst(0)-\beta_z^I(0)=(z/h)^2\ell_z$. The worst
loss at $z$ is $\ell_z$ on the left and $\ell_z^0$ on the right.
Eliminating $e$ in \eqref{Drow} or using $e^*=1$ gives
\begin{align}
 \ell_z&=\frac{1-2z}{4z}(b-b^*)+\frac{h}{2z}d,
                    &&0<z<1,\label{gap}\\
 \ell_z&=\frac{1-2z}{2}(1-e)+hd,
                    &&0<z\le u.\label{early}
\end{align}
On the right $b^*$ is the reflected $a^*$.

\subsection{A scalar characterization}
For $0<R\le1/6$ and $0\le z<1/2$ define
\[
 B_R(z)=(3\alpha-2z)_++\frac{4Rz}{1-2z},\qquad
 G_R(z)=\frac{\alpha-zB_R(z)}{1-z}.
\]
Write
\begin{align}
 {\mathcal L}_R&=\min_{0\le z<1/2}B_R(z),&
 A_R&=\max_{0\le z<1/2}G_R(z),&
 m_R&=\min_{0\le y\le u}\{a^*(y)+2Ry\}.\label{threeext}
\end{align}
The extrema exist. In particular $B_R$ tends to infinity and
$G_R$ to minus infinity at the open end.

\begin{theorem}\label{global}
For fair sampling and exact conditional size, at every level
$0<\alpha\le1/3$, the minimum of $R_{\rm all}(I)$ is the unique
root $R_*$ in $(0,1/6)$ of
\begin{equation}\label{rootglobal}
                        A_R-{\mathcal L}_R=m_R.
\end{equation}
One uniform variate suffices for attainment. Even if we replace
interval realizability by just \eqref{three} on columns $a$ and $d$,
retaining all pointwise test constraints, the minimum is unchanged.
It is also unchanged
if we optimize over the designs in \eqref{cost} with $B=3/2$ and
$r=R_B(1/2)$, reporting an interval and an estimate from the same record.
\end{theorem}

\noindent\emph{Proof of \thmref{global}.} The function $A_R-{\mathcal L}_R-m_R$ is continuous for $R>0$ in the indicated
range, since locally the extrema may be taken on compact intervals
away from $1/2$ in the first two optimizations. It is strictly
decreasing. Indeed $A_R$ is nonincreasing and $m_R$ nondecreasing,
while ${\mathcal L}_R$ strictly increases since its minimizing argument
\begin{equation}\label{rhoarg}
        r_0=\min\{u,(1-\sqrt{2R})/2\}
\end{equation}
is positive, by differentiation. For a quantitative continuity bound let
$F(R)=A_R-{\mathcal L}_R-m_R$. For $0<R\le S\le1/6$,
\[
 0\le R\{F(R)-F(S)\}\le 3(S-R).
\]
Indeed, compare at each extremizer for $R$. At the minimizer of
$B_R$ and the maximizer of $G_R$ one has $B_R\le1$, using
$B_R(0)\le1$ and $G_R(0)=\alpha$. Thus
$R(B_S-B_R)\le S-R$ at both points. The extra factor $z/(1-z)$
in the second comparison is at most one, and $2Ry\le1$ for the
last. A finite starting bracket is $\alpha^2/200<R_*<1/6$.
For the lower sign, set $R=\alpha^2/200$ and $z=(1-\alpha/10)/2$.
Then $B_R(z)\le\alpha/5$ and $G_R(z)>6\alpha/5$, whereas
$m_R\le\alpha$.
As $R\downarrow0$, ${\mathcal L}_R\to0$ and
$A_R\to 2\alpha$ by taking fixed arguments arbitrarily close to
$1/2$, whereas $m_R\le\alpha$. At $R=1/6$ we have ${\mathcal L}_R\ge\alpha$ by using $4Rz/(1-2z)\ge2z/3$ on each side of $u$. Then $A_R=\alpha$
and $m_R>0$. The root is unique, and there ${\mathcal L}_R<\alpha$.

\subsection{Lower bound}
In the rest of the proof all extrema and $r_0$ are evaluated at
$R=R_*$, and we abbreviate them by $A,{\mathcal L},m$. Let $w$ maximize
$G_R$. Since $G_R(z)\le(\alpha-z{\mathcal L})/(1-z)$, with equality at $r_0$,
and the upper bound is increasing, $w\ge r_0>0$ and $A>\alpha$.
Suppose an interval attained loss at most $S$ for some $0<S<R$. By \eqref{gap}
and its reflection,
\[
 a(1-r_0)\le B_S(r_0)<{\mathcal L},\qquad
 a(w)\ge G_S(w)+\frac{2w}{1-2w}d(w)
            \ge A+\frac{2w}{1-2w}d(w).
\]
For $0<y<\min(u,w)$, $e(y)\le1$ gives
$a(y)\le a^*(y)+2y d(y)$. By \eqref{early},
$\limsup_{z\downarrow0}d(z)\le S$. Apply \eqref{three} to $d$
at $0+,y,w$ and to $a$ at $y,w,1-r_0$. This gives
\[
 a(w)-a(1-r_0)\le a^*(y)+2y(S+d(w)).
\]
The strict slack ${\mathcal L}-B_S(r_0)>0$ remains when taking limits.
Combining the last two displays gives, with
$\gamma={\mathcal L}-B_S(r_0)>0$,
\[
 m+\gamma+\left(\frac{2w}{1-2w}-2y\right)d(w)
 \le a^*(y)+2Sy .
\]
The minimizing $y$ in \eqref{threeext} is
\begin{equation}\label{ymin}
 y_0=1-\sqrt{(1-\alpha)/(1-\rho)},\qquad \rho=\min(R,\alpha),
\end{equation}
by differentiation. To locate it put
\[
 t=u-{\mathcal L}/2,\qquad x=(t-\rho)/(1-\rho).
\]
Since ${\mathcal L}<\alpha$ and ${\mathcal L}\ge 3\alpha-2r_0$, we have
$0\le y_0\le(\alpha-\rho)/(1-\rho)<x<t\le r_0\le u$.
Taking $y=y_0$ or the limit from above if $y_0=0$, and using
$2y_0\le2w/(1-2w)$, gives $A-{\mathcal L}<m$, a contradiction. No symmetry
of the competing interval was assumed.

\subsection{Construction}
For $z<1/2$ use \eqref{rebuild} with the following two columns.
Set $j=(A-\alpha)/(A-{\mathcal L})$, so $r_0\le j<1/2$.
Indeed $G_R(r_0)\le A$ gives the first bound. For the second use
$G_R(w)\le(\alpha-w{\mathcal L})/(1-w)<2\alpha-{\mathcal L}$.
In fact $r_0-t=2Rr_0/(1-2r_0)>0$ by \eqref{rhoarg} and the formula for ${\mathcal L}$.
\begin{equation}\label{tableall}
\begin{array}{c|cc}
\toprule
 z&b&d\\ \midrule
 (0,x]&3\alpha-2z-2h\rho&\rho\\
 (x,t]& {\mathcal L} &(t-z)/h\\
 (t,j]& {\mathcal L} &0\\
 (j,1/2)& A-(A-\alpha)/z &0\\
 \{1/2\}&\alpha&0\\
\bottomrule
\end{array}
\end{equation}
Reflect for $z>1/2$. At the center use $a=b=\alpha$, $c=e=2\alpha$ and
$d=0$. All other joins are continuous. On the first two pieces $e=1$, so \eqref{early} gives
loss $h\rho$ and $t-z$, respectively, both at most $R$.
On the remaining left pieces $d=0$ and
$b=\max\{{\mathcal L},A-(A-\alpha)/z\}\le B_R(z)$ by the definitions of ${\mathcal L}$ and $A$. Thus \eqref{gap} gives loss at most $R$.
At the center the loss vanishes.

\paragraph{Shape of the envelopes.}
The column $b$ decreases to ${\mathcal L}$, stays there, then increases to
$2\alpha-A$. The column $a$
on the first piece is $a^*+2z\rho$, with minimum $m=A-{\mathcal L}$ at
$y_0$. This remains true for $R\ge\alpha$, when $y_0=0$.
Next $a=(\alpha-z{\mathcal L})/h$ increases until $j$, then stays at $A$.

\paragraph{One-bit columns and the mixed pair.}
Use the one-sided limits at $0$ and $1$ for variation.
Since $A=m+{\mathcal L}\le\alpha+{\mathcal L}<2\alpha$, $a,b$ take values in $[0,1]$.
Across the center $a$ drops from $A$ through $\alpha$ to
$2\alpha-A$, then falls weakly to ${\mathcal L}$ and rises on the final
piece. Therefore
\[
 V_a^-(1)=\alpha-m+A-{\mathcal L}=\alpha=a(0).
\]
Reflection gives the criterion for $b$ because
$V^-_{g(1-\cdot)}(1)=V^+_g(1)=V^-_g(1)+g(1)-g(0)$.
The symmetric $d$ decreases weakly from $\rho$ to zero on the left
and increases on the right.

\paragraph{The equal pairs.}
First note
\[
 \alpha r_0\le {\mathcal L}\le 2\alpha/3 .
\]
Indeed $m=A-{\mathcal L}\ge (\alpha-{\mathcal L})/(1-r_0)$ and $m\le\alpha$.
Conversely $A\le2\alpha-{\mathcal L}$ by the bound on $G_R$,
and $m\ge2\alpha/3$. On the first two pieces of \eqref{tableall}
the respective values of $h^3c'$ are
\[
 2(\alpha-\rho-(1-\rho)z),\qquad
 2(\alpha-t+(1-t)z).
\]
The first derivative sign decreases and the second increases,
with an upward change of the scaled derivative at $x$ since
$t=\rho+(1-\rho)x$. Thus on the first two pieces there is at most
one stretch of decrease, beginning on the first piece, possibly at
zero. On the first piece $c\le c^*\le\alpha/(1-\alpha)$,
as $(\alpha-z^2)/h^2$ peaks at $z=\alpha$.
On the second piece $c=(\alpha-2zt+z^2)/h^2$ and
\[
 2h^2(c-\alpha/2)=\alpha+(2\alpha-4t)z+(2-\alpha)z^2
 \ge\alpha-4\alpha^2/(2-\alpha)>0.
\]
Here $t\le3\alpha/2$ and the last bound follows by completing the
square. The first piece has its minimum at one of its ends and
satisfies the same lower bound.

From $t$ to the center, $d=0$, $b\ge {\mathcal L}$ and $b'\ge0$ on
each smooth piece. Thus
\[
 2h^2c'=3\alpha-a-ha'=3\alpha-2a+b+zb'
 \ge\alpha-{\mathcal L}>0
\]
using $a\le A\le\alpha+{\mathcal L}$. Meanwhile $e$ is one up to $t$
and decreases weakly thereafter on the left by \eqref{rebuild}.
Across the center $c$ passes from $3\alpha-A$ through $2\alpha$
to $\alpha+A$, and then increases weakly by reflection. This proves
that $c,e$ lie in $[0,1]$, and
\[
 V_c^-(1)\le\alpha/(1-\alpha)-\alpha/2\le\alpha=c(0).
\]
Reflection handles $e$. Finally, $d>0$ only when either $c$ or
$e$ is one, and $2d\le1/3$. This proves $D_z\ge0$.
Lemma~\ref{variation} supplies a single interval by applying
\eqref{coupling} to the observed column. Lemma~\ref{risklemma}
gives the assertion for designs. \hfill$\square$

\subsection{Evaluation and two explicit regimes}
At any trial $R$ with ${\mathcal L}_R<\alpha$, all maximizers of $G_R$ lie
at or after $r_0$ by the earlier comparison.
For $r_0<z<u$
we have
\[
 h^2 G_R'=-2h^2+2(1-\alpha)+4R-4Rh^2/(1-2z)^2.
\]
Its derivative is $4h[1-2R/(1-2z)^3]<0$ by \eqref{rhoarg}.
At $u<1/2$ the scaled derivative jumps down, and on $z>u$ it is
$\alpha-4Rz(2-3z)/(1-2z)^2$, strictly decreasing. Hence the
scaled derivative crosses zero at most once after $r_0$, with a
possible crossing at the kink. This also gives a monotone
one-dimensional calculation of the maximizing argument.

\begin{cor}\label{smallglobal}
For $0<\alpha<1/3$ put $k=6\alpha/(1-3\alpha)$.
Then $R_*\ge\alpha$ if and only if $k+4\sqrt{k}\le1$.
In this case
\[
 R_*=\frac{\alpha}{k+4\sqrt{k}}
 \quad\text{and hence}\quad R_*\sim\frac{\sqrt\alpha}{4\sqrt6}
                 \quad(\alpha\downarrow0).
\]
\end{cor}
\begin{proof}
Here $k\le1/16$, so $u=k/(4+2k)<1/64$. Set
$R=\alpha/(k+4\sqrt{k})$. Then $\alpha\le R<1/6$,
$m_R=\alpha$, $r_0=u$ and ${\mathcal L}_R=kR$. On $z\ge u$ the inequality
$G_R(z)\le\alpha+kR$ is equivalent to
\[
 \alpha\le R\{4z/(1-2z)+k(1-z)/z\}.
\]
The braces have minimum $k+4\sqrt k$ at
$z=\sqrt k/[2(1+\sqrt k)]\ge u$. Earlier arguments cannot give
a larger $G_R$ since ${\mathcal L}_R<\alpha$. This proves \eqref{rootglobal} and sufficiency.

Conversely, if $R=R_*\ge\alpha$, then $m=\alpha$, so
$A<2\alpha-{\mathcal L}$ yields $2{\mathcal L}<\alpha$.
Since $4Rr_0/(1-2r_0)\le {\mathcal L}$, we have $r_0<1/10$.
Formula \eqref{rhoarg} now implies $r_0=u$ as $R<1/6$.
Thus ${\mathcal L}=kR$, and evaluating at the maximizing $w\ge u$ gives
$\alpha/R=4w/(1-2w)+k(1-w)/w\ge k+4\sqrt k$.
Equality $R=\alpha$ is therefore equivalent to
$k=(\sqrt5-2)^2$.
\end{proof}

\begin{cor}\label{quarterglobal}
At $\alpha=1/4$ the exact value is
\begin{equation}\label{star}
 R_*=\frac{1817-690\sqrt6}{6728}=0.01885435158\ldots .
\end{equation}
\end{cor}
\begin{proof}
Substitute this candidate, which lies between $0.01885$ and $0.01886$.
Then $r_0=u=3/8$, and the scaled right derivative of $G_R$ at $u$
is negative. Hence $w=u$, ${\mathcal L}=6R$, $A=2/5-3{\mathcal L}/5$.
The identity
\begin{equation}\label{square}
 (1-y)[a^*(y)+2yR-(A-{\mathcal L})]
 =2(1-R)\left(y-\frac{63-23\sqrt6}{53}\right)^2
\end{equation}
holds on $[0,u]$ by expansion, with the zero in $(0,u)$, verifying
\eqref{rootglobal}. Figure~\ref{figure} shows the attaining solution.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=5.55cm,y=4.0cm,font=\small]
\def\rr{0.01885435}\def\aa{0.33212433}\def\ll{0.11312611}
\def\xx{0.30533957}
\draw[->] (0,0)--(1.05,0) node[right]{$z$};
\draw[->] (0,0)--(0,.835) node[above]{$a(z)$};
\foreach \v/\lbl in {.25/{1/4},.5/{1/2},.75/{3/4}}{
\draw[black!13] (0,\v)--(1,\v);
\node[left] at (0,\v) {$\lbl$};}
\foreach \v/\lbl in {0/0,.375/{3/8},.5/{1/2},.625/{5/8},1/1}{
\draw (\v,0)--(\v,-.012) node[below] {$\lbl$};}
\draw[rust,densely dashed,line width=.85pt] plot[domain=0:.375,samples=36]
 (\x,{(.25-.75*\x+2*\x*\x)/(1-\x)})
 plot[domain=.375:.5,samples=17] (\x,{.25/(1-\x)});
\draw[rust,densely dashed,line width=.85pt] (.5,0)--(.625,0)--(1,.75);
\foreach \v in {0,.50}{\draw[rust,fill=white] (.5,\v) circle[radius=1.4pt];}
\draw[oce,line width=1.15pt] plot[domain=0:\xx,samples=38]
 (\x,{(.25-.75*\x+2*\x*\x)/(1-\x)+2*\rr*\x})
 plot[domain=\xx:.375,samples=12] (\x,{(.25-\ll*\x)/(1-\x)})--(.5,\aa);
\draw[oce,line width=1.15pt] plot[domain=.5:.625,samples=20]
 (\x,{\aa-(\aa-.25)/(1-\x)})--({1-\xx},\ll)--(1,{.75-2*\rr});
\foreach \v in {.33212433,.16787567}{\draw[oce,fill=white] (.5,\v) circle[radius=1.55pt];}
\fill[oce] (.5,.25) circle[radius=1.6pt];
\draw[oce,line width=1.1pt] (.04,.705)--(.155,.705) node[right,black]{Interval};
\draw[rust,densely dashed,line width=.9pt] (.04,.60)--(.155,.60) node[right,black]{Pointwise};
\end{tikzpicture}\hspace{.14in}%
\begin{tikzpicture}[x=5.55cm,y=155cm,font=\small]
\def\rr{0.01885435}\def\aa{0.33212433}\def\tt{0.31843695}\def\xx{0.30533957}
\draw[->] (0,0)--(1.05,0) node[right]{$z$};
\draw[->] (0,0)--(0,.0215) node[above right]{$\sup_p\,(\beta_z^*(p)-\beta_z^I(p))$};
\foreach \v/\lbl in {0/0,.375/{3/8},.5/{1/2},.625/{5/8},1/1}{
\draw (\v,0)--(\v,-.00031) node[below] {$\lbl$};}
\draw[black!22] (0,.01) node[left,black]{$0.01$}--(1,.01);
\draw[rust,dashed] (0,\rr) node[left]{$R_*$}--(1,\rr);
\foreach \dir in {0,1}{
 \draw[oce,line width=1.15pt] plot[domain=0:\xx,samples=3]
 ({\dir+(1-2*\dir)*\x},{(1-\x)*\rr})
 --({\dir+(1-2*\dir)*\tt},0)
 plot[domain=\tt:.375,samples=25] ({\dir+(1-2*\dir)*\x},{(1-2*\x)*(\x-\tt)/(2*\x)})
 plot[domain=.375:.5,samples=25] ({\dir+(1-2*\dir)*\x},{(1-2*\x)*(\aa-(\aa-.25)/\x)/(4*\x)});
 \draw[oce,fill=white] (\dir,\rr) circle[radius=1.6pt];
 \fill[oce] ({\dir+(1-2*\dir)*.375},\rr) circle[radius=1.6pt];}
\end{tikzpicture}
\caption{The all-alternatives solution at $\alpha=1/4$. Left, rejection on
the one-bit record $0$. The dashed branches show the pointwise optimum away from
$1/2$. Right, maximum loss at each null. The interior peaks occur at
$3/8$ and $5/8$. The boundary circles indicate limits.}\label{figure}
\end{figure}

\begin{cor}\label{nonmono}
The minimum worst loss is not monotone in the level.
In particular it is larger at $5\%$ than at $25\%$.
\end{cor}
\begin{proof}
At $\alpha=1/20$, take $R=19/1000$ and $y=2/125$.
Using the definitions of the extrema in \eqref{threeext} gives
\[
 A_R-{\mathcal L}_R-m_R\ge G_R(9/50)-B_R(3/40)-a^*(y)-2Ry
 =\frac{157547}{2091000000}>0 .
\]
Thus the root exceeds $0.019$. It is smaller at $1/4$ by
Corollary~\ref{quarterglobal}, and tends to zero by
Corollary~\ref{smallglobal}.
\end{proof}

For reference, the following values are rounded to nine decimal
places. They measure excess coverage of false values in probability
units. The six levels use the same sampling law.
\[
\begin{array}{c|ccc}
\toprule
\alpha& 0.001 & 0.01& 0.05\\
 R_* & 0.003161330&0.009464772&0.019121398\\
\midrule
\alpha&0.10 & 0.25 &1/3\\
 R_* &0.024114424&0.018854352&0.004841841\\
\bottomrule
\end{array}
\]

\subsection{What every optimal interval must do}\label{force}
The same three-point comparisons give information about all solutions,
including those built with different randomizations. Continue to use
$R=R_*$ and the arguments $w,r_0,y_0$ above. Define
\[
 c_0=\frac{4r_0}{1-2r_0},\quad
 \mu=\frac{4w^2}{(1-w)(1-2w)},\quad
 \nu=\frac{2w}{1-2w},\quad
 \kappa=\frac{2(1-r_0)}{1-2r_0}.
\]

\begin{theorem}\label{rigidity}
If $R_{\rm all}(I)\le R+\varepsilon$ with $\varepsilon\ge0$, then
\begin{equation}\label{rigbound}
 (\nu-2y_0)d(w)+\kappa d(1-r_0)
 \le(\mu+c_0+2y_0)\varepsilon .
\end{equation}
Both coefficients on the left are positive. In every optimal interval
the entire averaged rows at $w$ and $1-r_0$ are fixed by
\[
 a(w)=A,\qquad a(1-r_0)={\mathcal L},\qquad d(w)=d(1-r_0)=0.
\]
If $y_0>0$, then also $a(y_0)=m$, $d(y_0)=R$ and $e(y_0)=1$.
These conclusions hold after reflection as well.
\end{theorem}
\begin{proof}
For a given interval with the asserted bound write $S=R+\varepsilon$. Retain both mixed terms in \eqref{gap}
and its reflection. This gives
\begin{align}
 a(w)&\ge A-\mu\varepsilon+\nu d(w),\nonumber\\
 a(1-r_0)&\le {\mathcal L}+c_0\varepsilon-\kappa d(1-r_0).\label{sandwich}
\end{align}
The three-point comparisons in the lower bound give
\[
 a(w)-a(1-r_0)\le m+2y_0(\varepsilon+d(w)).
\]
At $y_0=0$ this uses $a(z)\to\alpha=m$ as $z\downarrow0$.
Subtract the two bounds in \eqref{sandwich} and use $A-{\mathcal L}=m$.
Since $y_0<w$, we have $\nu>2y_0$. At zero slack both mixed
probabilities vanish and both bounds have to be equalities.
Equation~\eqref{rebuild} fixes the remaining entries. For $y_0>0$,
\[
 m\le a(y_0)\le a^*(y_0)+2y_0d(y_0)
             \le a^*(y_0)+2y_0R=m.
\]
The middle inequality requires $e(y_0)=1$ for equality.
Reflection preserves the all-alternatives criterion.
\end{proof}

\subsection{Four proposed values suffice for a sharp lower bound}
For finite $Z\subset(0,1)$ write $R_Z$ for the minimum maximum
loss with the nulls restricted to $Z$, still using every true
parameter. Both the size constraints and the objective are restricted
to these nulls. The minimum exists since the possible inclusion
patterns form a finite family of consecutive blocks and their mixtures
form a compact polytope. Each block can be extended to an interval by
taking its convex hull. We use only the two record columns $a,d$ in
the lower bound, even though the finite problem constrains all five.

\begin{cor}\label{four}
For all $0<\alpha\le1/3$,
\[
 R_*=\sup_{1\le |Z|\le4} R_Z.
\]
When $y_0=0$, three values suffice in this supremum.
\end{cor}
\begin{proof}
Restriction of the attaining interval gives $R_Z\le R$.
For $y_0>0$ take $Z=\{\eta,y_0,w,1-r_0\}$, $0<\eta<y_0$.
Write $\Delta=R-R_Z$. The bounds in \eqref{sandwich} hold
with $\varepsilon=-\Delta$ by their pointwise derivation.
By \eqref{early} we have $d(\eta)\le R_Z/(1-\eta)$. Apply
\eqref{three} twice as before to obtain
\[
 m+(\mu+c_0)\Delta+\nu d(w)
 \le a(w)-a(1-r_0)
 \le m+2y_0\left(\frac{R\eta-\Delta}{1-\eta}+d(w)\right).
\]
Thus $\Delta\le 2y_0R\eta/[(1-\eta)(\mu+c_0)+2y_0]$.
For $y_0=0$ take $Z=\{\eta,w,1-r_0\}$ with $0<\eta<w$.
Now $m=\alpha$ and
$a(w)-a(1-r_0)\le a(\eta)\le\alpha/(1-\eta)$, giving
$\Delta\le\alpha\eta/[(1-\eta)(\mu+c_0)]$.
Let $\eta\downarrow0$ in either case.
\end{proof}

The statement uses a supremum over the locations. It does not require a
test at zero or assert that one fixed set of four nulls attains the value.

\subsection{What changes when the nulls stay away from the boundary}
Let $R(\eta)$ denote the optimal value for nulls in $[\eta,1-\eta]$,
still allowing all alternatives. For $0\le\eta<u$ define
\[
 U_\eta(S)=\min_{\eta\le y\le u}
       \left\{a^*(y)+\frac{2yS}{1-\eta}\right\},\quad
 V_\eta(S)=\frac{\alpha-\eta {\mathcal L}_S}{1-\eta},\quad
 M_\eta(S)=\min\{U_\eta(S),V_\eta(S)\}.
\]
Use the left formula for $a^*$ at $u=1/2$ and put $D=\mu+c_0$
with the contacts at the full optimum as in \thmref{rigidity}.

\begin{theorem}[Restricted nulls]\label{trim}
Fix $0<\alpha\le1/3$ and $R=R_*$. For every $0<\eta<\alpha$, the restricted minimum is attained
and is the unique solution $S\in(0,1/6)$ of
\begin{equation}\label{trimroot}
                       A_S-{\mathcal L}_S=M_\eta(S).
\end{equation}
One has $\alpha^2/200<R(\eta)<R<1/9$ and, for $0<\eta<\theta<\alpha$,
\[
 0<R(\eta)-R(\theta)\le\tfrac34(\theta-\eta).
\]
As $\eta\downarrow0$,
\[
 R-R(\eta)\sim
 \begin{cases}
  \dfrac{2y_0R}{D+2y_0}\,\eta,&R<\alpha,\\[4pt]
  \dfrac{2}{D}\,\eta^2,&R=\alpha,\\[4pt]
  \dfrac{\min\{2(R-\alpha),\alpha-{\mathcal L}\}}{D}\,\eta,&R>\alpha .
 \end{cases}
\]
Consequently $R_Z<R$ for every fixed nonempty finite set of interior
nulls, irrespective of its cardinality.
\end{theorem}

\begin{proof}
For fixed $\eta$ the functions in \eqref{trimroot} are continuous
on $0<S<1/6$ by compact localization as in \thmref{global}.
For fixed $S$ continuity at $\eta=0$ follows by clipping a
minimizing $y$ to $\max\{y,\eta\}$ for an upper bound and
using $U_\eta(S)\ge m_S$ for the converse.
The sum ${\mathcal L}_S+M_\eta(S)$ is strictly increasing in $S$.
For $U_\eta$ this follows by monotonicity and for $V_\eta$ the
coefficient of ${\mathcal L}_S$ in the sum is $(1-2\eta)/(1-\eta)>0$.
At $\eta=0$ we have $M_0(S)=m_S$. At $S=R$ both terms in
the minimum strictly exceed $m$ for positive $\eta$, since
${\mathcal L}<\alpha$, $m\le\alpha$ and $2yR/(1-\eta)>2yR$ on $[\eta,u]$.
First, $R<1/9$. Otherwise $B_R(z)\ge(3\alpha-2z)_++4z/9$
would give ${\mathcal L}\ge2\alpha/3$. Then
$m=A-{\mathcal L}<2(\alpha-{\mathcal L})\le2\alpha/3$, contrary to the lower bound on $m$.
For $s=\alpha^2/200$ and $z=(1-\alpha/10)/2$, the earlier estimate
$B_s(z)\le\alpha/5$ and $z>9/20$ give $G_s(z)>3\alpha/2$.
On the other hand
$U_\eta(s)\le\alpha+2\alpha s/(1-\eta)\le6\alpha/5$ by taking
$y=\alpha$. Thus the residual is positive at $s$ for every
$0<\eta<\alpha$. This proves the common bracket and uniqueness.
At a restricted root $S$, we have ${\mathcal L}_S<\alpha$, since both terms
on the right of \eqref{trimroot} are positive and
$A_S\le\alpha$ if ${\mathcal L}_S\ge\alpha$. Here positivity of $V_\eta(S)$
uses ${\mathcal L}_S\le 3\alpha$ and $\eta<1/3$, while $U_\eta(S)\ge m_S>0$.
Increasing $\eta$ strictly increases both $V_\eta(S)$ and $U_\eta(S)$
at fixed $S$. For the latter evaluate at a minimizer for the larger
cutoff. Hence the root strictly decreases. Continuity at zero follows
from the signs at $R$ and at each fixed positive trial value below $R$.

Use ${\mathcal L}_S,A_S$, the minimizing argument $r_S$ of $B_S$ and the
maximizer $w_S$ of $G_S$. Put
\[
 t_S=u-{\mathcal L}_S/2,\quad j_S=(A_S-\alpha)/(A_S-{\mathcal L}_S),\qquad
 \rho_\eta=\frac{\min\{S,t_S-\eta\}}{1-\eta},\quad
 x_\eta=\frac{t_S-\rho_\eta}{1-\rho_\eta}.
\]
Since $S<R<1/9$ and $\eta<\alpha\le 1/3$,
$\rho_\eta\le S/(1-\eta)<1/6$.
The minimizer of $U_\eta(S)$ is
\[
  \max\left\{\eta,\,1-\sqrt{\frac{1-\alpha}{1-S/(1-\eta)}}\right\}
  \le\alpha<t_S<r_S\le w_S.
\]
The inequality $A_S-{\mathcal L}_S\le V_\eta(S)$ implies
\[
 (1-\eta)(3\alpha-2A_S+{\mathcal L}_S)
 \ge (1-3\eta)(\alpha-{\mathcal L}_S)>0 .
\]

As in \eqref{tableall}, ${\mathcal L}_S<\alpha$ gives
$\eta\le x_\eta<t_S<r_S\le j_S<1/2$ and $r_S\le w_S<1/2$.
Here $x_\eta\ge\eta$ follows from
$\rho_\eta(1-\eta)\le t_S-\eta$.
All comparison nulls below therefore belong to the band.

\paragraph{Necessity.}
Suppose the loss is bounded by $S$. At $w_S$ and $1-r_S$ the bounds
are $a(w_S)\ge A_S+2w_Sd(w_S)/(1-2w_S)$ and $a(1-r_S)\le {\mathcal L}_S$.
Since $d(\eta)\le S/(1-\eta)$, the comparisons at $\eta,y,w_S$
and $y,w_S,1-r_S$ give $A_S-{\mathcal L}_S\le U_\eta(S)$.
If $y=\eta$ use the direct bound on $d(\eta)$.
For the other constraint average the rule with its reflection,
preserving the loss bound by linearity. In the resulting symmetric
rule set $b_0=b(\eta)=a(1-\eta)$. Applying \eqref{three} twice yields
\[
 A_S\le a(w_S)\le
 \frac{\alpha-\eta b_0}{1-\eta}+\min\{b_0,{\mathcal L}_S\}
 \le V_\eta(S)+{\mathcal L}_S .
\]
The last expression is the maximum over $b_0$, attained at ${\mathcal L}_S$.
A strictly better uniform bound would make the comparison at $w_S$
strict in both arguments, contradicting \eqref{trimroot}.

\paragraph{Attainment.}
Restrict \eqref{tableall} to the band, replacing ${\mathcal L},A,t,j,x,\rho$
by ${\mathcal L}_S,A_S,t_S,j_S,x_\eta,\rho_\eta$ and using the same reflection.
The first loss is at most $(1-\eta)\rho_\eta\le S$ and the second
starts at $(1-x_\eta)\rho_\eta$. The later bounds follow from $B_S,G_S$.
For the interval construction alone extend the left half of the table
to zero, replacing $a(z)$ by $a(\max\{z,\eta\})$, and then reflect.
Size and loss outside the band need not be imposed. The initial
valley of $a$ has minimum at least $A_S-{\mathcal L}_S$. Indeed if
$S\le t_S-\eta$, this follows from the definition of $U_\eta(S)$.
Otherwise $x_\eta=\eta$ and $a(\eta)=V_\eta(S)$. Hence the downward
variation of $a$ is at most $a(\eta)$, which suffices.
The same bounds and monotonicity as in the unrestricted construction
apply to $b,d,e$.

On the first two pieces of $c$, respectively, we have the identities
\begin{align*}
 2h^2(3\alpha/2-c)
   &=\alpha(1-3z)^2+(2-6\alpha)z^2+4\rho_\eta zh,\\
 2h^2(c-\alpha/2)
   &=\alpha(1-2z)^2+(2-5\alpha)z^2+2{\mathcal L}_Sz .
\end{align*}
Both right sides are nonnegative. On the first piece the peak is at
$\max\{0,(\alpha-\rho_\eta)/(1-\rho_\eta)\}$. On the second piece
the minimum is at $\max\{x_\eta,(t_S-\alpha)/(1-t_S)\}$.
The bound $3\alpha-2A_S+{\mathcal L}_S>0$ gives the subsequent increase,
continued by the reflected $e$. Thus there is only one decreasing
stretch, whose total drop is at most $\alpha=c(0)$. This proves
interval realizability on the entire stated range of cutoffs.

\paragraph{A uniform modulus.}
For $0<\eta<\theta<\alpha$,
\[
 0<R(\eta)-R(\theta)\le\tfrac34(\theta-\eta).
\]
To prove the upper bound let $S=R(\eta)$, $T=R(\theta)$, and take
$r=r_S>\alpha$. Evaluating $B_T$ at $r$ shows
${\mathcal L}_S-{\mathcal L}_T\ge4r(S-T)/(1-2r)$. Moreover $A_T\ge A_S$.
At fixed cutoff $\theta$ the branch $U_\theta$ is nondecreasing,
and the coefficient of ${\mathcal L}$ in ${\mathcal L}+V_\theta$ is
$(1-2\theta)/(1-\theta)$. Hence
\[
 4\alpha(S-T)
 \le (1-2\theta)({\mathcal L}_S-{\mathcal L}_T)
 \le (1-\theta)[M_\theta(S)-M_\eta(S)] .
\]
For the latter difference, use the branch active at $(S,\eta)$.
The $V$ branch gives at most
$(\theta-\eta)(\alpha-{\mathcal L}_S)/(1-\eta)$ after multiplication by
$1-\theta$.

In the $U$ case let $y$ minimize at $(S,\eta)$, so
$\eta\le y\le\alpha$. Evaluating at $\max\{y,\theta\}$ for the
larger cutoff gives
\[
 (1-\theta)[U_\theta(S)-U_\eta(S)]
 \le 2\left(S+y+\frac{yS}{1-\eta}\right)(\theta-\eta).
\]
Indeed the change of the coefficient at fixed $y$ contributes
$2yS(\theta-\eta)/(1-\eta)$, and if $y<\theta$ the further
difference is
$2(\theta-y)[S+\theta-(\alpha-y)/(1-y)]
\le 2(\theta-y)(S+y)$.
If $y=\eta$, activity of $U$ gives $2(S+y)\le3\alpha-{\mathcal L}_S$,
and $2yS/(1-\eta)\le3\alpha S\le {\mathcal L}_S$.
Otherwise comparing at $\eta$ yields
$1-\alpha\le (1-\eta-S)(1-y)$, hence
$S+y\le\alpha+Sy$. Since $S<1/9$, the coefficient is at most
$2\alpha+5Sy\le3\alpha$ in this case as well.
This proves the asserted bound.

\paragraph{Size of the improvement.}
Write $\Delta=R-S$. Uniqueness of $r_0,w$ and compact localization
imply $r_S\to r_0$, $w_S\to w$. Evaluating the affine functions of
$S$ at the old and new extremizers bounds each difference quotient
between its two corresponding slopes. Hence
\[
 A_S-{\mathcal L}_S=m+D\Delta+o(\Delta).
\]
This argument applies also at a kink. If $R<\alpha$ then $m<\alpha$
and $y_0>0$. The first branch $U_\eta$ is active and the same
slope argument gives
$M_\eta(S)=m+2y_0(R\eta-\Delta)+o(\eta+\Delta)$.
If $R>\alpha$, then $y=\eta$ for small $\eta$, giving
\[
 U_\eta(S)-\alpha=\frac{2\eta(S-\alpha+\eta)}{1-\eta},\qquad
 V_\eta(S)-\alpha=\frac{\eta(\alpha-{\mathcal L}_S)}{1-\eta}.
\]
These expressions give the claimed linear terms.
If $R=\alpha$, evaluating the first branch at $\eta$ gives
$M_\eta(S)-\alpha\le 2\eta^2/(1-\eta)$, whence $\Delta=O(\eta^2)$.
Now $S/(1-\eta)>\alpha$, so $y=\eta$ and the same display applies.
The first branch is smaller and gives the quadratic term.
Every fixed finite grid fits inside such a band, proving strictness.
\end{proof}

For each $0<\eta<\alpha$, the band value itself
can be certified on at most five nulls. For the first branch use
$\{\eta,y,w_S,1-r_S\}$. For the second branch use
$\{\eta,1-\eta,w_S,1-w_S,1-r_S\}$.
Indeed if a rule improved strictly on $S$ there, write $b_0=b(\eta)$,
$a_1=a(1-\eta)$. The two comparisons at $w_S$ give
\[
 A_S<\frac{\alpha-\eta b_0}{1-\eta}+\min\{a_1,{\mathcal L}_S\}.
\]
The reflected comparison at $1-w_S$ gives
$A_S<(\alpha-\eta a_1)/(1-\eta)+b_0$.
Since $A_S=V_\eta(S)+{\mathcal L}_S$, the first forces $b_0<{\mathcal L}_S$.
Together they require
$a_1-{\mathcal L}_S>\eta(b_0-{\mathcal L}_S)/(1-\eta)$ and
$b_0-{\mathcal L}_S>\eta(a_1-{\mathcal L}_S)/(1-\eta)$, a contradiction.

\subsection{Dense and separated families of nulls}
The four locations can be selected from any prescribed dense
subset of $(0,1)$, even a countable one. The competing tests can
be discontinuous, so a continuity argument for a fixed test would
require extra care.

\begin{prop}[Changing the set of nulls]\label{dense}
Let $0<\alpha\le1/3$ and $\varnothing\ne Z\subset(0,1)$.
Define $R_Z$ as for a finite grid, using a supremum over nulls.
The minimum is attained and
\[
 R_Z=R_{\overline Z\cap(0,1)}
 =\sup_{\varnothing\ne F\subset Z,\ |F|<\infty}R_F .
\]
For every positive integer $k$, the supremum over $1\le |F|\le k$
is unchanged by replacing $Z$ with its relative closure.
If $Z$ is dense, $R_Z=R_*$ and the four-point formula of
Corollary~\ref{four} holds within $Z$, with three points
when $R_*\ge\alpha$. If $Z$ stays a positive distance from
both endpoints, then $R_Z<R_*$.
\end{prop}
\begin{proof}
Use five profiles on $[0,1]$, extending any realizing intervals
to this domain by leaving both endpoints out. By Lemma~\ref{variation}
the profile space is compact in the product topology. Indeed the
variation bound is an intersection of closed finite-partition
inequalities. The constraints at each fixed null are closed in
the five coordinates there and the candidate cost. Intersecting
with costs in $[0,R_*]$ gives attainment. At a common cost,
feasibility on every finite subset gives feasibility on the
whole set by the finite intersection property. This proves the
finite-subset formula.

For the assertion with $k$ fixed take a grid $F$ of at most $k$
points in the relative closure. Approximate each of its points
by a sequence in $Z$ staying on one side of $1/2$, allowing
equality. Keep all other points of $[0,1]$ fixed. At stage $n$
use a rule for the approximating grid at the common upper bound
on the costs of $k$ or fewer points in $Z$. Compose its profiles
with this point substitution. Take a pointwise convergent subnet
in the ambient product of unit intervals. The substitution
preserves order eventually on each fixed finite partition, so
the limiting profiles satisfy all variation inequalities. At a
moving grid point the size, slope and sign constraints pass to
the limit. So does the power comparison, using the continuous
one-sided formula for the pointwise optimum and reflection on
the right. At $1/2$ both limiting rows are optimal. This gives
feasibility on $F$ at the same bound. The opposite inequality
is inclusion. Taking the supremum over $k$ proves the closure
assertion. The dense case follows from Corollary~\ref{four}
and $y_0=0$ when $R_*\ge\alpha$. In the separated case simply
restrict an optimizer from a band in \thmref{trim}.
\end{proof}

\subsection{The least number of proposed values}\label{sec:cardinality}
\begin{theorem}[Sharp grid cardinality]\label{thm:minimal}
Let $0<\alpha\le1/3$ and let $E$ be any dense subset of $(0,1)$.
The least positive integer $k$ for which
\[
 R_*=\sup_{F\subset E,\ 1\le |F|\le k} R_F
\]
is three if $R_*\ge\alpha$ and four if $R_*<\alpha$.
Equivalently, three points suffice exactly when
$\alpha\le (\sqrt5-2)^2/[6+3(\sqrt5-2)^2]$.
In the four-point range a common bound strictly below $R_*$ applies
to every grid of at most three points.
\end{theorem}
\begin{proof}
The explicit cutoff follows from the transition criterion in
\secref{fair}, by solving $k+4\sqrt{k}\le1$ for $k=6\alpha/(1-3\alpha)$
when $\alpha<1/3$. At $1/3$ the bound $R_*\le1/6$ applies.
The upper bounds are in Proposition~\ref{dense}. On an ordered
triple, three exclusion probabilities $p,q,r$ can be realized
exactly when $q\le p+r$. Indeed, split the triple into the decreasing
part $(p,\min(p,q),0)$ and the increasing part $(0,q-\min(p,q),r)$.
Use the first as a lower cut on the uniform randomizer and one minus
the second as the upper cut, extending the cuts by steps.
The construction applies to all five records. Any two rows are
compatible, by repeating the second, so every one- or two-point
minimum is zero.

Suppose $R=R_*<\alpha$. We have $m=A-{\mathcal L}<\alpha$. Put
\[
 \lambda=\frac{\alpha-m}{4\alpha},\qquad
 S=(1-\lambda)R,\quad K=(1-\lambda){\mathcal L},\quad
 C=(1-\lambda)A+2\lambda\alpha .
\]
Then $0<K\le 2\alpha/3$, $\alpha<C<2\alpha-K$ and $C-K<\alpha$.
For $0\le z<1/2$, $B_S(z)\ge(1-\lambda)B_R(z)\ge K$,
so $G_S(z)\le(1-\lambda)A+\lambda\alpha/(1-z)\le C$.

For $0<z\le1/2$ and $h=1-z$ take
\[
 b=\max\{3\alpha-2z,K,C-(C-\alpha)/z\},\quad
 a=\frac{\alpha-zb}{h},\quad c=\frac{3\alpha-a}{2h},\quad
 d=0,\quad e=\frac{3\alpha-b}{2z}.
\]
Reflect for $z>1/2$. These rows have loss at most $S$, since
$b\le B_S(z)$ strictly to the left of the center, and $d=0$
suffices at the center. To check feasibility, on the left we have
$K\le b\le3\alpha$, $a\le C$ and $e\le1$. Either $b=3\alpha-2z$,
giving $e=1$, $a\ge2\alpha/3$ and $c=(\alpha-z^2)/h^2\le2\alpha$,
or $b\le 2\alpha-C<\alpha$, giving $a\ge\alpha$, $e\ge\alpha$
and $c\le2\alpha$. The first bound on $a$ follows by minimizing
$2z^2-7\alpha z/3+\alpha/3$, whose minimum is nonnegative for
$\alpha\le1/3$. The first bound on $c$ follows from
$2\alpha h^2-\alpha+z^2=\alpha(1-2z)^2+(1-2\alpha)z^2$.
In both cases $h^2c=\alpha-z^2e\ge\alpha-3\alpha z/2\ge\alpha h^2$.
The size and derivative equations follow by substitution and the
gain is nonnegative.

For $0<y<z<1$ these rows satisfy
\[
 a(y)-a(z)\le C-K,\qquad c(y)-c(z)\le\alpha.
\]
For $y\le1/2$ use the bounds just proved. On the right, $a(y)$
is the reflected $b$, hence either at most $\alpha$ or on the
increasing reflected line $3\alpha-2(1-y)$.
Also $c$ increases weakly there since on the left $e$ is one
until the line ceases to dominate, after which $b$ is nondecreasing.

Set $\eta=\min\{K/2,\alpha-(C-K)\}\in(0,\alpha)$. On a triple
$x<y<z$ with $x\le\eta$, use the pointwise best row at $x$
and the preceding rows at $y,z$. At $x$ we have
$a\ge\alpha-x$, $b\ge3\alpha-2x$, $c\ge\alpha$, $d=0$ and $e=1$.
The two difference bounds give the required comparisons for $a,c$.
For $b$ use $b(y)\le3\alpha$ and $b(z)\ge K$, and for $d,e$
the comparisons are immediate. The reflected construction works if
$1-z\le\eta$. All remaining triples lie in the closed band, so
$\max\{S,R(\eta)\}<R$ is the desired common bound.
\end{proof}

\subsection{When the pointwise optima themselves are intervals}\label{sec:high}
\begin{theorem}[Upper levels in the balanced experiment]\label{thm:high}
Suppose $q=1/2$, $\delta=0$ and $1/3<\alpha<1$.
The minimum maximum loss is zero precisely for
\[
 \alpha\in\left[\frac{34-4\sqrt{11}}{49},\frac12\right]
             \ \cup\ \left[\frac35,1\right).
\]
At every other level in this range a fixed three-point grid already
has strictly positive minimum loss.
\end{theorem}
\begin{proof}
Write $h=1-z$. For $0<z\le1/2$ the candidate is
\[
\begin{gathered} e=1,\qquad d=\max\left\{0,\frac{3\alpha-1-2z}{2h},
                               1-\frac{1-\alpha}{2zh}\right\},
 \\ b=3\alpha-2z-2hd,\quad
 a=\frac{\alpha-zb}{h},\quad c=\frac{\alpha-2zhd-z^2}{h^2}.\end{gathered}
\]
For $z>1/2$ reflect the row. Every feasible row has $d$ at least
as large, by $b,c,e\le1$. The difference between the candidate's
power and that of any other feasible row at the alternative $1$ is
\[
 (1-2z)(1-e')/2+h(d'-d).
\]
Since power is quadratic with vertex at the null, this proves
optimality at all alternatives once feasibility is checked.
For $z<1/2$ equality forces the entire row. At $1/2$ it forces $d$.

Here are the three pieces, with coincident formulas at ties.
Write $t=(3\alpha-1)/2$. In order of increasing $z$ they are
\[
\setlength{\arraycolsep}{1.4pt}\begin{array}{c|cccc}
 & b & a & c & d \\ \hline
 b=1 & 1 & (\alpha-z)/h &
  [\alpha-(3\alpha-1)z+z^2]/h^2 & (t-z)/h \\
 d=0 & 3\alpha-2z & (\alpha-3\alpha z+2z^2)/h &
   (\alpha-z^2)/h^2 & 0 \\
 c=1 & 3\alpha-2+(1-\alpha)/z &
   [2\alpha-1-(3\alpha-2)z]/h & 1 & 1-(1-\alpha)/(2zh)
\end{array}
\]
The first piece ends at $\min(t,1/3)$.
For $\alpha\le1/2$ the middle piece continues to the center.
For $1/2<\alpha<5/9$ it ends at the solution of
$1-2zh=\alpha$ in $(1/3,1/2)$.
For $\alpha\ge5/9$ the third follows the first directly.
Indeed the difference of the last two nonzero candidates for $d$,
in their displayed order, is $(1-\alpha)(1-3z)/(2zh)$.

On the first piece $a$ decreases, $c$ increases and $0\le d\le t<1$.
Here $a\ge0$ since $z\le1/3$ and $c\le1$ since
$h^2(1-c)=(1-\alpha)(1-3z)$. On the middle piece $b$ decreases,
$a$ stays in $[0,1]$ since
$\alpha-3\alpha z+2z^2\ge\alpha-9\alpha^2/8>0$
and $\alpha-zb\le h$ (equivalently
$(1-\alpha)+z(3\alpha-1)-2z^2\ge0$, by concavity).
Also $0\le c\le1$ by the branch condition. On the last piece
$a$ increases to $\alpha$, $b$ decreases to $\alpha$, and $d$
increases to $2\alpha-1$. The gain is nonnegative on all pieces.
Indeed $h^2(c+1-2d)=\alpha+1-2z-2hd$ equals $2(1-\alpha)$
on the first piece, and the other cases follow from $d=0$ or $c=1$.

Consider $1/3<\alpha\le1/2$. On the left $a$ decreases until
$u=1-\sqrt{1-\alpha}$ and then increases to $1-\alpha$.
Indeed $t\le u$ and the derivative on the middle piece has the sign
of $2z-z^2-\alpha$. At $u$ its value is $T=\alpha-2u^2$.
Immediately to the right of the center it starts at $3\alpha-1$
and increases. Thus the variation criterion for $a$ is precisely
\[
 1-\alpha\le T+3\alpha-1.
\]
Equivalently $4\sqrt{1-\alpha}\ge6-7\alpha$, giving the first
interval of the theorem. Reflection gives the same criterion for $b$.
The symmetric $d$ has a single valley. On the left $c$ rises to
$\alpha/(1-\alpha)$ at $z=\alpha$, then falls to $4\alpha-1$,
and on the right it equals one. Its total decrease is
$(1-2\alpha)^2/(1-\alpha)\le\alpha$ on this range,
and reflection handles $e$.

For $1/2<\alpha<1$ the three nulls $1/3,1/2,2/3$ require
\[
 2\alpha-1\le 2\max\{0,(9\alpha-5)/4\}
\]
by \eqref{three} for $d$. This is equivalent to $\alpha\ge3/5$.
For these remaining levels $a$ has one valley at $1/3$, $c$ is
nondecreasing, and $b,e$ follow by reflection.
The symmetric $d$ has minima at $1/3,2/3$ and its total decrease
is $d(0)+d(1/2)-2d(1/3)\le d(0)$.
Lemma~\ref{variation} gives simultaneous realization in both
admissible ranges. The center row has been taken from the left.

If the first criterion fails strictly, use $u$ and two points
arbitrarily close to the center on opposite sides. For sufficiently
close points, \eqref{three} fails strictly for the forced $a$ values.
If the second fails, use the three displayed nulls for $d$.
On either fixed grid the feasible set of rows is compact, hence
the impossibility of zero loss gives a strictly positive lower bound.
For completeness, the full infimum is attained by the same compact
profile argument as in Proposition~\ref{dense}, using the constant
row with all entries $\alpha$ for an initial finite upper bound.
\end{proof}

\begin{theorem}[Exact positive loss above one half]\label{thm:gapupper}
If $1/2<\alpha<3/5$, put $s=\min\{(3\alpha-1)/2,1/3\}$.
The three-point problem on $\{s,1/2,1-s\}$ has the same minimum
as the full problem, namely
\[
 \begin{cases}
 3(1-\alpha)(\alpha-1/2)/2,&1/2<\alpha\le5/9,\\
 (3-5\alpha)/6,&5/9\le\alpha<3/5.
 \end{cases}
\]
\end{theorem}
\begin{proof}
Use a star for the pointwise solution in Theorem~\ref{thm:high}
and set $K=\alpha-1/2$. Every feasible row at the center has
$d(1/2)\ge 2K$, so by \eqref{three} at least one of the outer
two rows has $d\ge K$. Comparing at the farther endpoint yields
the lower bound $R=(1-s)(K-d^*(s))$.

For the upper bound keep $e=1$ and replace $d^*$ by
$d=\max\{K,d^*\}$ on the left, computing $a,b,c$ by the same
equations and reflecting on the right. The maximum loss at any
left null is $h(d-d^*)$ by the power comparison and the quadratic
form. On $z\le s$ the quantity $h(K-d^*)=K-t+(1-K)z$
increases, with $t=(3\alpha-1)/2$. On $[s,1/2]$ the function
$d^*$ is nondecreasing, so the positive part of $h(K-d^*)$ is
nonincreasing. This gives the bound $R$.

For details of feasibility, the replacement acts on the interval
$[x,v]$, where
\[
 x=(t-K)/(1-K)\le 1/3,\qquad
 2v(1-v)=(1-\alpha)/(1-K),\qquad 1/3\le v\le1/2.
\]
On this interval $b=3\alpha-2z-2hK$ decreases and
$a=(\alpha-zb)/h$ decreases and then increases, with either portion
possibly empty. Indeed its derivative has the sign of
$1-\alpha-(1-K)h^2$. Since $b\le1$ and $z\le1/2<\alpha$,
$a\ge0$. Its maximum is at an endpoint. Also
$h^3c'=2(\alpha-K-(1-K)z)\ge0$, and $c$ joins the unchanged
pieces continuously. The gain is nonnegative since $1\ge 2K$.
Thus the full $a$ has one valley, $c$ is nondecreasing, and
reflection covers $b,e$. The symmetric $d$ decreases to $K$,
rises to $2K$ and repeats in reverse order. Its total decrease
is exactly its initial value. This proves interval realization
and substitution of $d^*(s)=(t-s)/(1-s)$ gives the formula.
\end{proof}

\begin{theorem}[The remaining positive range]\label{thm:gaplower}
Let $1/3<\alpha<(34-4\sqrt{11})/49$ and put
$\tau=(3\alpha-1)/2$. For $0<R\le1/25$ use
$\rho=R/(1-\tau)$ and
\[
 \begin{split}
 B_R(z)&=3\alpha-2z+4Rz/(1-2z),\qquad
 G_R(z)=(\alpha-zB_R(z))/(1-z),\\
 M_\rho(z)&=(\alpha-z(3\alpha-2z))/(1-z)+2\rho z.
 \end{split}
\]
Let ${\mathcal L}_R,A_R$ be the minimum of $B_R$ and maximum of $G_R$ on
$[0,1/2)$, and $m_\rho$ the minimum of $M_\rho$ on $[0,1/2]$.
The minimum maximum loss is the unique root in $(0,1/25)$ of
$A_R-{\mathcal L}_R=m_\rho$. A fixed grid of four interior nulls achieves
the same value.
\end{theorem}
\begin{proof}
Here $\alpha<3/7$, $\tau<1/7$ and $\rho<7/150$.
The minimizer of $B_R$ is $r=(1-\sqrt{2R})/2$,
so ${\mathcal L}_R=3\alpha-(1-\sqrt{2R})^2$.
The maximum of $G_R$ is at most $1-\alpha$, since $G_R\le M_0$
and the convex function $M_0$ has endpoint values $\alpha,1-\alpha$.
Also $m_\rho\ge 2\alpha/3$ by
\[
 2z^2-7\alpha z/3+\alpha/3
 \ge \alpha/3-49\alpha^2/72>0.
\]
As $R\downarrow0$, $A_R\to1-\alpha$ by testing points approaching
$1/2$ after taking the limit at each fixed point, and
$m_\rho\to T$ with $T$ as in Theorem~\ref{thm:high}.
Thus $A_R-{\mathcal L}_R-m_\rho$ starts strictly positive, since
$1-\alpha>T+3\alpha-1$ in the present range.
At $R=1/25$ it is at most
$2-14\alpha/3-2\sqrt{2}/5+2/25<0$.
The extrema vary continuously by local compact localization away
from the pole. The residual is strictly decreasing since ${\mathcal L}_R$
strictly increases and $A_R,m_\rho$ are nonincreasing and
nondecreasing, respectively.

Fix the root and drop the subscripts of $A,{\mathcal L},m$. Then
$0<{\mathcal L}=A-m\le 1-5\alpha/3$. In fact ${\mathcal L}<\alpha$, since otherwise
$G_R\le\alpha$ and $A-{\mathcal L}\le0$. As in the proof of Theorem~\ref{global}, any maximizer $w$ of
$G_R$ satisfies $r\le w<1/2$ and $A>\alpha$.
The minimizing point $y=1-\sqrt{(1-\alpha)/(1-\rho)}$ of $M_\rho$
satisfies $y>\tau$, since
$(1-\rho)(1-\tau)^2>(1-7/150)(6/7)^2>2/3$.
With $t=(3\alpha-{\mathcal L})/2$, $x=(t-\rho)/(1-\rho)$,
$j=(A-\alpha)/(A-{\mathcal L})$, the same elementary comparisons yield
\[
 \tau<y\le(\alpha-\rho)/(1-\rho)<x<t<r\le j<1/2.
\]
Indeed $t>\alpha$ and $t=r-2Rr/(1-2r)$, while
$G_R(r)\le A\le(\alpha-w{\mathcal L})/(1-w)<2\alpha-{\mathcal L}$.

The lower bound uses $\{\tau,y,w,1-r\}$. At $\tau$ the pointwise
optimum has $d=0$, $e=1$, so a competing cost $S<R$ requires
$d(\tau)\le S/(1-\tau)<\rho$. At $w,r$ the optimum again has
$d=0$, $e=1$, by Theorem~\ref{thm:high}. Therefore \eqref{gap}
and the two comparisons \eqref{three} give
\[
 \begin{split}
 m+\frac{2w}{1-2w}d(w)
 &< a(w)-a(1-r)\\
 &\le a(y)\le M_0(y)+2y\{d(\tau)+d(w)\}
 \le m+2y\,d(w),
 \end{split}
\]
which is impossible.

Use \eqref{tableall} with these parameters and the reconstruction \eqref{rebuild}. On the first piece
replace $d=\rho$ by $\max\{\rho,(\tau-z)/h\}$, where $h=1-z$,
keep $e=1$ and recompute $b,a,c$. This caps $b$ at one.
When the cap is active the row is pointwise optimal.
On the rest of the first piece the loss is
$h\rho-(\tau-z)_+\le(1-\tau)\rho=R$.
On the second piece the loss $t-z$ is at most $t-x=(1-x)\rho<R$.
The remaining pieces have loss at most $R$ by $b\le B_R$,
and reflection and the center convention are unchanged.

For clarity, the cap, if active, ends before $y$ and has decreasing $a$,
by Theorem~\ref{thm:high}. Hence $a$ still reaches its minimum
$m$ on the left at $y$, and the variation calculation for
$a,b$ is unchanged. Both are in $[0,1]$ since $A\le1-\alpha$
and the cap enforces $b\le1$. The mixed column decreases weakly
on the left and $d\le\max\{\tau,\rho\}<1/7$. The equal-pair
column $e$ remains one up to $t$ and then decreases on the left.
For $c$ the cap is increasing, and the derivative signs on the
next two pieces are those in the proof of \thmref{global}.
There is at most one stretch of decrease before $t$, since the
scaled derivative on the first uncapped piece decreases, that on
the second increases, and the change at their join is upwards.
Throughout the uncapped pieces up to $t$
\[
 \alpha-2\rho\le c=\frac{\alpha-z^2}{h^2}-\frac{2zd}{h}
 \le \frac{\alpha}{1-\alpha}.
\]
Indeed $(\alpha-z^2)/h^2\ge\alpha$ for $z\le1/2$ and
$\alpha\ge1/3$, and $d\le\rho$ off the cap. The cap itself has
$c\ge\alpha$ and obeys the same upper bound. After $t$ the argument
$2h^2c'\ge\alpha-{\mathcal L}$ still applies, and the center values
$3\alpha-A,2\alpha,\alpha+A$ are ordered and in $[0,1]$.
Consequently
\[
 V_c^-(1)\le \frac{\alpha}{1-\alpha}-\alpha+2\rho\le\alpha ,
\]
where $\alpha(1-2\alpha)/(1-\alpha)\ge3/28>7/75$
on $[1/3,3/7]$, by concavity and endpoint evaluation.
The gain is nonnegative since $d>0$ only where $e=1$ on the
left. Reflection and Lemma~\ref{variation} complete the proof.
\end{proof}

Figure~\ref{levels-fig} summarizes the level dependence. For example,
the cost is zero at $0.48$, rises to $0.03375$ at $0.55$, and
is zero again at $0.6$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=15.3cm,y=90cm,font=\footnotesize]
\fill[oce!9] (0.42313267,0) rectangle (.5,.041);
\fill[oce!9] (.6,0) rectangle (.66,.041);
\foreach \y in {1,2,3,4} {
 \draw[black!20] (0,\y/100)--(.66,\y/100);
 \node[left] at (0,\y/100) {\y};
}
\draw (0,.041)--(0,0)--(.66,0);
\foreach \x/\t in {0/0,.1/0.1,.2/0.2,.333333/{1/3},.42313267/{\alpha_0},.5/{1/2},.6/{3/5}} {
 \draw (\x,0)--(\x,-.0006) node[below] {$\t$};
}
\node[above right] at (0,.041) {Worst loss in percentage points};
\node[right] at (.66,0) {$\alpha$};
\draw[dashed,black!45] (1/3,0)--(1/3,.041);
\draw[oce,very thick,line join=round] plot coordinates {
(0.00000000,0.000000000) (0.00005000,0.000718522) (0.00025000,0.001597663) (0.00100000,0.003161330) (0.00200000,0.004428983) (0.00400000,0.006175501) (0.00600000,0.007476350) (0.00800000,0.008544764) (0.00903623,0.009036229) (0.01000000,0.009464772) (0.01200000,0.010285802) (0.01400000,0.011032347) (0.01600000,0.011719383) (0.01800000,0.012357348) (0.02000000,0.012953857) (0.02200000,0.013514671) (0.02400000,0.014044271) (0.02600000,0.014546225) (0.02800000,0.015023427) (0.03000000,0.015478265) (0.03200000,0.015912734) (0.03400000,0.016328523) (0.03600000,0.016727073) (0.03800000,0.017109630) (0.04000000,0.017477275) (0.04200000,0.017830956) (0.04400000,0.018171508) (0.04600000,0.018499671) (0.04800000,0.018816104) (0.05000000,0.019121398) (0.05200000,0.019416085) (0.05400000,0.019700643) (0.05600000,0.019975506) (0.05800000,0.020241069) (0.06000000,0.020497692) (0.06200000,0.020745704) (0.06400000,0.020985407) (0.06600000,0.021217077) (0.06800000,0.021440969) (0.07000000,0.021657320) (0.07200000,0.021866345) (0.07400000,0.022068247) (0.07600000,0.022263212) (0.07800000,0.022451414) (0.08000000,0.022633013) (0.08200000,0.022808161) (0.08400000,0.022976996) (0.08600000,0.023139650) (0.08800000,0.023296243) (0.09000000,0.023446890) (0.09200000,0.023591698) (0.09400000,0.023730765) (0.09600000,0.023864184) (0.09800000,0.023992043) (0.10000000,0.024114424) (0.10200000,0.024231402) (0.10400000,0.024343050) (0.10600000,0.024449433) (0.10800000,0.024550616) (0.11000000,0.024646655) (0.11200000,0.024737607) (0.11400000,0.024823522) (0.11600000,0.024904448) (0.11800000,0.024980430) (0.12000000,0.025051508) (0.12200000,0.025117722) (0.12400000,0.025179108) (0.12600000,0.025235697) (0.12800000,0.025287522) (0.13000000,0.025334610) (0.13200000,0.025376986) (0.13400000,0.025414676) (0.13600000,0.025447699) (0.13800000,0.025476075) (0.14000000,0.025499822) (0.14200000,0.025518955) (0.14400000,0.025533488) (0.14600000,0.025543432) (0.14800000,0.025548798) (0.15000000,0.025549593) (0.15200000,0.025545824) (0.15400000,0.025537497) (0.15600000,0.025524614) (0.15800000,0.025507177) (0.16000000,0.025485187) (0.16200000,0.025458642) (0.16400000,0.025427540) (0.16600000,0.025391876) (0.16800000,0.025351645) (0.17000000,0.025306839) (0.17200000,0.025257450) (0.17400000,0.025203468) (0.17600000,0.025144881) (0.17800000,0.025081676) (0.18000000,0.025013840) (0.18200000,0.024941356) (0.18400000,0.024864207) (0.18600000,0.024782375) (0.18800000,0.024695840) (0.19000000,0.024604579) (0.19200000,0.024508571) (0.19400000,0.024407789) (0.19600000,0.024302210) (0.19800000,0.024191804) (0.20000000,0.024076542) (0.20200000,0.023955958) (0.20400000,0.023828212) (0.20600000,0.023693098) (0.20800000,0.023550614) (0.21000000,0.023400758) (0.21200000,0.023243528) (0.21400000,0.023078922) (0.21600000,0.022906940) (0.21800000,0.022727580) (0.22000000,0.022540840) (0.22200000,0.022346721) (0.22400000,0.022145222) (0.22600000,0.021936342) (0.22800000,0.021720081) (0.23000000,0.021496441) (0.23200000,0.021265420) (0.23400000,0.021027021) (0.23600000,0.020781243) (0.23800000,0.020528089) (0.24000000,0.020267559) (0.24200000,0.019999656) (0.24400000,0.019724381) (0.24600000,0.019441737) (0.24800000,0.019151726) (0.25000000,0.018854352) (0.25200000,0.018549616) (0.25400000,0.018237524) (0.25600000,0.017918078) (0.25800000,0.017591283) (0.26000000,0.017257142) (0.26200000,0.016915661) (0.26400000,0.016566845) (0.26600000,0.016210697) (0.26800000,0.015847225) (0.27000000,0.015476434) (0.27200000,0.015098330) (0.27400000,0.014712919) (0.27600000,0.014320209) (0.27800000,0.013920458) (0.28000000,0.013519604) (0.28200000,0.013119772) (0.28400000,0.012720433) (0.28600000,0.012321030) (0.28800000,0.011921088) (0.29000000,0.011526120) (0.29200000,0.011139412) (0.29400000,0.010760863) (0.29600000,0.010390376) (0.29800000,0.010027855) (0.30000000,0.009673205) (0.30200000,0.009326334) (0.30400000,0.008987150) (0.30600000,0.008655565) (0.30800000,0.008331490) (0.31000000,0.008014840) (0.31200000,0.007705529) (0.31400000,0.007403474) (0.31600000,0.007108593) (0.31800000,0.006820806) (0.32000000,0.006540032) (0.32200000,0.006266196) (0.32400000,0.005999218) (0.32600000,0.005739025) (0.32800000,0.005485542) (0.33000000,0.005238696) (0.33200000,0.004998416) (0.33333333,0.004841841) (0.33400000,0.004764583) (0.33600000,0.004537092) (0.33800000,0.004315976) (0.34000000,0.004101165) (0.34200000,0.003892592) (0.34400000,0.003690190) (0.34600000,0.003493894) (0.34800000,0.003303640) (0.35000000,0.003119364) (0.35200000,0.002941003) (0.35400000,0.002768496) (0.35600000,0.002601782) (0.35800000,0.002440802) (0.36000000,0.002285496) (0.36200000,0.002135807) (0.36400000,0.001991678) (0.36600000,0.001853052) (0.36800000,0.001719874) (0.37000000,0.001592089) (0.37200000,0.001469644) (0.37400000,0.001352484) (0.37600000,0.001240559) (0.37800000,0.001133816) (0.38000000,0.001032204) (0.38200000,0.000935673) (0.38400000,0.000844174) (0.38600000,0.000757659) (0.38800000,0.000676078) (0.39000000,0.000599384) (0.39200000,0.000527531) (0.39400000,0.000460473) (0.39600000,0.000398164) (0.39800000,0.000340559) (0.40000000,0.000287613) (0.40200000,0.000239284) (0.40400000,0.000195528) (0.40600000,0.000156302) (0.40800000,0.000121565) (0.41000000,0.000091274) (0.41200000,0.000065390) (0.41400000,0.000043872) (0.41600000,0.000026679) (0.41800000,0.000013773) (0.42000000,0.000005115) (0.42200000,0.000000667) (0.42313267,0.000000000) (0.42400000,0.000000000) (0.42600000,0.000000000) (0.42800000,0.000000000) (0.43000000,0.000000000) (0.43200000,0.000000000) (0.43400000,0.000000000) (0.43600000,0.000000000) (0.43800000,0.000000000) (0.44000000,0.000000000) (0.44200000,0.000000000) (0.44400000,0.000000000) (0.44600000,0.000000000) (0.44800000,0.000000000) (0.45000000,0.000000000) (0.45200000,0.000000000) (0.45400000,0.000000000) (0.45600000,0.000000000) (0.45800000,0.000000000) (0.46000000,0.000000000) (0.46200000,0.000000000) (0.46400000,0.000000000) (0.46600000,0.000000000) (0.46800000,0.000000000) (0.47000000,0.000000000) (0.47200000,0.000000000) (0.47400000,0.000000000) (0.47600000,0.000000000) (0.47800000,0.000000000) (0.48000000,0.000000000) (0.48200000,0.000000000) (0.48400000,0.000000000) (0.48600000,0.000000000) (0.48800000,0.000000000) (0.49000000,0.000000000) (0.49200000,0.000000000) (0.49400000,0.000000000) (0.49600000,0.000000000) (0.49800000,0.000000000) (0.50000000,0.000000000) (0.50200000,0.001494000) (0.50400000,0.002976000) (0.50600000,0.004446000) (0.50800000,0.005904000) (0.51000000,0.007350000) (0.51200000,0.008784000) (0.51400000,0.010206000) (0.51600000,0.011616000) (0.51800000,0.013014000) (0.52000000,0.014400000) (0.52200000,0.015774000) (0.52400000,0.017136000) (0.52600000,0.018486000) (0.52800000,0.019824000) (0.53000000,0.021150000) (0.53200000,0.022464000) (0.53400000,0.023766000) (0.53600000,0.025056000) (0.53800000,0.026334000) (0.54000000,0.027600000) (0.54200000,0.028854000) (0.54400000,0.030096000) (0.54600000,0.031326000) (0.54800000,0.032544000) (0.55000000,0.033750000) (0.55200000,0.034944000) (0.55400000,0.036126000) (0.55555556,0.037037037) (0.55600000,0.036666667) (0.55800000,0.035000000) (0.56000000,0.033333333) (0.56200000,0.031666667) (0.56400000,0.030000000) (0.56600000,0.028333333) (0.56800000,0.026666667) (0.57000000,0.025000000) (0.57200000,0.023333333) (0.57400000,0.021666667) (0.57600000,0.020000000) (0.57800000,0.018333333) (0.58000000,0.016666667) (0.58200000,0.015000000) (0.58400000,0.013333333) (0.58600000,0.011666667) (0.58800000,0.010000000) (0.59000000,0.008333333) (0.59200000,0.006666667) (0.59400000,0.005000000) (0.59600000,0.003333333) (0.59800000,0.001666667) (0.60000000,0.000000000) (0.60200000,0.000000000) (0.60400000,0.000000000) (0.60600000,0.000000000) (0.60800000,0.000000000) (0.61000000,0.000000000) (0.61200000,0.000000000) (0.61400000,0.000000000) (0.61600000,0.000000000) (0.61800000,0.000000000) (0.62000000,0.000000000) (0.62200000,0.000000000) (0.62400000,0.000000000) (0.62600000,0.000000000) (0.62800000,0.000000000) (0.63000000,0.000000000) (0.63200000,0.000000000) (0.63400000,0.000000000) (0.63600000,0.000000000) (0.63800000,0.000000000) (0.64000000,0.000000000) (0.64200000,0.000000000) (0.64400000,0.000000000) (0.64600000,0.000000000) (0.64800000,0.000000000) (0.65000000,0.000000000) (0.65200000,0.000000000) (0.65400000,0.000000000) (0.65600000,0.000000000) (0.65800000,0.000000000) (0.66000000,0.000000000)};
\fill[rust] (5/9,1/27) circle (1.6pt);
\node[above] at (5/9,1/27) {$1/27$};
\end{tikzpicture}
\caption{Balanced sampling, exact conditional size. Shading marks
zero loss starting at $\alpha_0=(34-4\sqrt{11})/49$ and again
at $3/5$, continuing to one. The red point has level $5/9$.
Curves below $\alpha_0$ are numerical evaluations of the two
scalar equations.}\label{levels-fig}
\end{figure}

\section{Unequal mixing at exact conditional size}\label{mix}
Throughout this section $0<q<1$, $f=1-q$, $\delta=0$ and
\[
 \lambda=\frac{f}{2q},\qquad u=(1+\lambda)\alpha,\qquad h=1-z.
\]
We give two extensions of \secref{fair}. The first gives a scalar
equation over a range of levels when $q\ge1/3$. The second gives
a closed form at small levels for every fixed $q$, including $q<1/3$.
In both results the loss is over all alternatives, the comparison
class consists of all pointwise feasible tests, and one uniform
variate suffices for attainment.

\subsection{A scalar equation for $q\ge 1/3$}
Suppose that
\begin{equation}\label{mix-band}
 0<\lambda\le 1,\qquad 0<\alpha\le
 \min\left\{\frac{\lambda}{1+\lambda},\frac1{2(1+\lambda)}\right\}.
\end{equation}
This includes $0<\alpha\le\min(q,f)/2$ for these mixing laws.
It implies $\alpha\le1/3$ and $u\le1/2$. On $0<z\le1/2$ let
\[
 b^*(z)=(u-z)_+/\lambda,\quad
 a^*(z)=(\alpha-zb^*(z))/h,\quad e^*(z)=\min(1,u/z).
\]
Use one-sided limits at zero. With $d^*=0$ and
$c^*=(\alpha-z^2e^*)/h^2$ these form an optimal row. In fact
$b^*\le u/\lambda\le1$, $a^*\le 2\alpha$ and on $[0,u]$
\[
 a^*(z)=\alpha-\frac{z(\alpha-z)}{\lambda h}
     \ge\alpha-\frac{\alpha^2}{4\lambda(1-\alpha)}
     \ge3\alpha/4.
\]
The first bound from below need only be checked at $z\le\alpha$.
For $c^*$ use $z^2e^*\le uz\le\alpha$ and the upper bounds
$\alpha/(1-\alpha)$ before $u$ and $\alpha/h$ thereafter.
Optimality follows from \eqref{Drow} since $e\le e^*$, $d\ge0$.
The normalized endpoint loss $g_z=\ell_z/(2q)$ satisfies
\begin{align}
 2z g_z&=\lambda(1-2z)(b-b^*)+hd,\label{mix-id}\\
 g_z&=(1-2z)(1-e)/2+hd\qquad (z\le u).\label{mix-early}
\end{align}
The endpoint $p=1$ dominates on the left, and reflection gives
the corresponding assertion at $p=0$ on the right.

For $0<r\le 1/2$ and $0\le z<1/2$ define
\[
 B_r(z)=b^*(z)+\frac{2rz}{\lambda(1-2z)},\qquad
 G_r(z)=\frac{\alpha-zB_r(z)}{1-z}.
\]
Put
\[
 {\mathcal L}_r=\min B_r,\qquad A_r=\max G_r,\qquad
 m_r=\min_{0\le y\le u}\{a^*(y)+ry/\lambda\}.
\]
\begin{theorem}\label{mix-root}
Under \eqref{mix-band}, $\min_I R_{\rm all}(I)=2q r_*$, where
$r_*$ is the unique root in $(0,1/2)$ of
\[
                  A_r-{\mathcal L}_r=m_r .
\]
The lower bound uses only the three-point inequalities on $a,d$
in addition to the pointwise test conditions.
\end{theorem}
\begin{proof}
The extrema in $A_r,{\mathcal L}_r$ are attained away from $1/2$, locally
uniformly for $r>0$, by the divergent penalty. Thus all three
extrema are continuous. Differentiating $B_r$ gives its minimizer
$s=\min\{u,(1-\sqrt{2r})/2\}$, positive for $r<1/2$. Comparing
at the larger parameter's minimizer shows ${\mathcal L}_r$ strictly increases
on this open range. Since $A_r$ decreases weakly and $m_r$ increases
weakly, the difference $A_r-{\mathcal L}_r-m_r$ decreases strictly. As
$r\downarrow0$, $A_r\to2\alpha$, ${\mathcal L}_r\to0$ by testing fixed
$z$ arbitrarily near $1/2$ and using $G_r\le\alpha/h$, $B_r\ge0$.
At $r=1/2$, ${\mathcal L}_r=u/\lambda>\alpha$, $A_r=\alpha$.
Since $3\alpha/4\le m_r\le\alpha$, the root exists and is unique.

Fix the root $r$, omit subscripts and let $w$ maximize $G_r$.
We have ${\mathcal L}<\alpha$, since otherwise $A=\alpha$.
The strictly increasing majorant $(\alpha-z{\mathcal L})/h$ of $G_r$ is
exact at $s$. Hence $w\ge s$, $\alpha<A<2\alpha-{\mathcal L}$. Set
\[
 \rho=\min(r,\alpha),\qquad t=u-\lambda {\mathcal L},\qquad
 x=\frac{t-\rho}{1-\rho},\qquad j=\frac{A-\alpha}{A-{\mathcal L}}.
\]
Then $\alpha<t<s\le j<1/2$, since $s-t=2rs/(1-2s)>0$
and $G_r(s)\le A$. Also ${\mathcal L}=\alpha-m(1-j)\ge\alpha j$.
The minimizer in $m$ is
$y_0=1-\sqrt{(1-\alpha)/(1-\rho)}$ by differentiation, and
$0\le y_0\le(\alpha-\rho)/(1-\rho)<x\le t$.

Suppose a competitor has normalized cost at most $r'$ with $0<r'<r$.
By \eqref{mix-id} and reflection,
\[
 a(1-s)\le B_{r'}(s)<{\mathcal L},\qquad
 a(w)\ge A+\frac{w}{\lambda(1-2w)}d(w).
\]
By \eqref{mix-early}, $\limsup_{z\downarrow0}d(z)\le r'$.
For $0<y<\min(w,u)$ the inequality $e(y)\le1$ and \eqref{three}
on $d$ give
\[
 a(y)\le a^*(y)+y d(y)/\lambda
       \le a^*(y)+y(r'+d(w))/\lambda .
\]
Now $a(w)\le a(y)+a(1-s)$. Use $y=y_0$ or take
$y\downarrow0$ if $y_0=0$. The fixed strict gap
${\mathcal L}-B_{r'}(s)>0$ and $w/(1-2w)\ge y_0$ imply $A-{\mathcal L}<m$.

For attainment use the left table
\[
\begin{array}{c|cc}
\toprule z & b & d\\ \midrule
(0,x] &(u-z-h\rho)/\lambda &\rho\\
(x,t] & {\mathcal L} &(t-z)/h\\
(t,j] & {\mathcal L} &0\\
(j,1/2) & A-(A-\alpha)/z &0\\
\{1/2\} &\alpha &0\\
\bottomrule
\end{array}\qquad
\begin{aligned}
 a&=(\alpha-zb)/h,\\
 c&=(u-\lambda a-zd)/h,\\
 e&=(u-\lambda b-hd)/z .
\end{aligned}
\]
Reflect on the right. These equations give \eqref{rows}--\eqref{brow}.
On the first two pieces $e=1$, with $g_z=h\rho$ and $g_z=t-z$,
respectively, both at most $r$. Subsequently $d=0$ and
$b=\max\{{\mathcal L},A-(A-\alpha)/z\}\le B_r(z)$ before the center.
At the center the loss vanishes. The first column $a$ has
minimum $m$ at $y_0$, then increases weakly to $A$.
The column $b$ decreases to ${\mathcal L}$, then increases weakly to $2\alpha-A$.
Thus $a,b$ lie in $[0,1]$, using $b(0+)=(u-\rho)/\lambda\le1$.
The downward variation of $a$ on the whole interval is
$\alpha-m+A-{\mathcal L}=\alpha$. Reflection handles $b$.
The symmetric $d$ decreases to zero on the left.
The column $e$ equals $1$, then $t/z$, then
$(\alpha-J)/z+J/z^2$ with $J=\lambda(A-\alpha)\in(0,\alpha)$.
It decreases weakly to $2(\alpha+J)$ before the center.

We give details for $c$, since for unequal mixing a second descent
can occur. Its first two pieces are
\[
 c_1=\frac{\alpha-2zh\rho-z^2}{h^2},\qquad
 c_2=\frac{\alpha-2zt+z^2}{h^2}.
\]
Both are at most $(\alpha-z^2)/h^2\le\alpha/(1-\alpha)$.
In fact $c_2\ge4\alpha/5$. To see this, ${\mathcal L}\ge\alpha j$
implies $t(1+u-\alpha)\le u$, so
\[
 t\le\min\{2\alpha/(1+\alpha),1/(3-2\alpha)\},\qquad
 (5t-4\alpha)^2\le\alpha(5-4\alpha).
\]
For $\alpha\le1/4$ substitute the first upper bound in the
squared inequality. The difference after multiplication by
$(1+\alpha)^2$ is $5\alpha(1-\alpha)^2(1-4\alpha)$.
For $\alpha\ge1/4$ the second upper bound gives
$5t-4\alpha\le1$ and $\alpha(5-4\alpha)\ge1$.
Completing the square in $5h^2(c_2-4\alpha/5)$ proves the claim.
The signs of $h^3c'_1,h^3c'_2$ are those of
$\alpha-\rho-(1-\rho)z$ and $\alpha-t+(1-t)z$, respectively.
Consequently the minimum of $c_1$ is at an endpoint and the first
two pieces together have at most one stretch of decrease.
Their total decrease is at most $\alpha/(1-\alpha)-4\alpha/5$.

On $[t,j]$, $c_3=(\alpha-tz)/h^2\ge\alpha$, since
$t\le\alpha+\lambda\alpha(1-j)\le\alpha(2-z)$.
The derivative has sign $2\alpha-t(1+z)$.
If $\lambda\le2/3$, then $\lambda(1+j)\le1$ and
$t(1+j)\le2\alpha$, giving no decrease.
Otherwise $\alpha\le3/10$. Wherever the derivative is nonpositive,
\[
 c_3\le\frac{\alpha}{1-z^2}\le 4\alpha/3.
\]
Thus a second descent costs at most $\alpha/3$. In both cases
the combined downward variation is at most $\alpha$, using
$1/(1-\alpha)\le3/2$ in the first and $1/(1-\alpha)\le10/7$
in the second. The last piece $c_4=(\alpha-J)/h$ increases
to $2(\alpha-J)$. This and the bounds at a possible turning point
show $0\le c\le1$. At the center $c$ passes through $2\alpha$ to
$2(\alpha+J)$, then increases weakly by reflection of $e$.
Reflection also gives the variation bound for $e$. Finally $d>0$
only when $c$ or $e$ equals one, and $2d\le2\alpha\le1$.
All rows are feasible. Lemma~\ref{variation} realizes the columns.
\end{proof}

\subsection{An exact branch for every mixing probability}
For $0<q<1$, $0<\alpha\le\min(q,f)/2$ write
\[
 y=\sqrt{\frac{u}{1-2u}},\qquad
 R=\frac{f\alpha}{2y^2+4y}.
\]
Here $u\le(1+q)/4<1/2$.
\begin{theorem}\label{mix-small}
Suppose
\begin{equation}\label{mix-rad}
 y\le1/4,\qquad (1+q)y\le2q,\qquad
 (1+q)(2y^2+4y)\le f .
\end{equation}
Then $\min_I R_{\rm all}(I)=R$. In this range the three-point
inequality on $a$ alone, with the pointwise test conditions, gives
the full lower bound. These hypotheses hold, in particular, for
\[
 0<\alpha\le\frac{q}{1+q}
       \min\{q/2,(1-q)/10\}^2.
\]
Consequently for each fixed $q\in(0,1)$,
\[
 \min_I R_{\rm all}(I)\sim
 \frac{1-q}{4}\sqrt{\frac{2q}{1+q}}\,\sqrt\alpha
 \qquad(\alpha\downarrow0).
\]
\end{theorem}
\begin{proof}
For the explicit sufficient bound set $b_0=\min\{q/2,f/10\}$.
Then $2\alpha\le2u\le b_0^2$ and $y\le b_0$, which gives
\eqref{mix-rad}. For general \eqref{mix-rad} put
\[
 w=\frac{y}{1+2y},\qquad j=\frac{y}{2+y},\qquad
 {\mathcal L}=\alpha j,\qquad J=(u-\alpha)j=\lambda {\mathcal L},\qquad t=u-J .
\]
We have $0<t<u\le j\le w<1/2$ and $j\le1/4$ since
$u\le y^2\le y/4$. Further $uy\le\alpha$ implies
$uw\le\alpha$ and $uj\le\alpha/2\le\alpha(1-j)^2$.
The following identities locate the two binding nulls:
\begin{align*}
 f{\mathcal L}(1-2u)&=2Ru,\\
 2Rz^2-f\{\alpha z-{\mathcal L}(1-z)\}(1-2z)&=2R\{(1+2y)z-y\}^2.
\end{align*}
For the first use $f{\mathcal L}=2Ry^2$. For a left row and any feasible
comparison row denoted by hats, the difference $\Delta$ of their
powers at $p=1$ (comparison minus row) satisfies
\begin{align*}
 2z\Delta&=f(1-2z)(b-\hat b)+2qh(d-\hat d),\\
 \Delta&=q(1-2z)(\hat e-e)+2qh(d-\hat d).
\end{align*}
At both $z=u,w$ the comparison
\[
 (\hat a,\hat b,\hat c,\hat d,\hat e)
 =(\alpha/h,0,(\alpha-uz)/h^2,0,u/z)
\]
is feasible since $uw\le\alpha$, $h\ge1/2$, $\alpha\le1/4$.
A cost strictly below $R$ therefore forces $a(1-u)<{\mathcal L}$ by
reflection of the comparison at $u$, and $a(w)>\alpha+{\mathcal L}$ by the
comparison at $w$ and $ha+wb=\alpha$. This contradicts \eqref{three}
on $a$ at $0+,w,1-u$, since $a(0+)=\alpha$.

For the upper bound take the following rows through the center
and reflect strictly to its right:
\[
\begin{array}{c|ccccc}
\toprule
 z & a & b & c & d & e\\ \midrule
 (0,t] &(\alpha-z{\mathcal L})/h&{\mathcal L}&(\alpha-2zt+z^2)/h^2&(t-z)/h&1\\
 (t,j] &(\alpha-z{\mathcal L})/h&{\mathcal L}&(\alpha-zt)/h^2&0&t/z\\
 (j,1/2]&\alpha+{\mathcal L}&\alpha+{\mathcal L}-{\mathcal L}/z&(\alpha-J)/h&0&
       (\alpha-J)/z+J/z^2\\
\bottomrule
\end{array}
\]
The joins at $t,j$ are continuous, using $tj=\alpha j+J(1-j)$.
At the center the stated left row suffices. Direct substitution
gives \eqref{rows}--\eqref{brow}. On the left, $a,b$ increase
weakly from $\alpha,{\mathcal L}$ to $\alpha+{\mathcal L},\alpha-{\mathcal L}$, and $d,e$ decrease
weakly from $t,1$ to $0,2(\alpha+J)$. Thus the one-bit columns
and $d$ have the required range and variation. For $c$ put
$K(z)=2zt-z^2$ up to $t$ and $K(z)=tz$ from $t$ to $j$.
This is nonnegative and increasing. Up to $j$, write
\[
 c(z)=\left\{\alpha-K(z)/h^2\right\}
      +\left\{\alpha/h^2-\alpha\right\}.
\]
The first term is nonnegative and nonincreasing by
$K(j)\le uj\le\alpha(1-j)^2$, the second is nonnegative and
nondecreasing, and $c(z)\le4\alpha\le1$. Subsequently $c$ increases
weakly to $2(\alpha-J)$, jumps up to the right limit $2(\alpha+J)$
and increases weakly thereafter. Hence its total downward variation
is at most $\alpha$. Reflection gives the bound for $e$ with the
opposite convention at the center. The curvature is nonnegative
since $2d\le1$ and $e=1$ on the first piece. Apply
Lemma~\ref{variation}.

It remains to verify the loss against arbitrary feasible comparisons.
For $z\le t$, $\Delta\le2q(t-z)\le R$ by \eqref{mix-rad}.
For $t<z\le u$, $z\Delta\le q(1-2z)(z-t)\le zR$. Indeed,
\[
 q(1-2z)(z-t)-zR
   =(z-u)\{q(1-2z-2u+2t)-R\}.
\]
The braces are nonnegative since $t\ge u(1-j)\ge2u^2$ and
$R\le qy/2\le q(1-2u)^2$, using $f\alpha=2q(u-\alpha)\le2qy^2$.
For $u\le z\le j$, $2z\Delta\le f(1-2z){\mathcal L}\le2zR$.
For $j<z\le1/2$ the square identity gives
$2z^2\Delta\le f(1-2z)\{\alpha z-{\mathcal L}(1-z)\}\le2z^2R$.
The quadratic power expression transfers these inequalities to
all alternatives. The asymptotic follows directly from $y\sim\sqrt u$.
\end{proof}

\begin{example}\label{mix-example}
Take $q=1/5$ and $\alpha=3/418$. Then $\lambda=2$ lies outside
\eqref{mix-band}. Here $u=9/418$, $y=3/20$ and
$(1+q)(2y^2+4y)=387/500<4/5$. All of \eqref{mix-rad}
holds, so the exact worst loss is $80/8987=0.0089017469\ldots$.
\end{example}

\subsection{All mixing probabilities above level one half}\label{sec:unequal-high}
Continue to assume exact conditional size. Throughout these four
subsections, $0<q<1$, $f=1-q$, $\lambda=f/(2q)$,
$u=(1+\lambda)\alpha$, $h=1-z$ and $m=1-\alpha$. Set
\[
 t=u-\lambda,\qquad s=\frac{1}{2(1+\lambda)}=\frac{q}{1+q}.
\]
The role of a grid approaching the boundary changes with the mixing law.

\begin{theorem}\label{thm:unequal-high}
For $1/2\le\alpha<1$ put $K=\alpha-1/2$. Then
\[
 \min_I R_{\rm all}(I)=
 \left[\min\left\{2qK,\ (1+q)mK,\
              \frac{(1+q^2)m-q}{1+q}\right\}\right]_+ .
\]
For $\alpha>1/2$ the minimum vanishes exactly when
$\alpha\ge1-q/(1+q^2)$.
If $t>0$, the three nulls $x,1/2,1-x$, where $x=\min(t,s)$,
give the full minimum. If $t\le0$ and $\alpha>1/2$, every finite
set gives a strictly smaller minimum, yet the supremum over triples
gives the full value.
\end{theorem}
\begin{proof}
The equations for a left row are
\begin{equation}\label{uneq-row}
 ha+zb=\alpha,\qquad h^2c+2zhd+z^2e=\alpha,\qquad
 \lambda b+ze+hd=u .
\end{equation}
A star denotes the pointwise solution. Put
\[
 P(z)=\frac{t-z}{h},\quad
 C(z)=1-\frac{m}{2zh},\qquad d^*(z)=\max\{0,P(z),C(z)\}.
\]
Every feasible row has $d\ge d^*$ since $b,c,e\le1$.
Take $e=1$ and $d=\max\{g,d^*\}$, with $g=0$ or $g=K$,
and recover $a,b,c$ from \eqref{uneq-row}. Reflect strictly to the
right of the center. Since $2s(1-t)=m$, $P\ge C$ exactly on
$z\le s$. In particular the formula extends to zero by omitting $C$
there. The entries $b,c$ are at most one and at least one of
$b=1,d=g,c=1$ holds.

Here are the remaining feasibility checks. We have $0\le d\le1$.
Also $b\ge\alpha$. This is immediate on $b=1$. When $d=g$ use
$\lambda(b-\alpha)=\alpha-z-hg\ge1/2-z$, and on $c=1$ use
$\lambda(b-\alpha)=m(1-2z)/(2z)$. Thus $0\le a\le\alpha$.
On $b=1$ the numerator $h^2c=\alpha-2tz+z^2$ is nonnegative
since $t<\alpha$ and $z\le1/2$. On $d=g$ use
$2zhg+z^2\le z\le\alpha$. The gain is nonnegative since $2g\le1$
and $d\le1$ on the $c=1$ piece. On $b=1$ use
$h^2(c+1-2d)=\alpha+1-2t>0$.

The power at $p=1$ for $g=0$ exceeds that of any feasible row
with entries $\tilde d,\tilde e$ by
\begin{equation}\label{uneq-loss}
 q(1-2z)(1-\tilde e)+2qh(\tilde d-d^*) .
\end{equation}
This proves pointwise optimality for all alternatives.
The center requires $\tilde d(1/2)\ge2K$. By \eqref{three},
for any $0<z<1/2$ at least one of $\tilde d(z),\tilde d(1-z)$
is at least $K$. Thus the triple requires loss at least
$2qh(K-d^*(z))_+$. The candidate with $g=K$ has exactly this
loss at $z$ and $1-z$.

Put $x=\max(0,\min(t,s))$ and $D=\max(0,P(s))$.
The function $d^*$ decreases weakly to its minimum $D$ at $x$
and is nondecreasing thereafter. Up to $x$ the quantity
$h(K-d^*)=K-t+(1-K)z$ increases when $x>0$. From $x$
onwards its positive part decreases weakly. The supremum is
therefore $2q(1-x)(K-D)_+$. Substituting the definitions on
$t\le0$, $0\le t\le s$ and $s\le t$ gives the displayed minimum,
since $2q(1-t)=(1+q)m$. If $t\le0$ and $K>0$, each interior null
incurs strictly less than $2qK$ under the candidate. Letting
$z\downarrow0$ in the triple bound proves the assertions about
finite sets.

To verify interval realization for $g=K$, the left $b$ is
nonincreasing. It is the minimum of $1$,
$(u-z-hK)/\lambda$ and $\alpha+m(1-2z)/(2\lambda z)$ for $z>0$.
Similarly $c$ is the minimum of $1$, $(\alpha-2tz+z^2)/h^2$ and
$(\alpha-2zhK-z^2)/h^2$. Both fractions increase weakly, by the
signs of $\alpha-t+(1-t)z$ and $\alpha-K-(1-K)z$, respectively.
For $a$ the following maximum is useful.
\[
 a=\max\left\{\frac{\alpha-z}h,\
    \alpha+\frac{z}{\lambda}\left(\frac{m}{h}-(1-K)\right),\
    \alpha-\frac{m(1-2z)}{2\lambda h}\right\}.
\]
The first function decreases, the third increases and the middle
one is convex. The sublevel sets of the maximum are intervals,
so it decreases weakly to a minimum and increases weakly afterwards.
At the center $a=b=\alpha$, $c=e=1$, and reflection continues the
increase of $a$ and $c$. Thus all four columns satisfy the variation
criterion. The symmetric $d$ decreases weakly to a minimum of at
least $K$ at $s$, rises to $2K$ at the center and repeats in reverse.
Its total decrease is at most its initial value.
Lemma~\ref{variation} completes the proof.
\end{proof}

\begin{example}\label{ex:boundary-high}
For $q=1/5$ and $\alpha=3/5$, $t=-1/5$ and the value is $1/25$.
No finite grid gives that value. At $q=1/2$ the formula recovers
the balanced upper-level branches.
\end{example}

\subsection{A zero-loss criterion for every mixing probability}\label{sec:unequal-zero}
For $0<\alpha\le1/2$, define
\[
 \theta=\max\{t,1-\sqrt{1-\alpha}\},\quad
 M=\alpha-\frac{\theta(\alpha-\theta)}{\lambda(1-\theta)},
 \qquad \chi=\frac{5-\sqrt5}{10}.
\]
\begin{theorem}\label{thm:unequal-zero}
At exact conditional size and arbitrary $0<q<1$, the pointwise optima
can be realized by one interval precisely under the following conditions.
\[
 \begin{array}{ll}
 0<\alpha\le1/2 & \alpha\ge\chi\quad\text{and}\quad
                         \lambda M\ge1-2\alpha,\\
 1/2<\alpha<1 & \alpha\ge1-q/(1+q^2).
 \end{array}
\]
Whenever realization fails, three fixed interior nulls already force
strictly positive loss.
\end{theorem}
\begin{proof}
The upper range follows from Theorem~\ref{thm:unequal-high},
taking a strictly positive outer null sufficiently near zero if
$t\le0$. For the lower range the optimal left row has
\begin{equation}\label{uneq-low}
 d^*=\max(0,P(z)),\qquad
 e^*=\min(1,u/z,\alpha/z^2).
\end{equation}
Use \eqref{uneq-row} to complete it, and reflect strictly to the
right of the center. Every row obeys $d\ge d^*$ and $e\le e^*$
by $b\le1$, $e\le1$ and $b,c,d\ge0$. As in \eqref{uneq-loss}, the
loss at $1$ is $q(1-2z)(e^*-\tilde e)+2qh(\tilde d-d^*)$.
Thus feasibility proves optimality, and off the center equality
forces the entire averaged row.

For $0<z<t$ we have $z<\alpha$, $b^*=e^*=1$ and
$c^*=(\alpha-2tz+z^2)/h^2\ge0$. Here $d^*\le t<\alpha$.
Elsewhere $d^*=0$, $c^*\ge0$ by the cap on $e^*$, and
$b^*=(u-ze^*)/\lambda\ge0$. When $e^*=1$ this last quantity
is at most one, and it is at most $\alpha$ if $z\ge\alpha$.
For $e^*=u/z$ we have $b^*=0$, and for $e^*=\alpha/z^2$
we have $b^*=\alpha-\alpha h/(\lambda z)\le\alpha$.
Consequently $0\le a^*\le\alpha/h\le1$. For $c^*\le1$, use
$\alpha\le h^2+z^2$ on $e^*=1$ and
$c^*=(\alpha-uz)/h^2\le\alpha/h$ on $e^*=u/z$.
These bounds also give nonnegative gain.

If $u\le\sqrt\alpha$ and $u<1/2$, then $b^*(u)=0$,
$a^*(u)=\alpha/(1-u)>\alpha$ and $a^*(0+)=\alpha$.
The three-point inequality fails at $0+,u,1-u$.
If $\sqrt\alpha\le u$ and $\sqrt\alpha<1/2$, then
$c^*(\sqrt\alpha)=0$ while $c^*(\alpha)=\alpha/(1-\alpha)>
c^*(0+)=\alpha$. This gives another three-point obstruction.
We may therefore assume $\min(u,\sqrt\alpha)\ge1/2$.
This is automatic under the two claimed sufficient conditions,
since $M\le\alpha$ implies $u\ge1-\alpha$.

Now $e^*=1$ throughout the left half, and $b^*$ is nonincreasing.
The first column is $(\alpha-z)/h$ while $z\le t$, and
$\alpha-z(\alpha-z)/(\lambda h)$ thereafter. Its left minimum
is $M$ at $\theta$, by differentiation. The left limiting values
$A=a^*(1/2-)$ and ${\mathcal L}=b^*(1/2-)$ satisfy
$A-{\mathcal L}=(1-2\alpha)/\lambda$. The first column decreases to $M$,
increases to $A$, drops to ${\mathcal L}$ and increases weakly thereafter.
Thus its variation criterion is $A-{\mathcal L}\le M$. For necessity use
\eqref{three} at $\theta,1/2-,1/2+$.
The equal-pair column $c^*$ increases up to $\alpha$, then
decreases to $4\alpha-1$, and is one on the right. Indeed on the
first piece its derivative has the sign of
$\alpha-t+(1-t)z$, then the sign of $\alpha-z$.
Its variation criterion is
$\alpha/(1-\alpha)-(4\alpha-1)\le\alpha$, equivalent to
$\alpha\ge\chi$. Necessity uses $0+,\alpha,1/2-$ when this
criterion fails. Reflection handles $b^*,e^*$, and $d^*$ has a
single valley. The center is taken from the left.
For every strict obstruction, replace the indicated limits by
sufficiently close interior points. The feasible row vectors on
that finite grid form a compact set, so failure of zero loss
implies a strictly positive minimum.
\end{proof}

\subsection{A second low-level formula for rare second observations}\label{sec:rare}
When $q$ is small the long sample can restrict the optimum before
the short sample does. This leads to a different exact branch.
\begin{theorem}\label{thm:rare}
Suppose $0<\alpha\le1/6$ and $u\ge\sqrt{\alpha}+2\alpha$.
Write $b_0=\sqrt{\alpha}$ and put
\[
 w=\frac{(1-2b_0)(1-b_0)^2}{2\alpha}.
\]
The minimum of $R_{\rm all}(I)$ is $2qr$, where
\[
 r=w\frac{(\alpha-r)^2}{1-\alpha},\qquad
 r=\frac{2w\alpha^2}{m+2w\alpha+\sqrt{m^2+4mw\alpha}} .
\]
The lower bound requires only the three-point inequalities on
$c,d$ and pointwise feasibility.
\end{theorem}
\begin{proof}
The equation has a unique root in $(0,\alpha)$, with
$r<w\alpha^2/m<\alpha/2$. Set
\[
 D=(\alpha-r)^2/m,\qquad y=(\alpha-r)/(1-r).
\]
Then $D\le\alpha/5$ and $0<y<\alpha<b_0<1/2$.
By \eqref{uneq-low}, on the left the optimum has $d^*=0$ and
$e^*=\min(1,\alpha/z^2)$. The endpoint loss divided by $2q$ is
\[
                 (1-2z)(e^*-e)/2+hd .
\]
Suppose the normalized cost were at most $r'<r$. Then
$\limsup_{z\downarrow0}d(z)\le r'$ and $c(0+)=\alpha$.
By \eqref{three} at $0+,y,b_0$,
\[
 d(y)\le r'+d(b_0),\qquad c(y)\le\alpha+c(b_0).
\]
Using $e(y)\le1$ and
$(\alpha-y^2-2y(1-y)r)/(1-y)^2=\alpha+D$ now yields
$c(b_0)>D-2y d(b_0)/(1-y)$.
But the normalized loss at $b_0$, by the long-sample size equation,
is exactly
\[
 w\left(c(b_0)+\frac{2b_0}{1-2b_0}d(b_0)\right)>wD=r,
\]
since $y/(1-y)<b_0/(1-2b_0)$.

For attainment write $c_j(z)=(\alpha-z^2-2zhj)/h^2$.
The derivative has the sign of $\alpha-j-(1-j)z$.
Choose $x,v$ on the decreasing portions so that
$c_r(x)=D=c_0(v)$. We have $\alpha<x<v<b_0$, since
$c_r(\alpha)=\alpha(1-2r)/m>D$, $c_0(x)>D$ and $c_0(b_0)=0$.
Use the following left table and reflect strictly after the center.
\[
\begin{array}{c|ccc}
 \toprule z&c&d&e\\ \midrule
 (0,x]& c_r(z)&r&1\\
 (x,v]& D&(\alpha-z^2-h^2D)/(2zh)&1\\
 (v,1/2]& D&0&(\alpha-h^2D)/z^2\\
 \bottomrule
\end{array}
 \qquad
 \begin{aligned}
 \lambda a&=u-hc-zd,\\
 \lambda b&=u-ze-hd .
 \end{aligned}
\]
All joins before the center are continuous. The middle $d$ is
$(\alpha-D)/(2z)-m/(2h)+(1+D)/2$, decreasing from $r$ to zero.
On the last piece both $e$ and $ze=(\alpha-D)/z+2D-Dz$ decrease.
Hence $ze\le b_0$, so $b\ge0$. Both one-bit entries are at most
$u/\lambda\le2\alpha$ since $\lambda\alpha\ge b_0+\alpha$.
Also $a=(\alpha-zb)/h\ge0$. The long entries lie in $[0,1]$,
since $c_r$ peaks at $\alpha+D$ and $e(v)=1$. The gain is
nonnegative by $2d\le1$ when $e=1$, and $d=0$ elsewhere.

Through $v$ the normalized loss is at most $r$. On $[v,b_0]$
it is $(1-2z)(1-e)/2$, increasing because its derivative is
\[
 -(1-e)+(1-2z)(\alpha-hD)/z^3>0.
\]
Indeed $1-e\le D/\alpha\le1/5$, whereas the second term is at
least $(1-2b_0)(1-D/\alpha)/b_0\ge8/25$ by $b_0\le5/12$.
From $b_0$ onwards the loss is $(1-2z)h^2D/(2z^2)$, decreasing
from $wD=r$.

Finally $c$ rises from $\alpha$ to $\alpha+D$, decreases to $D$,
then crosses the center upwards to $4\alpha-D$ and increases
weakly thereafter. The symmetric $d$ has one valley.
For $a,b$ use the product bound
$V^+(FG)\le\|F\|_\infty V^+(G)+\|G\|_\infty V^+(F)$ for nonnegative
factors, and its downward analogue. On the left,
\[
 \lambda V^-_a\le D+r/2,\qquad
 \lambda V^+_b\le r+v-(2\alpha-D/2).
\]
Indeed $hc$ increases in total by at most $D$, $zd$ by at most
$r/2$, $hd$ decreases from $r$ to zero, and $ze$ decreases from
its peak $v$ to $2\alpha-D/2$. The central drop of $\lambda a$
is $2\alpha-D$. Adding these three bounds gives at most
$v+3r/2+D/2\le b_0+\alpha\le\lambda\alpha$.
Reflection gives the other columns. Apply Lemma~\ref{variation}.
\end{proof}

\begin{example}\label{ex:rare}
For $q=1/21$ and $\alpha=1/64$, $u=11/64$ and
$w=147/8$. The exact minimum is $(19-2\sqrt{78})/4704$.
\end{example}

\begin{cor}\label{cor:rare-triples}
Under Theorem~\ref{thm:rare}, the supremum of the minima over triples
of nulls equals the continuum value, but every finite grid gives
a strictly smaller minimum.
\end{cor}
\begin{proof}
Consider the triples $\{\varepsilon,y,b_0\}$ with $\varepsilon\downarrow0$.
If their minima were uniformly smaller by a fixed positive amount,
take a converging subsequence of their three rows by compactness.
In the first limiting row $c=\alpha$, $d<r$, as follows from the size
and strict loss bounds. The other two rows satisfy the same strict loss
bounds. Passing the two three-point inequalities to the limit yields
the contradiction in the lower-bound proof.
Conversely fix a finite grid and write $\eta>0$ for its distance
to the endpoints. In the construction replace $r$ by
$g\in(r,\alpha/2)$ close enough that $(1-\eta)g<r$,
and $D$ by $D_g=(\alpha-g)^2/m$. All the feasibility and
variation bounds used only $0<g<\alpha/2$, $D_g\le\alpha/5$
and the defining formula for $D_g$. On the first two pieces the
grid loss divided by $2q$ is at most $(1-\eta)g$ and on the
third it is at most $wD_g<wD$. Reflection finishes the proof.
\end{proof}

\subsection{A closed form up to the change of active long-sample constraint}
\label{sec:unequal-truncated}
A second extension for small $q$ covers the entire range
$u\le\sqrt{\alpha}$ when $q\le1/9$. Write $\beta=1/(1+\lambda)$,
so $\alpha=\beta u$. In this subsection ${\mathsf W}$ is an interior null,
possibly at the transition between the last two pieces of
\eqref{uneq-low}.
\begin{theorem}\label{thm:unequal-truncated}
Suppose $0<q\le1/9$ and $0<\alpha\le\beta^2$. Put
\[
 y=\sqrt{\frac{u}{1-2u}},\qquad {\mathsf W}=\min\left\{\beta,\frac{y}{1+2y}\right\},
 \qquad
 j=\left(\frac{1-{\mathsf W}}{{\mathsf W}}+\frac{{\mathsf W}(1-2u)}{u(1-2{\mathsf W})}\right)^{-1}.
\]
Then
\[
 \min_I R_{\rm all}(I)=2qr,\qquad
 r=\frac{\lambda\alpha j(1-2u)}{2u}.
\]
The change to ${\mathsf W}=\beta$ occurs at
$u=\beta^2/((1-2\beta)^2+2\beta^2)$.
When ${\mathsf W}=y/(1+2y)$, the expression reduces algebraically to the formula
in Theorem~\ref{mix-small}.
\end{theorem}
\begin{proof}
We have $\lambda\ge4$, $u\le\beta\le1/5$.
The function
\[
 F(z)=\frac{1-z}{z}+\frac{z(1-2u)}{u(1-2z)}
\]
has minimum at ${\mathsf W}$ on $[u,\beta]$. Indeed its derivative is
$-1/z^2+(1-2u)/(u(1-2z)^2)$, nonpositive at $u$.
Since $F(u)=1/u$ and its second summand is at least one on
this interval, $u\le j\le {\mathsf W}$. Write
\[
 {\mathcal L}=\alpha j,\quad A=\alpha+{\mathcal L},\quad J=\lambda {\mathcal L},\quad
 T=u-J,\qquad X=(T-\alpha)/(1-\alpha).
\]
Then $A-{\mathcal L}=\alpha$, $2\alpha<T<u\le j$, $0<X<T$,
$J\le(1-\beta)\alpha$, $r\ge\alpha$ and $2r\le(1-2u)^2$.
For the last two inequalities use
$\lambda(1-2u)\ge2$ and $J/u=(1-\beta)j\le1-2u$.

The optimal left row of \eqref{uneq-low} has $d^*=0$ and
$b^*=0$ on $[u,\beta]$. The normalized loss for any left row there
is $g_z=[\lambda(1-2z)b+hd]/(2z)$. Thus a strict uniform bound
$g_z\le r'<r$, including the reflected rows, gives
\[
 a(1-u)<{\mathcal L},\qquad
 a({\mathsf W})>\frac{\alpha-2r{\mathsf W}^2/(\lambda(1-2{\mathsf W}))}{1-{\mathsf W}}=A .
\]
These use $F({\mathsf W})=1/j$ and also hold if ${\mathsf W}=u$.
Since $a(0+)=\alpha$, \eqref{three} at $0+,{\mathsf W},1-u$ gives a contradiction.

Use the left table in the proof of Theorem~\ref{mix-root},
with its local parameters $(\rho,t,x,j,{\mathcal L},A)$ replaced by
$(\alpha,T,X,j,{\mathcal L},A)$. Explicitly, take
\[
 \begin{array}{c|cc}
 \toprule z&b&d\\ \midrule
 (0,X] &(u-z-h\alpha)/\lambda&\alpha\\
 (X,T] &{\mathcal L}&(T-z)/h\\
 (T,j]&{\mathcal L}&0\\
 (j,1/2)&A-{\mathcal L}/z&0\\
 \{1/2\}&\alpha&0\\
 \bottomrule
 \end{array}
 \qquad
 \begin{aligned}
 a&=(\alpha-zb)/h,\\
 c&=(u-\lambda a-zd)/h,\\
 e&=(u-\lambda b-hd)/z.
 \end{aligned}
\]
Reflect on the right. Up to $T$ we have $e=1$ and $g_z=hd\le\alpha$.
From $T$ to $u$, the loss is at most $r$ because
$u-z+2rz/(1-2z)$ decreases to $J$ there. From $u$ to $\beta$,
$\lambda b\le 2rz/(1-2z)$ holds on the constant part by equality
at $u$ and on the other part by $F(z)\ge1/j$.
For $\beta<z<1/2$ the new active cap is $e^*=\alpha/z^2$, giving
\[
 g_z=(1-2z)h(\alpha-J)/(2z^2).
\]
This decreases from its value at $\beta$. The center has zero loss.

The column $a$ increases weakly from $\alpha$ to $A$ on the
open left half. On the first piece this follows from
$a=\alpha+z^2(1-\alpha)/(\lambda h)$, and thereafter directly
from the table. The column $b$ falls from $\alpha$ to ${\mathcal L}$ and
then rises to $\alpha-{\mathcal L}$. Across the center $a$ drops through
$\alpha$ to $\alpha-{\mathcal L}$, falls to ${\mathcal L}$ on the right, then rises.
Its total decrease is $A-{\mathcal L}=\alpha$. The symmetric $d$ has a
single valley, and $e$ falls weakly from one through $T/z$
and $(\alpha-J)/z+J/z^2$ to $2(\alpha+J)$ before the center.

For clarity, we verify the downward variation of $c$. The first
piece $(\alpha-2zh\alpha-z^2)/h^2$ is decreasing. The second,
$c_2=(\alpha-2Tz+z^2)/h^2$, has minimum
$(\alpha-T^2)/(1+\alpha-2T)>0$ at
$(T-\alpha)/(1-T)\in[X,T]$. Its increase from there to $T$
equals
\[
 \Delta=\frac{(\alpha-T^2)^2}{(1-T)^2(1+\alpha-2T)}
 \le\frac{\alpha^2}{(1-\beta)^2}\le\alpha\beta .
\]
The first inequality uses
$\alpha-T^2\le\alpha(1+\alpha-2T)$ and $T\le\beta$.
The third piece $(\alpha-Tz)/h^2$ decreases since $T>2\alpha$.
It ends at $c(j)=(\alpha-J)/(1-j)\ge\alpha\beta$.
The final piece $(\alpha-J)/h$ increases, and $c$ passes through
$2\alpha$ at the center to $2(\alpha+J)$ and increases weakly
thereafter. Thus $V^-_c=\alpha+\Delta-c(j)\le\alpha$.
The first two pieces are bounded by $\alpha/(1-\alpha)$,
and the other entries all lie in the unit interval by the stated
monotonicities and endpoint values. The gain is nonnegative as
$d>0$ only with $e=1$ on the left and $2d\le2\alpha$.
Reflection and Lemma~\ref{variation} give the desired interval.
\end{proof}

\begin{example}\label{ex:truncated}
For $q=1/9$ and $\alpha=1/25$, the binding null is
${\mathsf W}=\beta=u=1/5$. Then $j=1/5$, $r=6/125$ and the exact cost
is $4/375$.
\end{example}

\subsection{A scalar solution across mixing probabilities and levels}
\label{sec:lowextension}
The two active restrictions on the long sample give a natural
cutoff for extending Theorem~\ref{mix-root}. There is no gap in
the level range when $q\ge\sqrt5-2$. For smaller $q$ the formula
also extends the range of Theorem~\ref{thm:unequal-truncated}.

Use exact conditional size. Set $\lambda=(1-q)/(2q)$,
$\beta=1/(1+\lambda)$, $u=\alpha/\beta$, $h=1-z$ and
$\tau=(u-\lambda)_+$. Put
\[
 \gamma=\min\{1/2,\sqrt\alpha\},\quad v=\min\{u,\gamma\},\qquad
 \Lambda(\alpha)=\frac{1-\alpha(1-\gamma)/(1-\alpha)}{\gamma}.
\]
With $\chi=(5-\sqrt5)/10$, suppose
\begin{equation}\label{eq:lowextension}
 0<\alpha<1/2,\qquad
 \lambda\le\Lambda(\alpha)\quad\text{or}\quad \alpha\ge\chi .
\end{equation}
This covers every level below one half when
$\lambda\le(1+\sqrt5)/2$, equivalently $q\ge\sqrt5-2$.
Indeed $\Lambda$ is decreasing and $\Lambda(\chi)=(1+\sqrt5)/2$.
It also covers $\alpha\le\beta^2$, since for $\lambda>1$
this implies $\sqrt\alpha\le\beta<1/2$ and
$\lambda\sqrt\alpha\le1-\beta<1-\alpha/(1+\sqrt\alpha)$.
We may assume the zero-loss criterion of
Theorem~\ref{thm:unequal-zero} fails. For $0<r\le1/2$ set
\[
 \rho=\min\{r/(1-\tau),\alpha\},\qquad
 b_0(z)=\lambda^{-1}\max\{0,u-z,u-\alpha/z\},\quad b_0(0)=u/\lambda .
\]
Here $b_0$ is not capped at one. Define
\[
 B_r(z)=b_0(z)+\frac{2rz}{\lambda(1-2z)},\qquad
 G_r(z)=\frac{\alpha-zB_r(z)}h,\qquad
 H_\rho(z)=\alpha-\frac{z(\alpha-z)}{\lambda h}+\frac{\rho z}{\lambda}.
\]
Take ${\mathcal L}_r=\min B_r$, $A_r=\max G_r$ on $[0,1/2)$ and put
\[
 m_\rho=\min\left\{\alpha,\min_{\tau\le z\le v} H_\rho(z)\right\}.
\]

\begin{theorem}\label{thm:lowextension}
Under \eqref{eq:lowextension} in the positive-loss case, the minimum
loss is $2qr$ where $r$ is the unique root in $(0,1/2)$ of
\[
                      A_r-{\mathcal L}_r=m_\rho .
\]
The supremum over grids of at most four interior nulls suffices.
If $\tau>0$ one such grid attains the full value. If $\tau=0$
every finite grid has strictly smaller value.
\end{theorem}

\begin{proof}
The pointwise row on the left has $d^*=(\tau-z)_+/h$,
$e^*=\min(1,u/z,\alpha/z^2)$ and $b^*=\min(1,b_0)$, by
\eqref{uneq-low}. We have $\tau<\alpha<v$ and $b_0=(u-z)/\lambda$
on $[0,v]$, nondecreasing thereafter.
On $z\ge\tau$ the endpoint loss divided by $2q$ satisfies
\begin{equation}\label{eq:ext-loss}
 2zg_z=\lambda(1-2z)(b-b_0)+hd .
\end{equation}

The minimum of $B_r$ is at $s=\min\{v,(1-\sqrt{2r})/2\}$.
Consequently ${\mathcal L}_r$ is strictly increasing for $0<r<1/2$.
The extrema are continuous for positive $r$ by compact
localization at the pole. Also $A_r$ is nonincreasing and
$m_\rho$ is nondecreasing and positive. For the last statement,
$H_0=(\alpha-zb_0)/h$ on its optimization interval, where
$b_0\le1$ and $b_0\le\alpha$ for $z\ge\alpha$, giving strict
positivity. At $r=1/2$, ${\mathcal L}_r=u/\lambda>\alpha=A_r$.
As $r\downarrow0$, if $v=u<1/2$,
${\mathcal L}_r\to0$ and $\liminf A_r\ge\alpha/(1-u)>\alpha$ by testing $u$.
If $v=\sqrt\alpha<u$ with $v<1/2$, then
${\mathcal L}_r\to(u-v)/\lambda$. Testing $v$ yields
$\liminf (A_r-{\mathcal L}_r)\ge v/\lambda>\alpha$ since $\lambda v<1$.
If $v=1/2$, ${\mathcal L}_r\to(u-1/2)/\lambda$ and
$A_r\to\alpha+(1/2-\alpha)/\lambda$. For the latter use
convexity of $H_0$ and test fixed points approaching $1/2$.
Here the limiting $m_0$ is the $M$ of
Theorem~\ref{thm:unequal-zero} by differentiation. Failure
of the criterion forces $\lambda m_0<1-2\alpha$. Indeed, when
$\alpha<\chi$ we have $\gamma=1/2$ in this case, and
$\lambda m_0\le\lambda\alpha\le
\alpha(2-\alpha/(1-\alpha))<1-2\alpha$ by $\alpha<\chi$.
Thus the residual changes sign and is strictly decreasing.

Fix the root and omit subscripts. We have ${\mathcal L}<\alpha$ since
otherwise $A\le\alpha$. Let $w$ maximize $G_r$. The strictly
increasing majorant $(\alpha-z{\mathcal L})/h$ agrees at $s$, so $w\ge s$,
$A>\alpha$ and
\[
 t=u-\lambda {\mathcal L},\quad j=(A-\alpha)/(A-{\mathcal L}),\quad
 J=\lambda(A-\alpha),\quad x=(t-\rho)/(1-\rho)
\]
satisfy
\[
 \alpha<t<s\le j\le w<1/2,\qquad
 t=s-\frac{2rs}{1-2s},\quad {\mathcal L}=\alpha-m(1-j)\ge\alpha j.
\]
For $z\ge\max\{\beta,\sqrt\alpha\}$ the unpenalized expression
$(\alpha-zb_0)/h$ equals $\alpha+\alpha/\lambda$, and the
subtracted penalty increases, so $w\le\max\{\beta,\sqrt\alpha\}$.
We have $J<\alpha$. For $\lambda\le1$ use $J=\lambda mj$.
For $\lambda>1$ and $u\le\sqrt\alpha$, $j\le\beta$ gives the
same conclusion. For $\lambda>1$ and $u>\sqrt\alpha$ we have
$j\le\gamma$. If $\alpha<\chi$, use $\lambda\gamma<1$.
Otherwise $J=(t-\alpha)j/(1-j)<1/2-\alpha<\alpha$.

If $\tau>0$, then $\lambda<\alpha/(1-\alpha)$ and
\[
 r=\frac{(s-t)(1-2s)}{2s}
   <\frac{\lambda(1-2\alpha)}2 < \lambda(1-\alpha)=\alpha-\tau ,
\]
using $s\le u$ and $t>\alpha$. Hence $\rho=r/(1-\tau)<\alpha$,
$\tau<x$ and $H_\rho(\tau)<\alpha$.
In all cases the constrained minimum in $m$ is attained at
\[
 y=\max\{\tau,1-\sqrt{(1-\alpha)/(1-\rho)}\}<x ,
\]
since the second argument is at most $(\alpha-\rho)/(1-\rho)$.
When $\tau=0$ this also covers $\rho=\alpha$.

Suppose a competing normalized cost is at most $r'<r$.
The comparison at $1-s$ gives $a(1-s)<{\mathcal L}$, and at $w$ it gives
$a(w)\ge A+wd(w)/[\lambda(1-2w)]$, by \eqref{eq:ext-loss}.
At $\tau$ we have $d(\tau)\le r'/(1-\tau)$, interpreted via
the upper limit when $\tau=0$. For $y>0$, the three-point
inequality gives $d(y)\le\rho+d(w)$, using the direct bound
if $y=\tau$. Now $e(y)\le1$ gives
$a(y)\le m+yd(w)/\lambda$. If $y=0$, simply use $a(0+)=\alpha=m$.
Together with $a(w)\le a(y)+a(1-s)$ these inequalities are
impossible. This uses at most $\tau,y,w,1-s$. When zero occurs,
replace it by a positive null tending to zero. A uniform strict
improvement on the resulting grids would give the same contradiction
by taking a converging subsequence of the finite row vectors.

For attainment use the following table, reflected strictly to
the right of the center. The first line is absent if $\tau=0$.
\[
 \begin{array}{c|cc}
 \toprule z&b&d\\ \midrule
 (0,\tau] &1-r/\lambda&(\tau+r-z)/h\\
 (\tau,x] &(u-z-h\rho)/\lambda&\rho\\
 (x,t] &{\mathcal L}&(t-z)/h\\
 (t,j] &{\mathcal L}&0\\
 (j,1/2)& A-(A-\alpha)/z&0\\
 \{1/2\}&\alpha&0\\
 \bottomrule
 \end{array}
 \qquad
 \begin{aligned}
 a&=(\alpha-zb)/h,\\
 c&=(u-\lambda a-zd)/h,\\
 e&=(u-\lambda b-hd)/z .
 \end{aligned}
\]
All joins before the center are continuous. The early part through
$t$ has $e=1$. On the first line the loss is $r$ in normalized
units. On the next two lines it is respectively $h\rho$ and
$t-z$, both bounded by $r$. After $t$ use \eqref{eq:ext-loss}
and $b=\max\{{\mathcal L},A-(A-\alpha)/z\}\le B_r(z)$ before the center.
The center has zero loss. The short columns are in $[0,1]$.
Indeed $b$ decreases weakly to ${\mathcal L}$ and increases to $2\alpha-A$
before the center, starting at most at one. The first column
decreases to $m$ then increases to $A<2\alpha-{\mathcal L}$. In particular
the new constant first piece of $b$ is strictly above $\alpha$
when present. The total decrease of $a$ is
$\alpha-m+A-{\mathcal L}=\alpha$. The mixed column has a single valley
and $d\le\alpha$ since $\tau+r<\alpha$ when $\tau>0$.
The last two expressions for $e$ before the center are
$t/z$ and $(\alpha-J)/z+J/z^2$, both decreasing. At the center
$c=e=2\alpha$, between the limits $2(\alpha-J)$ and
$2(\alpha+J)$ for the reflected $c$. All gains are nonnegative
since $e=1$ wherever $d>0$ on the left.

We give the variation calculation for $c$, which permits the
larger parameter range. On the initial line, if present,
$c=(\alpha-2z(\tau+r)+z^2)/h^2$ increases since $\tau+r<\alpha$.
From $\tau$ to $x$ and from $x$ to $t$ it equals respectively
\[
 c_1=(\alpha-z^2-2zh\rho)/h^2,\qquad
 c_2=(\alpha-2zt+z^2)/h^2 .
\]
The first has at most one peak, with derivative sign
$\alpha-\rho-(1-\rho)z$, nonpositive at $x$.
The second has its unrestricted minimum at $z_2=(t-\alpha)/(1-t)<t$
and is positive since $t^2<\alpha$. Positivity for $c_1$ follows
from its endpoint values. Both are at most $\alpha/(1-\alpha)$.
The rise before the first descent, measured from $\alpha$,
is at most $D=(\alpha-\rho)^2/(1-\alpha)$ by the peak of $c_1$,
including the possible cap by continuity.
Let $\Delta$ be the subsequent rise through $t$, equal to
$c_2(t)-c_2(\max(x,z_2))$. We claim
\begin{equation}\label{eq:combinedrise}
                  D+\Delta\le\frac{\alpha^2}{1-\alpha}.
\end{equation}
For $x\ge z_2$ direct expansion gives
\[
 D+c_2(t)-c_2(x)=\frac{\alpha^2}{1-\alpha}
  -\frac{\rho(2-\rho)(t-\alpha)^2}{(1-t)^2(1-\alpha)} .
\]
For $x<z_2$ the increase $\Delta$ stays fixed as $\rho$ increases
from $(\alpha-t^2)/(1+\alpha-2t)$, the value for $x=z_2$,
while $D$ decreases. This proves \eqref{eq:combinedrise}.

On $[t,j]$ we have $c_3=(\alpha-tz)/h^2$ with derivative sign
$2\alpha-t(1+z)$. Its endpoint is
$c_3(j)=(\alpha-J)/(1-j)>0$, followed by the increasing
$(\alpha-J)/h$. Bounds by one follow from those on $c_2$,
the endpoint values and the possible interior maximum
$\alpha/(1-z^2)\le4\alpha/3$. If $c_3$ is nondecreasing, then
$c_2(t)\ge\alpha/(1-t^2)$. The total decrease is at most
$\alpha+D+\Delta-c_2(t)<\alpha$.
Otherwise let $U$ be the rise of $c_3$ from $t$ to its peak.
If $U>0$ then $c_2(t)\ge\alpha$ and the peak is at most
$\alpha/(1-j^2)$. Thus $U\le\alpha j^2/(1-j^2)$, including
$U=0$. The total decrease is bounded by
\[
                     \alpha+D+\Delta+U-c_3(j).
\]
For $\lambda\le1$ we have $c_3(j)\ge\alpha$, and a descent of
$c_3$ implies $2\alpha<t(1+j)<3/4$. Thus
$D+\Delta+U\le\alpha^2/(1-\alpha)+\alpha/3<\alpha$.
For $\lambda>1$ and $u\le\sqrt\alpha$, $j\le\beta<1/2$,
$\alpha\le\beta^2$, so
\[
 D+\Delta+U\le \frac{2\alpha\beta^2}{1-\beta^2}
 <\frac{\alpha\beta}{1-\beta}\le
 \frac{\alpha(1-\lambda j)}{1-j}\le c_3(j).
\]
It remains to consider $\lambda>1$, $u>\sqrt\alpha$, hence
$j\le\gamma$. If $U=0$ and $\alpha<\chi$, then
\[
 c_3(j)=\frac{\alpha-\lambda mj}{1-j}\ge
 \frac{\alpha(1-\lambda\gamma)}{1-\gamma}
 \ge\frac{\alpha^2}{1-\alpha}.
\]
In this case \eqref{eq:combinedrise} is strict since
$\rho>0$ and $t>\alpha$.
If $U=0$ and $\alpha\ge\chi$, use
$c_3(j)>(\alpha-j^2)/(1-j)^2\ge4\alpha-1\ge\alpha^2/(1-\alpha)$.
If $U>0$ then $t(1+t)<2\alpha$, hence
$t<2\alpha/(1+\alpha)$. For $\alpha<2/9$ this gives
$c_3(j)\ge\alpha/(1+\alpha)$ by $j^2\le\alpha$, which exceeds
$\alpha^2/(1-\alpha)+\alpha/3$. For $\alpha\ge2/9$,
$t(1+t)<2\alpha$ implies $t\le3\alpha/2$.
Thus $c_3(1/2)=4\alpha-2t\ge\alpha$ and $c_3(t)\ge\alpha$.
Since $c_3$ has no interior minimum, $c_3(j)\ge\alpha$,
and the same argument as for $\lambda\le1$ applies.
The criterion for $c$ holds with strict slack in every case.
Reflection handles the remaining columns. Lemma~\ref{variation}
gives the interval.

Finally suppose $\tau=0$ and fix a finite grid. Enlarge it
symmetrically to include the center, with extreme points
$\eta,1-\eta$, where $\eta>0$ can be chosen arbitrarily small.
For $r<\alpha$ choose $\rho'$ strictly between $r$ and
$\min\{\alpha,r/(1-\eta)\}$. The minimum of $H_{\rho'}$ is
strictly above $m$, by evaluation at the new positive minimizer.
For $r\ge\alpha$ take $\rho'=\alpha$. In that case $H_{\rho'}$
is strictly above $m=\alpha$ on the first piece away from zero.
Use the same table with $\rho'$ and a new radius $r'<r$ close
to $r$, replacing $A,{\mathcal L}$ by $A_{r'},{\mathcal L}_{r'}$ and recomputing
$t,j,J,x$ as before. Use primes for the recomputed parameters. The inequalities
$\alpha<t'<s'\le j'\le w'<1/2$ follow from the same increasing
majorant, since ${\mathcal L}'<\alpha$. We still have $0<J'<\alpha$ by
continuity. We do not require ${\mathcal L}'\ge\alpha j'$ after perturbation.
Write $m_\eta'$ for the infimum of the new short column $a$ on
$[\eta,1/2)$, excluding the central row. For $r<\alpha$ we have
$m_\eta'\ge\min H_{\rho'}>A'-{\mathcal L}'$ once $r'$ is close enough to $r$.
For $r\ge\alpha$, choose $\eta<x$ first. Then $\eta<x'$ and
$m_\eta'=H_\alpha(\eta)>\alpha=A-{\mathcal L}$,
so again $m_\eta'>A'-{\mathcal L}'$ for sufficiently close $r'$.
The trace $A'$ drops through $\alpha$ to $2\alpha-A'$, then
continues down to ${\mathcal L}'$ before the reflected rise. Thus the
downward variation of $a$ on $[\eta,1-\eta]$ is bounded by
$a(\eta)-m_\eta'+A'-{\mathcal L}'<a(\eta)$.
Reflection gives the corresponding bound for $b$.
The strict slack for
$c$ on the original finite grid persists by continuity of its
entries, choosing $\rho'$ close enough to $\rho$ first.
Indeed the full strict slack implies strict grid slack by
including the original left endpoint in the variation bound.
The other monotonicity and range checks persist by the explicit
formulas and strict bounds on $J,t,j$.
The first two nonempty pieces now have normalized loss at most
$(1-\eta)\rho'<r$, and the remaining ones at most $r'$.
This proves strict nonattainment on finite grids.
\end{proof}

\begin{example}\label{ex:lowextension}
For $q=1/5$ and $\alpha=1/10$, the minimum cost is $2r/5$,
where $0.040700<r<0.040701$ and
\[
  0=\frac1{10}-2r\{\sqrt{1+1/(10r)}-1\}
       -\frac{3r}{4}
       +\frac12\{\sqrt{1-r}-\sqrt{9/10}\}^2.
\]
Indeed $\lambda=2$, $u=3/10$, $\beta=1/3$ and $s=u$ throughout
this bracket, giving ${\mathcal L}=3r/4$. The maximizing point is in
$[u,\beta]$, and differentiation there gives
$w=P/(1+2P)$, $P=\sqrt{1+1/(10r)}-1$, with
$A=1/5-2rP$. The stated expression is $A-{\mathcal L}-m$.
To check signs by rational arithmetic, simplify it to
$21/20+3r/4-2\sqrt{r(r+1/10)}-\sqrt{9(1-r)/10}$.
Bounding each square root by consecutive multiples of
$10^{-9}$ gives a residual above $7\cdot10^{-7}$ at the
left endpoint and below $-3\cdot10^{-7}$ at the right.
The minimum is approximately $0.01628027$.
\end{example}

\subsection{The long-sample restriction up to its zero-loss threshold}
\label{sec:longextension}
The long-sample obstruction in Theorem~\ref{thm:rare} need not
bind at $\sqrt\alpha$. Maximizing over a separate third point
extends the calculation up to the threshold $\chi$.
For $0<\alpha<\chi$ define
\[
 D_g=\frac{(\alpha-g)^2}{1-\alpha},\qquad
 U_g(z)=\frac{1-2z}{2z^2}
  \left[(1-z)^2D_g-(\alpha-z^2)_+\right]_+ .
\]
\begin{theorem}\label{thm:longextension}
There is a unique $r\in(0,\alpha/2)$ such that
\[
                   r=\max_{\alpha\le z\le1/2}U_r(z).
\]
Put $D=D_r$, $c_g(z)=(\alpha-z^2-2z(1-z)g)/(1-z)^2$,
and let $x,v$ be the solutions after $\alpha$ of
$c_r(x)=D=c_0(v)$. Write
\[
 P(z)=\frac{(1-D)z}2+D+\frac{\alpha-D}{2z},
 \qquad
 K=(\sqrt{1-r}-\sqrt{1-\alpha})^2+
 P(x)-\min_{x\le z\le v} P(z)+v-D/2 .
\]
Suppose $\lambda\ge1$, $u\ge\sqrt\alpha$ and
$\lambda\alpha\ge K$. Then the minimum cost is $2qr$.
These conditions hold whenever $u\ge\sqrt\alpha+2\alpha$.
For $\lambda\alpha>K$ every finite grid has smaller cost,
but the supremum over triples equals the full value.
\end{theorem}
\begin{proof}
The maximum is continuous and nonincreasing in $g$ on
$[0,\alpha/2]$. For $g=0$ it is positive. If $\alpha<1/4$
test $\sqrt\alpha$, otherwise use $D_0>4\alpha-1$ and approach
$1/2$ from the left. Whenever $U_g(z)>0$,
$z>\alpha$ and $z^2\ge\alpha-D_g$. Consequently
\[
 U_g(z)<\frac{(1-2\alpha)D_0}{2(\alpha-D_0)}=\frac{\alpha}{2}.
\]
This proves existence and uniqueness. At the root,
$c_r(\alpha)=\alpha(1-2r)/(1-\alpha)>\alpha>D$.
Since $U_r$ is positive somewhere, $c_0$ falls below $D$
before $1/2$. Hence $\alpha<x<v<1/2$, with $v<\sqrt\alpha$.

The optimum left row has $d^*=0$ and
$e^*=\min(1,\alpha/z^2)$. Let $z$ maximize $U_r$ and let
$y=(\alpha-r)/(1-r)$. As in Theorem~\ref{thm:rare}, a strictly
smaller normalized cost forces
\[
 c(z)>D-2y d(z)/(1-y)
\]
by the three-point inequalities at $0+,y,z$. The normalized
loss at $z$ equals
\[
 \frac{1-2z}{2z^2}
 \left\{(1-z)^2\left(c(z)+\frac{2z}{1-2z}d(z)\right)
            -(\alpha-z^2)_+\right\}.
\]
Since $z>y$, this exceeds $U_r(z)=r$. Taking the first null
down to zero as before gives the same lower bound in the
supremum over triples.

Use the table of Theorem~\ref{thm:rare} with the present
$x,v,D,r$. The long entries have the same range and monotonicity
checks. Indeed $D<\alpha$, $\alpha+D<1$ and $4\alpha-D<1$
by $v<1/2$. The first two pieces have normalized loss at most
$r$, and on the last piece it is exactly $U_r(z)$.
For the short entries define $P_*(z)=ze+hd$. It increases
from $r$ to $P(x)=x+(1-x)r$, follows the convex function $P$
from $x$ to $v$, and then decreases from $v$ to $2\alpha-D/2$.
Since $K\ge v-D/2$ and $\alpha-D/2>r$, we have
$u>v+r\ge P_*(z)$. Thus $0\le b\le u/\lambda\le2\alpha$ and
$0\le a\le2\alpha$ by the short size equation.

On the first piece $a=H_r$ in the notation above.
Its total decrease multiplied by $\lambda$ is
$(\sqrt{1-r}-\sqrt{1-\alpha})^2$.
It increases thereafter up to the center. On the middle piece
this follows because $\lambda a=u-hD-zd$ and
\[
 (zd)'=\tfrac12\{1+D-(1-\alpha)/h^2\}<0
\]
for $z>\alpha$, using $D\le D_0<\alpha/(1-\alpha)$.
The central drop multiplied by $\lambda$ is $2\alpha-D$.
On the right the decrease multiplied by $\lambda$ equals
the left decrease of $P_*$, namely
$P(x)-\min P+v-(2\alpha-D/2)$. Thus the exact total decrease
multiplied by $\lambda$ is $K$. The initial value is $\alpha$,
so the interval criterion holds.
Since $\min P\ge x$, $P(x)-\min P\le r$, and the squared
root difference is at most $D/4$. Thus $K\le v+r-D/4$,
which proves the stated simple sufficient condition.

Finally, for a strict budget $\lambda\alpha>K$, increase $r$
slightly to $g$ and use $D_g$ and the corresponding two joins.
All strict inequalities persist by continuity, including that
for $K$. The last-piece supremum strictly decreases because
every positive maximum has $z<1/2$ and decreases strictly at
that fixed point. On a fixed finite grid a positive distance
$\eta$ from the endpoints, the first two pieces have normalized
loss bounded by $(1-\eta)g<r$ for $g$ sufficiently close.
This proves the finite-grid assertion.
\end{proof}

\section{General recovery and its limits}\label{other}
\subsection{Interval inversion in other experiments}\label{sec:universal}
Does the reduction to small grids persist when the experiment
changes? We first separate compactness from the statistical model.
A finite example then gives the exact cost of requiring one more
proposed value.

Let $J$ index records and $D$ be a compact design space. For
$z\in Z\subset[0,1]$, let $C_z(d,a,s)$ constrain a common design
$d\in D$, the vector $a\in[0,1]^J$ of probabilities of excluding
$z$, and a cost $s\ge0$. The design and one randomized interval
per record must work at all $z$. Write $V_Z$ for the infimum
feasible cost. In passing to a subset of $Z$, retain the original
constraints at the remaining points.

\begin{theorem}[Finite recovery and changing grids]\label{thm:universal}
Suppose $Z\ne\varnothing$, some cost is feasible, and for each
fixed $z$ the constraint is closed in $(d,a,s)$ for the product
topology and is preserved by increasing $s$. Then the minimum
is attained and
\[
 V_Z=\sup_{\varnothing\ne F\subset Z,\ |F|<\infty} V_F.
\]
If the graph is also closed relative to the full product with
$z\in Z$, any dense subset $Y\subset Z$ has the same feasible
costs. The supremum restricted to $1\le |F|\le k$ is also
unchanged for every $k\ge1$. Moreover, if $G_n\subset Z$ and
each $z\in Z$ admits points $t_n(z)\to z$ with $t_n(z)\in G_n$
eventually, then $V_{G_n}\to V_Z$.
\end{theorem}

\begin{proof}
A simultaneous exclusion profile on $Z$ is precisely
$a_j(z)=l_j(z)+r_j(z)\le1$ with $l_j,r_j$ nonnegative,
$l_j$ decreasing and $r_j$ increasing, allowing ties. Necessity
follows by decomposing the full profile by downward variation,
as in the interval characterization. For sufficiency extend
$l_j$ to $x\in[0,1]$ by the supremum over $z\in Z$ with $z\ge x$,
adjoining zero to the supremum. Extend $r_j$ using $z\le x$.
Replace the first extension by its minimum with one minus the
second. The extensions agree with the originals on $Z$ and
retain their monotonicities. With a common uniform variate $u$,
include $x$ when $l_j(x)<u\le1-r_j(x)$. This gives intervals
with a measurable membership graph for each record, including
when $Z$ is nonmeasurable. For arbitrary $J$ the assertion is
recordwise. For countable discrete $J$ it gives joint measurability
with the record as well.

The two arrays range over a compact product of unit intervals.
Their order and sum inequalities are closed. Adjoining the design
and restricting costs to the interval between zero and a feasible
cost gives attainment. At a fixed cost, feasibility on every finite
subset gives the finite intersection property for the closed
constraints on this product, including the pairwise order
inequalities. Apply this at the displayed supremum, using
attainment on finite sets and monotonicity in cost.

For moving grids, take a subsequence along which the optimum
costs have a limit. Evaluate the optimizing arrays at $t_n(z)$,
extending arbitrarily off the sampled set, and take a convergent
subnet of these arrays together with the designs. For each fixed
pair $x<y$, eventually $t_n(x)<t_n(y)$. Thus the order inequalities
pass to the limit. The closed graph passes the remaining constraints
to the limiting cost. This proves the lower bound $V_Z$ on all
subsequential limits. Restriction gives the opposite bound.
The same limit argument at any fixed feasible cost on $Y$
gives feasibility on $Z$, by approximating each $z$ from $Y$.
For the cardinality assertion, approximate the points of any
given $F$ by grids in $Y$ of at most $|F|$ points and apply
the argument at the common upper bound on their optima.
\end{proof}

\begin{prop}[All-alternatives comparison]\label{prop:universal-testing}
For countable discrete records, take arbitrary null laws $P_z$,
alternative laws $Q_i$ and conditional laws $H_{zh}$. At each $z$
require
\[
 P_z a=\alpha,\qquad Q_i a\ge\alpha\quad(\text{all }i),\qquad
 |H_{zh}a-\alpha|\le\delta_{zh}\quad(\text{all }h),
\]
where $Pa$ denotes expectation, $\alpha\in[0,1]$ and
$\delta_{zh}\ge0$. In addition require $Q_i b-Q_i a\le s$
for all $i$ and every test $b$ satisfying these same size,
unbiasedness and tolerance conditions at $z$.
Attainment and finite recovery hold even if there is no
uniformly most powerful test.
\end{prop}
\begin{proof}
The constant test $\alpha$ works at cost one. Each expectation
is continuous on the cube by uniform convergence, since the
summands are dominated by the individual record masses of the
given law. Arbitrary intersections preserve closedness at fixed
$z$, so Theorem~\ref{thm:universal} applies with a single design.
The closed graph for moving $z$ is an additional hypothesis.
\end{proof}

\begin{theorem}[Unbounded number of necessary nulls]\label{thm:obstruction}
For every integer $k\ge1$ there is an identifiable experiment on
$2k+4$ records with $2k+3$ ordered parameter values in $(0,1)$.
At level $1/4$ there is an unbiased uniformly most powerful test
at each null, even against all level tests. In
Proposition~\ref{prop:universal-testing}, with no conditional
constraints and all parameter values retained as alternatives,
\[
 V_Z=\frac{1}{4k(k+1)},\qquad V_F=0\quad(F\subsetneq Z).
\]
\end{theorem}
\begin{proof}
Index the values $z_i=(i+1)/(2k+4)$ by $0\le i\le2k+2$.
Use one common record $*$ and a private record $i$ for each
value. Put $b=1/2$, $e=b/k$, $w=b/(k+1)$ and
\[
 u_i(t)=b+\mathbf{1}_{\{i\text{ odd}\}}t,\qquad
 c_i=\frac{1/4}{u_i(e)}.
\]
Law $i$ puts mass $c_i$ at $*$ and $1-c_i$ at $i$.
All private masses are positive, so the laws are distinct.
At null $i$, for $0\le t\le e$, take the row
\[
 a_{i*}(t)=u_i(t),\qquad
 a_{ii}(t)=\frac{1/4-c_i u_i(t)}{1-c_i},\qquad
 a_{ij}(t)=1\quad(j\ne i).
\]
These entries lie in the unit interval, with exact size and
off-null power $1-c_j+c_j u_i(t)\ge1/4$ at $j\ne i$.
Any level test has common coordinate at most $u_i(e)$, so
$t=e$ gives a uniformly most powerful test. The loss at $t=w$
is at most $b(e-w)$ since $c_j\le b$.

For simultaneous inversion of the common coordinate, write
$m=2k+3$ on the full grid and choose any missing index $m$ on
a proper subset. Set $t=w$ in the first case and $t=e$ in the
second. At retained indices define
\[
 L_i=b-t\bigl(\lfloor i/2\rfloor-\mathbf{1}_{\{m<i\}}\bigr),
 \qquad
 U_i=t\bigl(\lceil i/2\rceil-\mathbf{1}_{\{m<i\}}\bigr).
\]
Both are nonnegative and sum to $u_i(t)$. On crossing a missing
index both integer parts increase by at least one, so $L_i$ is
decreasing and $U_i$ increasing. The private column $j$ is one
except possibly at $j$. Its decreasing part is one before $j$,
$a_{jj}(t)$ at $j$, and zero after $j$. Its increasing part
is the indicator of $i>j$. This proves the two upper bounds.

Finally consider any feasible cost $s$ on the full grid.
At even indices the common coordinate is at most $b$ by size.
At odd indices comparison with the optimum at alternative $0$
forces it to be at least $b+e-s/b$, since even the private
coordinate at $0$ cannot exceed one. Each even-to-odd step
therefore increases the increasing part of the common column
by at least $e-s/b$. At the final even index this part is at
most $b$, giving $(k+1)(e-s/b)\le b$ and hence
$s\ge b(e-w)=1/(4k(k+1))$.
\end{proof}

The number of records grows in this example. It rules out a
bound independent of the experiment. We next hold the record count fixed.

\subsection{A sharp change from two records to three}\label{sec:fixedthree}
We now fix the number of records in
Proposition~\ref{prop:universal-testing}. Throughout this subsection
the laws are distinct, the null set $Z\subseteq[0,1]$ is nonempty
and there are no conditional constraints. Even on a restricted set
of nulls $F$ the alternatives are \emph{all} laws indexed by $Z$.
The order used for intervals is the order of the reported parameter
$z$, which need not order the probabilities of a particular record.

\begin{theorem}[Three records]\label{thm:fixedthree}
For every integer $k\ge1$ there is an experiment with three records
of strictly positive probability, at level $1/8$, such that
\[
 V_F=0\quad(F\subset Z,\ |F|\le k),\qquad
 \frac{17}{12[16(k+1)]^2}<V_Z\le\frac{128}{15[16(k+1)]^2}.
\]
The set $Z\subset(0,1)$ is a finite union of disjoint open intervals.
The observation is a $\mathrm{Bin}(2,p(z))$ count, where $p$ is
one-to-one and locally affine with strictly positive slope.
\end{theorem}
\begin{proof}
Put $n=16(k+1)$, $h=1/n$ and $D=2n+2$. Use the intervals
\[
 J_i=\big((i+1/2)/D,(i+3/2)/D\big),\qquad
 i=0,\ldots,2n,\qquad Z=\bigcup_{i=0}^{2n}J_i.
\]
On even and odd intervals, respectively, set
\[
 p(z)=1/2+h(z-2),\qquad p(z)=1/2+h(z+1).
\]
The images are disjoint open intervals within $[3/8,5/8]$.
Even images lie below $1/2-h$ and odd images above $1/2+h$.

At one null write $p=p(z)$ and $a=(a_0,a_1,a_2)$ for the
rejection probabilities. Write $P_q a$ for their expectation
at binomial parameter $q$. The image contains a neighborhood of
$p$, so exact size and unbiasedness give zero derivative at $p$.
The size and derivative equations reduce to
\[
 (1-p)a_0+p a_1=\alpha=(1-p)a_1+p a_2,\qquad \alpha=1/8 .
\]
The row $a^*=(\alpha/(1-p),0,\alpha/p)$ lies in the unit cube.
Direct expansion gives
\[
 P_q a^*-\alpha=\frac{\alpha(q-p)^2}{p(1-p)},\qquad
 P_q a^*-P_q a=\frac{a_1(q-p)^2}{p(1-p)}.
\]
Thus it is the unique uniformly most powerful unbiased row.

Each nonzero column $g$ of $a^*$ satisfies
$|g-1/4|\le2h$ by the parameter bounds. On any $F$ as in the
statement use the increasing part
$r(z)=4h\,|\{x\in F:x<z\}|$ and the decreasing part $g(z)-r(z)$.
Indeed $4kh=1/4-4h$, and successive differences of $g$ are at
most $4h$. The middle column is zero. The interval
characterization gives $V_F=0$.

For the upper bound use the constant row $\alpha$. Its loss
is at most $128h^2/15$ since $|q-p|\le4h$ and
$p(1-p)\ge15/64$.

Suppose a simultaneous interval has cost $s\le17h^2/12$ on $Z$.
At each null compare with any $q$ in an interval of the other
parity. Since $|q-p|\ge2h$ and $p(1-p)\le1/4$, the power
difference formula gives $a_1\le17/192$. Consequently
\[
 H=a_0-a_2=\frac{(2p-1)(\alpha-a_1)}{p(1-p)}
\]
is at most $-7h/24$ on even intervals and at least $7h/24$
on odd ones. Write $a_j=l_j+r_j$ with $l_j$ decreasing and $r_j$
increasing, all nonnegative. The function $r_0-l_2$ is increasing,
and its increase dominates every increase of $H$ since $l_0-r_2$
is decreasing. Take the centers of the $2n+1$ intervals in order.
Each of the $n$ even-to-odd steps increases $r_0-l_2$ by at least
$7h/12$, so its total increase is at least $7/12$. Its initial value
is at least $-1/3$ since $a_2\le\alpha/p\le1/3$, and it ends below
$1/4$ since $a_0\le\alpha/(1-p)<1/4$ there. This contradiction
and attainment prove the strict lower bound.
\end{proof}

For example $k=4$ uses $161$ intervals with
$19/40<p(z)<21/40$. Every four nulls admit simultaneous optimal
inversion, while $17/76800<V_Z\le1/750$.
Disconnectedness allows a rearrangement of the binomial parameter.
The result makes no assertion about connected domains with
continuous injective binomial parameter.

\begin{theorem}[Two records]\label{thm:binary}
With two records and any level $\alpha\in[0,1]$, feasibility
at a fixed cost on every set of at most three nulls is equivalent
to feasibility on $Z$. In particular
\[
 V_Z=\sup_{F\subseteq Z,\ 1\le |F|\le3} V_F .
\]
Three cannot be replaced by two, even with strictly positive masses.
\end{theorem}
\begin{proof}
Suppose all such restrictions are feasible. At each null choose
a feasible row minimizing the absolute difference of its entries.
This is possible by compactness of the one-row feasible set.
For either record $j$, let $f(z)$ denote its chosen entry, $p(z)$
its probability and $d(z)$ the chosen entry minus the other entry.
For every feasible row the corresponding quantities satisfy
\[
 f(z)=\alpha+(1-p(z))d(z),\qquad
 (p(w)-p(z))d(z)\ge0\quad(w\in Z).
\]
Thus $f$ can exceed $\alpha$ only at the unique minimum of $p$
if attained, and fall below $\alpha$ only at the unique maximum
if attained.

For $x<y<z$ in $Z$ we claim $f(y)\le f(x)+f(z)$.
If one outer point has smaller probability than $y$, its value
is at least $\alpha$ and $f(y)\le\alpha$. Otherwise $y$ has the
smallest probability of the three. In this case any feasible
row at $y$ has nonnegative contrast and those at $x,z$ have
nonpositive contrast. Our choice minimizes the middle entry and
maximizes the outer entries among the respective feasible rows.
A simultaneous interval for this triple obeys the claimed
inequality, so the chosen entries obey it too.

To see sufficiency, take $u$ maximizing $f$ and put
\[
 L(x)=\min_{v\in Z,\ v\le x} f(v),\qquad
 R(x)=\min_{v\in Z,\ v\ge x} f(v).
\]
The range is finite. Up to and including $u$ take the decreasing
and increasing parts to be $(L,f-L)$. Indeed if $x<y\le u$ and
$f(x)>f(y)$, then $f(x)\le\alpha$ and $y$ is the sole point
below $\alpha$, so $L(x)=f(x)$. Otherwise the required order
follows from monotonicity of $L$. From $u$ onward $(f-R,R)$
works by reflection. The triple inequality gives
$f(u)\le L(u)+R(u)$, also when one minimum occurs at $u$.
Consequently the two splits join in the required order using
the first at $u$. Apply the interval characterization to both
records. The reverse direction is restriction, and attainment
on finite sets yields the value formula.

For sharpness take $Z=\{1/4,1/2,3/4\}$ and success probabilities
$1/2,1/4,3/4$ in that order, with $\alpha=1/8$.
At the first null both entries are $\alpha$. At the second
and third nulls the contrasts on success are $t$ and $-v$,
respectively, with $0\le t,v\le1/2$. The largest loss is
$\max(1/2-t,1/2-v)/2$ by comparison at the opposite extreme.
Every pair admits the optimal entries. For all three, the success
column requires
\[
 \alpha+3t/4\le\alpha+(\alpha-v/4),\qquad 3t+v\le1/2 .
\]
Hence $\min(t,v)\le1/8$, with equality at $t=v=1/8$.
The failure column also satisfies the triple inequality there,
so $V_Z=3/16$.
\end{proof}

\subsection{A fixed analytic experiment on a connected interval}
\label{sec:smooth}
Keep the comparison in Proposition~\ref{prop:universal-testing}
without conditional constraints, with all original alternatives even
on restricted sets of nulls. Write
\[
 V_k=\sup_{F\subset Z,\ 1\le |F|\le k} V_F .
\]
We give a single experiment in which no finite grid recovers the full value. We also determine the leading
constant in the resulting error.

Let $Z=(0,1)$, $\alpha=1/4$ and $0<h<1/4$. Set
\[
 p(z)=\tfrac12+h\{1-z(1-z)\}\sin\big(1/z-1/(1-z)\big),
 \qquad \rho(z)=z/4.
\]
Observe one of four records. The first three have the probabilities
of a $\mathrm{Bin}(2,p(z))$ count multiplied by $1-\rho(z)$.
The fourth has probability $\rho(z)$. These probabilities are
positive and real analytic on $Z$. The last coordinate alone gives
identifiability and strictly positive Fisher information.

\begin{theorem}\label{thm:smooth}
For this fixed experiment put $M=4\alpha h^2/(1/4-h^2)$.
Then for every integer $k\ge1$,
\[
 V_k<V_Z=M,\qquad
 \lim_{k\to\infty} k(V_Z-V_k)=4\alpha h=h .
\]
Moreover, writing $m=\lfloor(k-1)/2\rfloor$, we have
\[
                  V_k=0\quad\Longleftrightarrow\quad h\le1/(4m+2).
\]
\end{theorem}
\begin{proof}
The range of $p$ is $(1/2-h,1/2+h)$. Each value occurs arbitrarily
near both endpoints since the phase traverses infinitely many
periods there and the multiplier of the sine tends to $h$.
At a given null $z$ put $q=p(z)$ and let $Q(r)$ be the expectation
of the first three test entries under a $\mathrm{Bin}(2,r)$ count.
Write $a_3$ for the fourth entry. Exact size gives
$(1-\rho(z))Q(q)+\rho(z)a_3=\alpha$.
There are alternatives with the same $q$ and fourth mass both
larger and smaller than $\rho(z)$. Unbiasedness forces
$a_3=Q(q)=\alpha$. Thus $Q$ has a minimum at $q$, and the row is
\[
 Q(r)=\alpha+d(r-q)^2,\qquad
 (a_0,a_1,a_2)=
 (\alpha+q^2d,\ \alpha-q(1-q)d,\ \alpha+(1-q)^2d).
\]
The feasible range is exactly $0\le d\le d^*(q)=\alpha/[q(1-q)]$.
Indeed $a_1\ge0$ gives the upper bound and the extreme row has
entries $\alpha/(1-q),0,\alpha/q$ in the unit interval.
Hence the extreme row is optimal against every alternative.

For an alternative $w$ the factor in the power difference is
$(1-\rho(w))(p(w)-q)^2$. Its supremum is
$(h+|q-1/2|)^2$, since $\rho(w)\to0$ and one can approach
the farther extreme of the range along $w\downarrow0$.
The worst loss at this null is therefore
$(d^*(q)-d)(h+|q-1/2|)^2$. The constant test has worst loss $M$.

We first bound the finite-grid values from above. If a column of
length at most $k$ takes values in $[A,A+\Delta]\subset[0,1]$,
then $m\Delta\le A$ suffices for interval realization.
Indeed merge successive decreases into runs. There are at most
$m$ runs if the first step increases, and otherwise the first
run spends at most the initial value minus $A$ with at most $m$
further runs. Ties can be omitted. Apply Lemma~\ref{variation}
to a step extension with constant tails.
For each nonconstant column of the optimal rows take
\[
 A=\frac{\alpha}{1/2+h},\qquad
 \Delta=\frac{2\alpha h}{1/4-h^2}.
\]
If $m\Delta>A$, choose $2m+1$ ordered nulls alternating between
probabilities close to $1/2-h$ and $1/2+h$, starting and ending
low. Column zero then violates the variation bound. The optimum
at each null is unique, so compactness on this grid gives positive
loss. This proves the zero criterion. For all $k$, mix the optimum
at each null with the constant test, giving the optimum weight
$\theta=\min(1,\alpha/(m\Delta))$, with $\theta=1$ if $m=0$.
The nonconstant columns now have range width at most $\theta\Delta$
and minimum at least $\alpha$. Thus
\[
                         V_k\le (1-\theta)M .
\]

For the reverse estimate let $n=\lfloor k/2\rfloor$ and
$h/2<u<h$. Choose $2n$ ordered nulls with probabilities alternating
between $1/2-u$ and $1/2+u$, starting low. Let $s$ be the attained
minimum on this grid, with coefficients $d_i$. At every point,
\[
 (h+u)^2 d_i\ge M(u)-s,\qquad
 M(u)=\alpha(h+u)^2/(1/4-u^2).
\]
Column zero minus column two equals $(2q-1)d$. If
$a_j=l_j+r_j$ is the decreasing and increasing split, then every
increase of this difference is bounded by the increase of $r_0-l_2$.
Consequently, for any consecutive range $i,\ldots,j$ of pairs,
\[
 2u\sum_{\nu=i}^j(d_{2\nu-1}+d_{2\nu})
 \le a_2(2i-1)+a_0(2j)\le2 ,
\]
where the arguments on the right denote grid indices.
For large $n$ put $b=\lfloor\sqrt n\rfloor$. In the first $b$
pairs and in the last $b$ pairs one can each find a pair with
sum of coefficients at most $1/(ub)$. Use these as the first and
last pairs of the range. The right side is now at most
$2\alpha+2/(ub)$ by the row formula. Since $s\le V_k$, we obtain
\[
 \frac{4u(n-2b)}{(h+u)^2}\big(M(u)-V_k\big)
 \le 2\alpha+\frac{2}{ub}.
\]
This also holds when the difference is negative. Let $u\uparrow h$
at fixed $k$, then let $k\to\infty$. This gives $V_Z=M$ and
$\limsup k(M-V_k)\le4\alpha h$. The mixture gives the matching
lower limit $2\alpha M/\Delta=4\alpha h$ and strict inequality
for each finite $k$.
\end{proof}

If a uniform positive lower bound on the four masses is desired,
take $\rho(z)=1/4+z/4$ instead. The feasible rows are unchanged,
and every worst loss is multiplied by $3/4$ since all binomial
probabilities recur near zero. Thus both $M$ and the limiting
constant are multiplied by $3/4$. In either version the oscillations
accumulate at the ends of the parameter space.

\begin{theorem}[Analyticity beyond the endpoints]\label{thm:smoothfinite}
For each $k\ge1$ there is a four-record experiment on $(0,1)$
whose probabilities extend analytically to a neighborhood of
$[0,1]$, with strictly positive masses and strictly positive Fisher
information throughout $[0,1]$, such that at level $\alpha=1/4$
\[
              V_k<h^2/16<h^2/8<V_Z,\qquad h=1/[16(k+1)] .
\]
The laws are identifiable even on the closed interval.
\end{theorem}
\begin{proof}
Use the same four-record form. Put $n=3/h$, $N=16n$,
$\nu=1/(32N)$, $\eta=h\nu^2$, $\epsilon=\eta^2$ and take
\[
 p(z)=1/2+h\{4z-2-4z(1-z)\sin(2\pi Nz)\},\qquad
 \rho(z)=\epsilon(1+z).
\]
The range of $p$ on $(0,1)$ is $(1/2-2h,1/2+2h)$, since its
distances from the lower and upper endpoints are at least $4hz^2$
and $4h(1-z)^2$, respectively. In particular $3/8\le p\le5/8$.
The fourth probability is strictly increasing with positive
derivative. All the asserted regularity properties follow.

The previous extreme row with fourth entry $\alpha$ remains
feasible. Call it the reference row. On any $k$ points these rows
are jointly realizable by the range-width argument with $2h$ in
place of $h$. We bound the possible advantage of a competitor.
For any feasible row at $z$, set $q=p(z)$, $D=Q'(q)$,
$d=a_0-2a_1+a_2$, $\tau=a_3-\alpha$ and
$B(w)=\rho(w)/(1-\rho(w))$. By size $Q(q)=\alpha-\tau B(z)$.
At any $w$, writing $x=p(w)-q$, the power minus $\alpha$ is
\[
       (1-\rho(w))\{Dx+dx^2+\tau[B(w)-B(z)]\}.
\]
Here $|d|\le2$, $|\tau|\le1$ and $0\le B\le4\epsilon$.

We claim $|D|\le6\eta$ uniformly. For $\nu\le z\le1-\nu$
the range includes $q\pm\eta$. Use unbiasedness at both values
and $\epsilon=\eta^2$. In either end strip the derivative
$p'(z)\ge2h$, since the oscillatory contribution to $p'(z)/h$
has absolute value at most $16\pi N\nu<2$.
The power has derivative zero at the interior null, so
$Dp'(z)+\tau B'(z)=0$, with $B'(z)\le4\epsilon$.
This gives the claim also in the end strips.

The middle binomial entry is
$a_1=Q(q)+(1/2-q)D-q(1-q)d$. Its nonnegativity implies
\[
 d-d^*(q)\le\frac{4\epsilon+12h\eta}{15/64}\le5\eta .
\]
Since $|x|\le4h$, the advantage over the reference is at most
$24h\eta+80h^2\eta+4\epsilon\le33h\eta<h^2/16$,
uniformly over both parameters. This proves the bound on $V_k$.

Finally suppose the cost were at most $h^2/8$. On
$[7/16,9/16]$ there are at least $n$ successive low-high pairs
with $p(z)\le1/2-h/2$ and $p(z)\ge1/2+h/2$. Indeed the sine
traverses $2n$ full periods beginning at phase $14\pi n$, and
one may use its successive values $1,-1$. At each of these
nulls compare with the reference at an alternative of the
opposite kind, so $|x|\ge h$. Since $1-\rho(w)\ge1/2$,
\[
 d\ge d^*(q)-1/4-6\eta/h-4\epsilon/h^2>1/2 .
\]
Thus $a_0-a_2=(2q-1)d-D$ rises by at least $h-12\eta$ on each
pair. Their total increase exceeds two since $n=3/h$, contradicting
the bound from $r_0-l_2$ in the previous proof. Attainment gives
the strict lower bound.
\end{proof}

\section{What a common design costs}\label{jointdesign}
Allow the risk constraint to have slack, as in \secref{power}.
Take $0<\alpha<1$. We use $\delta=0$ unless indicated otherwise. Compare with the best
test and design for each individual null under the same budget
and risk bound. Fix one sampling rule and estimator before selecting
the null. Start by allowing a separate test for each null. Write
$V_{\rm des}$ for the least possible worst shortcoming over $z,p$
with this requirement, and $V_{\rm int}$ if the tests must also
come from one interval. Both criteria allow adaptive sampling.
Put
\[
 c=1-\alpha,\quad
 T=\clamp_{[B-1,{\bar u}]}(cB/2),\qquad U={\bar u}-\frac{{\bar u}({\bar u}-T)}B.
\]

\begin{theorem}\label{common-design}
The independent design $\pi_B(U)$ attains
\[
 V_{\rm des}=c(1-{\bar u}/B)({\bar u}-T)\le V_{\rm int}.
\]
For either criterion, the supremum of the minima over all pairs of
interior nulls is $V_{\rm des}$. In the interval problem the minimum
over the full domain exists and equals the supremum over all finite
null sets, with each restricted problem allowed its own design.
\end{theorem}
\begin{proof}
The transfer of Theorem~\ref{transport} assigns a common mass
$u=\max(w_0,q_0,q_1)$ to every adaptive design, independent of the
null and test. It preserves each separate power curve. Conversely
the independent design can use its minimax estimator for all nulls.
Thus the separate-test problem reduces by \eqref{G} and its
attainment proof to minimizing, over $B-1\le u\le {\bar u}$,
\[
 \sup_{0<z\le1/2,\ B-1\le v\le {\bar u}}\{G_z(v)-G_z(u)\}.
\]
Here the subscript indicates the null. Reflection accounts for
$z>1/2$. For every fixed $z$, the farther endpoint realizes the
largest shortcoming. Write
$G_z(v)=\min\{H_z(v),c(B-v)\}$. From \eqref{G}, $H_z$ increases
weakly, $H_z(v)/v$ decreases weakly and $H_z(v)\le(1+\alpha)v$.

Take $u=U$, which lies in $[T,{\bar u}]$. For every $v$,
$G_z(v)\le c(B-T)$, using $(1+\alpha)v$ when $v<T$ and then
$T\le cB/2$. Hence the loss against the term $c(B-U)$ is at most
$c(U-T)$. Against $H_z(U)$ only $v\ge U$ needs consideration.
Here $H_z(U)\ge (U/v)G_z(v)$, and
\[
 v(U-T)-(v-U)(B-v)=({\bar u}-v)(B+T-{\bar u}-v)\ge0 .
\]
The loss is again at most $c(U-T)$.

If $T={\bar u}$ the upper bound is zero. Otherwise ${\bar u}>cB/2$.
For $y\downarrow0$, $H_y(T)=(1+\alpha-2y)T$ eventually, so
$G_y(T)\to c(B-T)$. Also choose
\[
 z_*=\begin{cases}
 1-cB/(2{\bar u}),&\alpha\le1/2,\\
 \min\{1-cB/(2{\bar u}),{\bar u}/B\},&\alpha>1/2 .
 \end{cases}
\]
This lies in $(0,1/2]$, with $z_*\le\alpha$ in the first case.
In both cases $H_{z_*}(v)=c(B-{\bar u})v/{\bar u}$ by direct substitution.
The loss at $y,z_*$ for a common $u$ is therefore at least
\[
 \max\{c(u-T)-o(1),\ c(B-{\bar u})(1-u/{\bar u})\}.
\]
The error is independent of $u$. Without the error the two lines
meet at $U$, giving $c(U-T)$. Any two exclusion probabilities for
each record are jointly realizable by intervals, so the same pair
bound is sharp as a supremum for the restricted interval problems.

For the full interval problem take the finite stopped words as
records. A compact design parameter consists of
$(\lambda,q_0,q_1)$ and one estimate in $[0,1]$ per word.
Projection and conditional averaging of estimates can only improve
risk, and one can randomize the interval separately given the word.
Budget and risk impose closed inequalities for each $p$.
Conditional size can be imposed after multiplication by the
probability of the corresponding length. This includes vanishing
length probabilities. At each $z$ compare with every feasible
single-null design and test at every $p$. All these inequalities
are closed in the design, exclusion vector and cost, and a constant
test is feasible at cost one. Theorem~\ref{thm:universal} applies.
\end{proof}

For $B=3/2$, ${\bar u}=3/4$ and $\alpha=1/4$ the formula gives
$T=9/16$, $U=21/32$ and $V_{\rm des}=9/128$.
When ${\bar u}=B-1$, $V_{\rm des}=0$, but the interval requirement can
still have a positive cost, as in \secref{fair}. The power-preserving
transfer of individual tests alone gives no common coupling.

\begin{example}[Three nulls can cost more than every pair]\label{joint-gap}
Even with positive common-design loss, the interval inequality
in Theorem~\ref{common-design} can be strict. Take
$B=5/4$, ${\bar u}=51/100$, $\alpha=1/5$ and $\delta=0$. Then
\[
 V_{\rm des}=\frac{74}{15625},\qquad
 V_{\rm int}\ \ge\ \frac{23}{2000}\ >\ 2V_{\rm des}.
\]
In fact the three nulls $1/4,3/4,99/100$ already require
a loss of at least $659/66000>2V_{\rm des}$.

Use the original adaptive design, with starting probability $\lambda$
and continuation masses $q_0,q_1$. Write $w_z=(1-z)q_0+zq_1$ and
let $A_z,J_z$ denote the seed masses for stopping and rejecting on
the one-bit words $0,1$, as in \eqref{lin}. At $l=1/4$ and $s=3/4$
the oracle's gain over $\alpha$ at the farther endpoint is
$g=44/125$ by \eqref{G}, since $K({\bar u})=1/2$ at $l$.
For an interval of cost $R$ at these two nulls,
\[
 J_l\le\alpha\lambda+2\alpha w_l-g+R,\qquad
 A_s\le\alpha\lambda+2\alpha w_s-g+R .
\]
Indeed $J_l+E_l-\alpha\lambda\ge g-R$ while
$J_l+E_l/2\le\alpha(\lambda+w_l)$ by \eqref{lin}.
Reflection gives the second bound. Conditional size at $s$ now gives
$J_s\ge\alpha\lambda-2\alpha w_s+(g-R)/3$.
For any third null $b>s$, conditional size implies
\[
 J_b\le\alpha(\lambda-q_1)+\alpha(1-b)(\lambda-q_0)/b .
\]
The interval inequality $J_s\le J_l+J_b$ holds on the common seed
event of stopping on the word $1$, even when that event has zero
mass. Since $w_l+w_s=q_0+q_1$, \eqref{dominance} gives
\[
 \frac43(g-R)\le\alpha\{\lambda+2q_0+q_1+(1-b)/b\}
       \le\alpha\{B+2{\bar u}+(1-b)/b\}.
\]
Substitute $b=99/100$ for the finite claim and let $b\uparrow1$
for the full claim.
\end{example}

\subsection{An exact reduction for the interval criterion}\label{sec:pad}
There is a further simplification if one is interested in the
maximum over the entire parameter space. A pointwise transfer of
tests does not by itself give an interval. Here we can preserve
the interval requirement by transforming the sampling plan and the
interval together.

\begin{theorem}[Symmetrization and filling the budget]\label{thm:pad}
For the full interval problem of this section the infimum over
adaptive designs equals the minimum over the independent laws
$\pi_B(u)$ with $B-1\le u\le {\bar u}$, with the same pointwise comparator.
By Theorem~\ref{transport}, the pointwise comparator is itself
unchanged by the restriction to independent laws. An optimal rule
may use just the length, the count and randomization.
The conclusion also holds for any common tolerance $\delta\ge0$,
with that tolerance used in both problems.
\end{theorem}
\begin{proof}
Take any feasible procedure with worst loss $s$. Mix it equally
with the procedure that interchanges successes and failures,
replaces the estimate by one minus its value and reflects the
interval about $1/2$. Both obey the budget and risk bounds.
The envelope is invariant under simultaneous reflection of
$(z,p)$, by the bijection of the comparator class. Thus the mixture
still has loss at most $s$. Unbiasedness and the conditional
requirements are preserved, the latter by mixing the unnormalized
inequalities at each length. The choice of branch precedes all
observations and is the same for every proposed value.

In the mixture the two continuation masses equal $w$.
The measures of the seed events of observing the empty word,
each single word and each double word are respectively
$1-\lambda,\lambda-w,w$. Conditional on each such word the seed
has its original law restricted to that word's stopping event and
normalized, independently of $p$. Thus an independent length
with these three probabilities can reproduce the procedure:
on each observed word draw from the corresponding conditional law,
omitting zero masses. This argument uses no division by the
probability of the observed word under a particular $p$.

Set $u=\max(w,B-1)$. By Lemma~\ref{risklemma}, $u\le {\bar u}$.
The new probability $B-u$ of starting is at least $\lambda$
and the new probability $u$ of drawing twice is at least $w$.
Consequently the old and new independent lengths can be coupled
in order by one uniform quantile. Take the new length but apply
the old interval to the old prefix. Every power is preserved.
Conditional on the new length, the old length has mixing weights
independent of the data. Hence the conditional tolerances are
still satisfied. Use the minimax estimator at the new length law
from Lemma~\ref{risklemma}. Randomly permuting the observed bits
before applying the rule preserves all powers and conditional
sizes and allows dependence on the count alone. This gives the
claimed reduction.

For attainment one can start from the compact stopped-word
problem in Theorem~\ref{common-design}. The same proof works for
a tolerance, since the two inequalities for each conditional
expectation remain closed in unnormalized form. Alternatively,
the compact finite-record argument in \secref{mesh} below applies
directly to the reduced family. The converse inclusion holds
because independent sampling is permitted.
\end{proof}

The reflection step is justified for the symmetric full objective.
We do not use this reduction on arbitrary asymmetric finite sets
of proposed values. A finite program below discretizes the
already reduced problem.

\subsection{An exact joint optimum with positive design cost}

We return to Example~\ref{joint-gap}. In this calculation the
ability to choose the design separately matters. The independent
law that minimizes design loss alone is suboptimal for the
interval problem.

\begin{theorem}\label{thm:sharpdesign}
Let $B=5/4$, ${\bar u}=51/100$, $\alpha=1/5$ and $\delta=0$.
The unique optimal independent law among the full-budget
laws $\pi_B(u)$ is $\pi_B({\bar u})$. The minimum over all adaptive
sampling plans and intervals is the unique root in
$[0.01910,0.01911]$ of
\begin{equation}\label{eq:jointprice}
 \max_{t\le z\le 0.4} G_R(z)={\mathcal L}_R+\min_{0\le z\le t} J_R(z),
\end{equation}
where, writing $h=1-z$, we use
\[
\begin{split}
 x&=1/51,\quad t=25/102,\quad k=0.046,\quad
 d_R=R/[2(1-x)],\quad {\mathcal L}_R=2tR/(1-2t),\\
 F(z)&=\frac{k-z(1/4-2{\bar u}z)}h,\qquad J_R(z)=F(z)+2zd_R,\\
 T_R(z)&=\frac{2zR}{1-2z},\qquad G_R(z)=\frac{k-zT_R(z)}h.
\end{split}
\]
\end{theorem}
\begin{proof}
All terminating decimals in the proof are exact.
On the left half the oracle gain at the farther endpoint from
\eqref{G} equals
\[
 g(z)=\begin{cases}
 0.8(B-1/(2h)),&0\le z\le x,\\
 (1.2-2z){\bar u},&x\le z\le t,\\
 {\bar u}/5+(1-2z)/(8z),&t\le z\le1/2.
 \end{cases}
\]
Indeed the increasing branch in \eqref{G} meets the decreasing
one at $1/(2h)$ on the first piece. Thereafter the increasing
branch is active at ${\bar u}$, with $K({\bar u})$ changing formula at $t$.
At zero $g$ denotes the interior limit.

For $R$ in the stated bracket $J_R$ has its minimum at
$y\in(0.096,0.098)$, and $G_R$ has its maximum at
$s\in(0.246,0.247)$. To check this, use
\[
 J_R'=-1.02+2d_R+0.816/h^2,\qquad
 h^2G_R'=k-2Rz(2-3z)/(1-2z)^2 .
\]
The first increases strictly and the second decreases strictly. Both change sign
at the indicated endpoints. The difference of the two sides of
\eqref{eq:jointprice} is continuous and strictly decreasing.
For clarity, at the lower bracket endpoint evaluate
$G_R(0.2461)-{\mathcal L}_R-J_R(0.0969)>0$. At the upper endpoint,
$G_R(0.2461)-{\mathcal L}_R-J_R(0.0969)<-0.000009$.
The latter bound still gives a negative sign at the extrema,
since $|J_R'|<0.0025$ on $[0.096,0.098]$ and $|G_R'|<0.0008$
on $[0.246,0.247]$, giving an error below $0.000004$.
Thus the root exists. Fix it and write
$d=d_R$, ${\mathcal L}={\mathcal L}_R$, $m=J_R(y)$, $M=G_R(s)$.

By Theorem~\ref{thm:pad} we can restrict attention to
$\pi_B(u)$ and average a rule with its reflection at that same
law. Denote the five entries of the symmetric rule by
$A,b,C,D,E$, now multiplied by the corresponding length
probabilities. Set $\epsilon={\bar u}-u\ge0$. The size equations and
zero derivative give
\[
 hA+zb=k+0.4\epsilon,\quad h^2C+2zhD+z^2E=u/5,\quad
 b+2hD+2zE=1/4.
\]
The gain is $u/5+(1-2z)E-2hD$. Suppose the cost is at most $R$.
Using $E\le u$ at $x$ gives $D(x)\le d$. Using the gain
constraint to eliminate $E$ at $z=t,s$ gives
\[
 b(z)\le T_R(z)-2hD(z)/(1-2z).
\]
Since $D(y)\le D(x)+D(t)$ and $A(s)\le A(y)+b(t)$ by
\eqref{three} and reflection, we obtain
\[
\begin{split}
 M+\frac{0.4\epsilon}{1-s}
 &\le A(s)\le A(y)+b(t)\\
 &\le m+\frac{0.4\epsilon}{1-y}+2yD(t)+{\mathcal L}-
                \frac{2(1-t)}{1-2t}D(t).
\end{split}
\]
Here $A(y)$ was bounded using $E(y)\le {\bar u}$. As $M=m+{\mathcal L}$
and $s>y$, this forces $\epsilon=0$. A strictly smaller cost
would make the bound on $b(t)$ strict, which is impossible.

For attainment take $u={\bar u}$. Let $v>y$ be the larger root
of $F(v)=m$ and put $w=(1/4-{\mathcal L})/(2{\bar u})$. Direct substitution
gives $0.0365<m<0.0367$, $0.14<v<0.15$ and $0.22<w<0.23$.
On $0\le z\le w$ set $E={\bar u}$ and
\[
 D(z)=\begin{cases}
 \max\{d,(0.01-{\bar u}z)/h\},&0\le z\le y,\\
 (m-F(z))/(2z),&y<z<v,\\
 0,&v\le z\le w .
 \end{cases}
\]
Recover $b$ by the derivative equation. On $w\le z\le1/2$
put $D=0$, take $b={\mathcal L}$ up to $t$ and
$b=\min(k,T_R(z))$ thereafter (with $b=k$ at the center).
Set $E=(1/4-b)/(2z)$ there. Recover $A,C$ by the size
equations and reflect.

We detail the checks. The middle formula for $D$ decreases
from $d$ to zero since $F$ is strictly convex and
$F'(y)=-2d$. Thus $D$ decreases weakly from $0.01$ to zero.
Up to $y$, $b$ is the minimum of $0.23$ and
$1/4-2{\bar u}z-2hd$. Between $y$ and $v$, $A=m$ and hence
$b=m+(k-m)/z$ decreases. Thus $b$ decreases weakly to ${\mathcal L}$
at $w$, stays there to $t$ and rises to $k$.
The column $A$ first decreases to $m$ (use $(k-0.23z)/h$
on the capped piece and $J_R$ thereafter), stays there to
$v$, increases to $M$ at $s$, then decreases weakly to $k$.
Indeed $F$ increases after $v$, $(k-z{\mathcal L})/h$ increases,
and after $t$ we use $\max(k,G_R)$. At the center
$A=b=k$ and $C=E=2{\bar u}/5$. The entire decrease of the reflected
extension of $A$ is $k-m+M-{\mathcal L}=k$.

The column $E$ is nonincreasing. Up to $w$ we have
$C=({\bar u}/5-2zhD-z^2{\bar u})/h^2$. It is positive and increases
up to $0.2$, then decreases up to $w$. Indeed on the first
pieces ${\bar u}/5-{\bar u}z-hD>0$ up to $v$ and $D$ is nonincreasing.
The peak is $0.1275$. Thereafter, for $z\ge w$,
$C=({\bar u}/5-z(1/4-b)/2)/h^2$ increases, since
$2{\bar u}/5-(1+z)/8>0$ and $b$ is nondecreasing there.
The small drop from $0.2$ to $w$ is less than ${\bar u}/5$.
These checks give the required entry bounds and downward
variations for every column, including the right halves by
reflection. Lemma~\ref{variation} supplies the interval.

It remains to check loss. Up to $x$, when $b=0.23$ the
gain is $0.592$, within $0.008$ of the oracle. When $D=d$
on this stretch the loss is
$g(z)-(1.2-2z){\bar u}+2hd$, increasing up to $R$ at $x$.
On $[x,w]$ the loss is $2hD\le R$. On $[w,t]$ it is
$(1-2z)({\bar u}-(1/4-{\mathcal L})/(2z))$, increasing up to $R$ at $t$
because $1/4-{\mathcal L}>4{\bar u}t^2$. For $z\ge t$ the loss
$(1-2z)b/(2z)$ is at most $R$. Each gain is nonnegative,
so unbiasedness holds. This proves attainment and uniqueness
of the weight among the indicated laws.
\end{proof}

The same value holds if only the eight proposed values
$x,y,t,s$ and their reflections are retained. Indeed this set
is closed under reflection, so the reduction of
Theorem~\ref{thm:pad} applies on that set. The preceding lower
bound uses exactly those locations and restriction gives the
opposite bound.

\begin{cor}[Four nulls determine the optimal adaptive sampling law]
\label{cor:sharpfour}
Under Theorem~\ref{thm:sharpdesign}, the four proposed values
$x,y,s,1-t$ from its proof already give the full value $R$, even
for adaptive procedures. If a feasible procedure has loss at most
$r'$ at these four nulls against all alternatives, then
\[
 |\lambda-0.74|+({\bar u}-q_0)+({\bar u}-q_1)\le17(r'-R).
\]
In particular every optimum has the same stopped-word law as
$\pi_B({\bar u})$ and the same estimator almost surely on each stopping
event.
\end{cor}
\begin{proof}
Do not symmetrize. Put $l=\lambda-0.74$, $\Delta_0={\bar u}-q_0$, $\Delta_1={\bar u}-q_1$
and $v_z=(1-z)\Delta_0+z\Delta_1$. By \eqref{dominance}, $\Delta_0,\Delta_1\ge0$ and
$l\le\min(\Delta_0,\Delta_1)$. Use the weighted entries $A,b,C,D,E$ as in the
preceding proof, with $D$ half the sum of the two mixed weights.
For a left null write $h=1-z$. By \eqref{lin},
\[
 hA+zb=k+(l+v_z)/5,\qquad
 b+2hD+2zE=1/4+(l-v_z)/5.
\]
The endpoint gain is ${\bar u}/5-v_z/5+(1-2z)E-2hD$. Thus $E\le {\bar u}$
gives $D(x)\le d_{r'}$. For $t\le z<1/2$, eliminating $E$ gives
\[
 (1-2z)b+2hD\le2zr'+\{(1-2z)l-v_z\}/5.
\]
Use this at $s$ and also at $t$ for the reflected row from $1-t$
with $\Delta_0,\Delta_1$ interchanged. Set $D_{1-t}=D(1-t)$,
$P=2s^2/((1-s)(1-2s))$ and $e=r'-R$. Then
\begin{align*}
 A(s)&\ge M+(l+1.4\Delta_0+0.4\Delta_1)/5-Pe,\\
 A(1-t)+2yD_{1-t}&\le25r'/26+(l-0.4\Delta_0-1.4\Delta_1)/5,\\
 A(y)&\le m+(l+1.1\Delta_0+0.2\Delta_1)/5+2y(d_{r'}-d_R)+2yD_{1-t} .
\end{align*}
Indeed $(1-z)/(1-2z)\ge1.4$ and $z/(1-2z)\ge0.4$ at both
$s,t$. For the last inequality use $E(y)\le {\bar u}$,
$D(y)\le D(x)+D_{1-t}$ and
$(1+y)v_y/(1-y)\le1.1\Delta_0+0.2\Delta_1$.
By $A(s)\le A(y)+A(1-t)$ and $M=m+25R/26$,
\[
 \frac{|l|+\Delta_0+\Delta_1}{12}
 \le 0.14\Delta_0+0.32\Delta_1-0.2l
 \le (25/26+1.02y+P)e.
\]
Since $0<P\le1/3$ and $y<0.098$, the last coefficient is
positive and below $17/12$. The full-domain construction attains
the lower bound $R$.

At equality the design masses are fixed. An active prior has
$c_*>0$ because $H(B,{\bar u};1/10)>H(B,{\bar u};0)$.
By \eqref{residual} the estimator equals $M_{c_*}$ almost surely on
every stopping event. This identifies the stopped-word law and
the estimate, without identifying the seed events themselves.
\end{proof}
\begin{prop}[Four is minimal]\label{prop:sharpminimal}
In Corollary~\ref{cor:sharpfour}, the supremum of the adaptive
interval infima over all triples of proposed interior values is
strictly less than $R$, keeping all alternatives. The strict
inequality holds even with sampling fixed at $\pi_B({\bar u})$.
\end{prop}
\begin{proof}
At a fixed independent law, on three ordered nulls a column $f$
of weighted rejection probabilities is realizable precisely when
\[
             f(z_2)\le f(z_1)+f(z_3).
\]
Necessity is \eqref{three} and sufficiency follows by applying
Lemma~\ref{variation} to the normalized three values with a step
extension. In particular, convex mixtures are allowed.

Write $U$ for the attaining table in Theorem~\ref{thm:sharpdesign}.
We also use a table $V$ for the same law whose rows need only be
feasible separately. On the left half set
\[
 D_V=\max\{0,(0.01-{\bar u}z)/(1-z)\},\qquad
 E_V=\min\{{\bar u},1/(8z)\},
\]
recover $b_V,A_V,C_V$ from the equations of that theorem and
reflect for $z>1/2$. Use the constant test for the empty word.
The three pieces of $b_V$ are
$0.23$, $1/4-2{\bar u}z$ and $0$, with joins at $x,t$.
Consequently $0\le A_V\le0.092$, since $b_V$ can exceed
$k$ only for $z<1/5$, where $zb_V\le0.23/5=k$.
For $z\le t$ the numerator
$(1-z)^2 C_V$ is ${\bar u}/5-2z(1-z)D_V-z^2{\bar u}$, and for $z\ge t$
it is ${\bar u}/5-z/8$. Both are positive and at most ${\bar u}/5$
(use $D_V\le0.01$ and $t<1/4$ in the first case),
so $C_V\le4{\bar u}/5$. The gain is $0.592$ through $x$ and is the
oracle gain thereafter. This table has cost at most $0.008<R$
and its $D_V$ column has a single valley.

Consider a limiting triple $0\le z_1\le z_2\le z_3\le1$.
The entries of $U$ and their losses extend continuously to this
compact domain. For $C$ the triple inequality is always strict.
Indeed the minimum is ${\bar u}/5$, the value before the center is
strictly below $2{\bar u}/5$, and from the center onwards $C$ is
nondecreasing. The same holds for $E$ by reflection. The empty
word has a positive constant entry.
For $A$ equality is possible only when
\[
 z_1\in[y,v],\qquad z_2=s,\qquad z_3\in[1-t,1-w].
\]
To see this, on the left the minimum is $m$, the maximum $M$
occurs only at $s$, and on the right the minimum is ${\mathcal L}$,
with $m+{\mathcal L}=M$ and $m>{\mathcal L}$. On the right, $A$ first decreases and
then increases. A triple wholly there satisfies the inequality
strictly by positivity. If just the first point is on the left
and the middle one lies on the decreasing piece, its value is
at most $k<M$. On the increasing piece the last value is already
at least the middle one. The equality case for $b$ is the
reflection, so both equalities cannot occur together.

In the displayed equality case the first row has loss strictly
below $R$ since $z_1\ge y>x$ and $D(z_1)\le d$. Mix that row
slightly with the constant test. This raises $A(z_1)$ from
$m$ towards $k$ and raises $D(z_1)$ towards ${\bar u}/5$. Hence the
$D$ inequality is preserved, and all other inequalities can be
made strict while the first loss stays below $R$. For equality
in $b$ use the reflected perturbation of the last row. If neither
equality holds, use $U$ unchanged.

By continuity, on a neighborhood of the limiting triple the same
perturbation gives a uniform positive slack in every inequality
except possibly the one for $D$, and cost at most $R$.
The $D$ inequality continues to hold because only an outer entry
can have increased. Now mix all three rows with the corresponding
rows of $V$ in a common sufficiently small positive proportion.
All entries are bounded by one, and $D_V$ satisfies the triple
inequality, so the result is feasible throughout this neighborhood
for strictly ordered interior triples. Continuity of $V$ is not
needed. With mixing proportion $\eta>0$, the cost is at most
$R-\eta(R-0.008)$. A finite subcover proves the claim.
\end{proof}

\section{One null and arbitrary finite mixtures of lengths}\label{many}
The two-trial experiment has a special feature. At a fixed null
one unbiased test can maximize power at every alternative.
We now quantify the failure of this property in larger experiments.
Until the last subsection, fix $z=1/2$ and choose a positive length $L$
independently of the Bernoulli observations, with probabilities
$w_n=\PP(L=n)$ of finite support $\mathcal S$. Impose exact size $\alpha$ conditional
on each length and require unbiasedness after averaging over
lengths. There is no further restriction on the sampling law.
Assume $0<\alpha\le 2^{-\max \mathcal S}$.

Put ${\theta}=2p-1$ and define
\[
 E_n({\theta})=\frac{(1+{\theta})^n+(1-{\theta})^n}2,\qquad
 H_n({\theta})=\frac{(1+{\theta})^n-(1-{\theta})^n}{2n}.
\]
Let $m$ be any positive integer weighted median of the lengths with
weights $n w_n$. The total weight strictly to either side is at
most half the total. Write
\[
 P_0({\theta})=\alpha\sum_n w_n E_n({\theta}),\qquad
 D({\theta})=\alpha\sum_n n w_n |H_n({\theta})-H_m({\theta})|.
\]

\begin{theorem}\label{weighted}
The pointwise power envelope is $P_0({\theta})+D({\theta})$. A single test has
power $P_0({\theta})$ and minimizes maximum shortcoming simultaneously on
each reflected pair $\{{\theta},-{\theta}\}$. Its loss there is $D({\theta})$. Its
maximum loss over all alternatives is
\[
 D(1)=\alpha\sum_n n w_n
 \left|\frac{2^{n-1}}n-\frac{2^{m-1}}m\right|.
\]
A uniformly most powerful test within the specified unbiased class
exists precisely when $\mathcal S$ is a singleton or $\mathcal S\subset\{1,2\}$.
\end{theorem}
\begin{proof}
Average the test over words of a given length $n$ and success count
$k$, which are equiprobable given $(n,k)$. Write $x_{nk}$ for the
resulting rejection probability multiplied by $2^{-n}\binom nk$.
These nonnegative masses sum to $\alpha$ at each length and cannot
exceed their respective binomial masses. Conversely, division by
the binomial masses gives a test. The likelihood ratio satisfies
\[
 (1+{\theta})^k(1-{\theta})^{n-k}
 \le E_n({\theta})+(2k-n)H_n({\theta})
\]
by the arithmetic--geometric mean inequality with weights
$k/n,1-k/n$. Equality holds at both extreme counts.
Put $s_n=\sum_k (2k-n)x_{nk}$. Then $|s_n|\le n\alpha$ and
$\sum_n w_n s_n=0$ since the derivative of the overall power
vanishes at its interior minimum ${\theta}=0$. Subtracting
$H_m({\theta})\sum_n w_n s_n$ from the bound gives the claimed upper
envelope.

For $0\le {\theta}\le1$, $H_n({\theta})$ increases weakly in $n$, and each
successive difference is nondecreasing in ${\theta}$. In fact, writing
$O_n=nH_n$ and $J_n=n{\theta}E_n-O_n$, one has
\[
 E_{n+1}=E_n+{\theta}O_n,\qquad O_{n+1}=O_n+{\theta}E_n,\qquad
 J_{n+1}=J_n+(n+1){\theta}^2 O_n .
\]
Induction from $E_1=1,O_1={\theta},J_1=0$ proves nonnegativity and
monotonicity in ${\theta}$ of all three sequences, and
$H_{n+1}-H_n=J_n/[n(n+1)]$. Telescoping and oddness now give
$D({\theta})\le D(1)$.

Choose $b_n=-1$ for $n<m$ and $b_n=1$ for $n>m$. By the median
condition one can take $b_m\in[-1,1]$ so that
$\sum_n n w_n b_n=0$, including a possible gap in the support.
Place rejection masses $\alpha(1-b_n)/2$ at zero successes and
$\alpha(1+b_n)/2$ at $n$ successes. Both fit their binomial
capacities by hypothesis. Their conditional power is at least
$\alpha(1+n b_n {\theta})$, by $(1\pm {\theta})^n\ge1\pm n{\theta}$.
Thus the test is unbiased overall. It realizes the upper bound on
the entire positive half, since $b_n(H_n-H_m)=|H_n-H_m|$ there.
Reversing the signs realizes the bound on the negative half.

With all $b_n=0$ the same construction has power $P_0$. For any
competitor add the likelihood ratio bounds at ${\theta},-{\theta}$. The terms in
$H_n$ cancel, so the average power is at most $P_0({\theta})$. The larger
shortcoming on the pair is at least $D({\theta})$. Finally
$H_n(1)=2^{n-1}/n$, equal at $1,2$ and strictly increasing from
$2$ onward. This proves the classification.
\end{proof}

\begin{cor}\label{three-lengths}
If $\mathcal S\subset\{1,2,3\}$ and $0<\alpha\le1/8$, then
\[
 D({\theta})=\alpha |{\theta}|^3\min\{w_3,(w_1+2w_2)/3\}.
\]
\end{cor}
\begin{proof}
Here $H_1=H_2={\theta}$ and $H_3={\theta}+{\theta}^3/3$. The median selects the
heavier of two groups with weights $w_1+2w_2$ and $3w_3$.
\end{proof}
For example, lengths one and three with probabilities $3/4,1/4$
and $\alpha=1/8$ give $D(1)=1/32$. The best two tests for the
opposite directions differ even before any interval is required.
The comparison uses the same length law for the competitors.
It does not optimize adaptive stopping rules.

\subsection{The central null need not be the most costly}
Here we keep the last example but vary the proposed value.
The next calculation concerns only one null at a time. It
therefore also gives a lower bound for the interval problem.

\begin{theorem}\label{thm:away}
With $w_1=3/4$, $w_3=1/4$ and $\alpha=1/8$, the minimum
maximum shortcoming at $z=1/16$ under exact conditional size
is $5/144$. Two alternatives, $67/112$ and $1$, suffice.
In particular the simultaneous interval loss is at least
$5/144>1/32$.
\end{theorem}
\begin{proof}
Let $a,b$ and $c,d,e,f$ be rejection probabilities in order of
increasing count, multiplied by their respective length weights.
The power is
\[
 P(p)=a(1-p)+bp+c(1-p)^3+3dp(1-p)^2+3ep^2(1-p)+fp^3 .
\]
Conditional sizes and $P'(1/16)=0$ give
\[
\begin{split}
 a&=45d/256+3e/128+f/1280+7/80,\\
 b&=-675d/256-45e/128-3f/256+3/16,\\
 c&=-d/5-e/75-f/3375+128/3375 .
\end{split}
\]
Subtract $1/8$ from the power and divide by $(p-1/16)^2$,
using the continuous extension. The result is
\[
 \frac{368-128p}{3375}+\frac{16p-31}{5}d+
 \frac{194-224p}{75}e+\frac{3376p+419}{3375}f .
\]
Keeping $e$ fixed, take $d=0$ and $f=1/4$. This dominates
every other choice. It is feasible for every $0\le e\le1/4$,
as the first three masses satisfy their bounds at both endpoints
in $e$ and the quotient is nonnegative at all four corners in
$(p,e)$ and separately affine. The coefficient of $e$ in power is
$E(p)=(p-1/16)^2(194-224p)/75$. Its maximum $45/196$ occurs
at $67/112$ and its minimum $-45/128$ at $1$, by differentiation.
The worst loss is therefore the larger of
$(45/196)(1/4-e)$ and $(45/128)e$. Equating them gives
$e=8/81$ and the stated cost. The two alternatives give exactly
the same lower bound for any feasible row by domination.
\end{proof}
Appendix~\ref{app:three} improves the lower bound by varying $z$
while keeping the same experiment.

\section{A finite calculation with error bounds for arbitrary levels}\label{mesh}
A closed form is not needed to bound the optimum to a prescribed
accuracy. We give a finite linear programming procedure covering
independent laws of finite support, all levels and all size
tolerances. For at most one draw all powers are affine, so
unbiasedness at an interior null forces constant power and zero
loss. For variable laws below we require a common maximum length
with its probability bounded away from zero. It also handles the common design of \secref{jointdesign}.
Discretization rates for semi-infinite programs have long been studied,
for example by Still \cite{Still}. Here the variables include a
whole family of functions subject to a common interval constraint.
Correcting each grid row separately by a small amount could still
use too much downward variation. Our proof controls the total
variation of the correction.

Let $m\ge2$, $0<\alpha<1$ and $\delta\ge0$. The law $w$ of the
length is independent of the trials and ranges over a nonempty
compact polytope $\mathcal W$ of probabilities on
$\{0,\ldots,m\}$ with $w_m\ge\kappa>0$. This includes a singleton.
For a row $x=(x_{nj})_{0\le j\le n\le m}$, let $P_{n,x}(p)$ be
the expectation of $x_{nj}$ at $j\sim{\rm Bin}(n,p)$ and put
$P_x=\sum_n w_nP_{n,x}$. At each proposed value $0<z<1$ impose
\eqref{size} at all lengths of positive weight. Define $V$ by
minimizing the worst difference between the best power attainable
at each $(z,p)$ and the power of one common law and interval.
The pointwise comparator may also choose $w$ from $\mathcal W$.
Using a random ordering of the bits justifies the count reduction.

Write $d=(m+1)(m+2)/2$, $M=2m$ and
\[
 \eta=\tfrac14\min(\alpha,1-\alpha),\quad D=M^2+4dM,\quad
 K=D(1+2M/\kappa),\quad C=K+M^3/\kappa .
\]
For mesh $h=1/J$ with $J\ge1$ an integer, write
$G=\{0,h,\ldots,1\}$ and $\theta=Ch/(\eta+Ch)$.
Define a linear functional of the weighted row by
\[
 Q_x(z,p)=\int_0^1(1-s)P_x''(z+s(p-z))\,ds .
\]
Use the following finite programs.
\begin{enumerate}
\item At each $z\in G$ use $0\le x_{nj}\le1$, the conditional
tolerances, and
\[
 P_x(z)=\alpha,\qquad P_x'(z)=0,\qquad Q_x(z,p)\ge0\quad(p\in G).
\]
Include these tangent requirements also at $z=0,1$.
For each $p\in G$ maximize $P_x(p)$ under this row system and
$w\in\mathcal W$ to obtain $H_{zp}$.
\item Impose the same systems with one common $w$ and rows
$x(z)$ at the nodes. For each column impose
\begin{equation}\label{nodevar}
 \sum_{i=1}^J (x_{nj}((i-1)h)-x_{nj}(ih))_+\le x_{nj}(0).
\end{equation}
Minimize $s$ subject to $H_{zp}-P_{x(z)}(p)\le s$ on $G^2$.
Denote the answer by $L_h$.
\end{enumerate}
Use variables $w_n x_{nj}$ and multiply each conditional and
variation constraint by $w_n$. Positive parts are implemented by
nonnegative majorants. These are linear programs, including when
the law is optimized. Set unused normalized columns equal to
$\alpha$ when reading out a solution. The quotient $Q$ is a
polynomial, obtained by Taylor expansion even on the diagonal.
All program data are rational for rational input.

\begin{theorem}[Two-sided mesh bound]\label{thm:mesh}
The minimum $V$ is attained and
\[
 \boxed{\quad L_h-\theta\ \le\ V\ \le\
 L_h+2(Kh+\theta)+2Mh .\quad}
\]
In particular $V=\lim_{J\to\infty}L_{1/J}$, with a computable
error of order $1/J$ uniform over the specified polytope.
The upper estimate comes with a feasible randomized interval.
For $m=2$ the lower bound improves to $L_h$ and both optimizations
need only $p=0,1$ in the power comparisons. For $m=3$ the lower
bound also improves to $L_h$.
\end{theorem}
\begin{proof}
In the original problem the necessary conditions of equality and
zero derivative follow from the interior minimum. Taylor's formula
then gives $P_x(p)=\alpha+(p-z)^2 Q_x(z,p)$, so full unbiasedness
is equivalent to $Q_x(z,p)\ge0$ everywhere. Attainment follows
from Theorem~\ref{thm:universal}, retaining the normalized columns
and multiplying every conditional restriction by its weight.
Comparisons with every individual competitor are closed conditions
at fixed $z$. A constant rule is feasible.

For a row in the unit cube, all derivatives of order $l=1,2,3$
of any $P_{n,x}$ or $P_x$ have norm at most $M^l$. Indeed
differentiating the Bernstein basis replaces coefficients by
forward differences times the current degree. The same bounds
times the maximum absolute entry hold for signed arrays.
Consequently $Q$ is Lipschitz in each argument with constant $M^3$
when the row is fixed. A grid row therefore has $Q\ge-M^3h$
on the whole alternative interval.

A useful reference family has entries $\alpha$ except at length
$m$, where the entries are
\begin{equation}\label{safe}
 b_{mj}(z)=\alpha+\eta\left\{
 \frac{j(j-1)}{m(m-1)}-\frac{2zj}{m}+z^2\right\}.
\end{equation}
The braces are the average of $(X_i-z)(X_l-z)$ over ordered
distinct pairs in the word. The entries are between $\eta$ and
$1-\eta$, the conditional sizes are exact, and $Q_b=w_m\eta$.
Every column has total variation at most $2\eta$, so the excess
of its initial value over its downward variation is at least
$\alpha-3\eta\ge\eta$.

We first transport a single fully feasible row from $t$ to $z$
with $|z-t|\le h$, keeping $w$ fixed. At length $n$ add
$P_{n,x}(t)-P_{n,x}(z)$ to every entry. At length $m$ also subtract
$P_x'(z)(j/m-z)/w_m$. This restores the conditional expectations
at the new null and cancels the derivative. Changes have magnitude
at most $(M+M^2/\kappa)h\le Kh$. These corrections add an affine
function of $p$ to power, leaving its second derivative unchanged.
Thus at the new null $Q\ge-M^3h$. Mixing with the reference family
at weight $\theta$ restores the cube and nonnegative $Q$, because
$\theta\eta=(1-\theta)Ch$ and $C\kappa\ge M^3$.
The final power at any argument changes by at most $Kh+\theta$.
The same proof uses any smaller positive distance in place of $h$.

This transport also justifies the endpoint convention. A feasible
interval on the open domain has one-sided limits in each column
by bounded variation. Extend by those limits. All node constraints,
including \eqref{nodevar}, pass to the limits. Each endpoint
competitor satisfying the full tangent system can be approximated
from the interior by the preceding transport. Thus including these
endpoint comparisons does not increase the continuum cost.

For the lower estimate, at a node a grid competitor can be mixed
directly with \eqref{safe} at weight $\theta$ to give a fully
feasible comparator. This loses at most $\theta$ in power.
Restricting a continuum solution therefore gives $L_h\le V+\theta$.
For $m\le3$ the quotient is affine or constant in $p$, so the two
endpoints suffice for its sign and no mixing is needed. For $m=2$
the difference of powers at fixed $z$ is a multiple of $(p-z)^2$.
The maximum shortcoming, which is nonnegative when maximized over
competitors, is then captured at the endpoints.

For the upper estimate interpolate an optimizer of the second
program linearly in $z$, writing $x(z)$ for this interpolant and
$I$ for interpolation from the nodes. At every length add the
following quantity to every entry:
\[
 E_n(z)=I[t\mapsto P_{n,x(t)}(t)](z)-P_{n,x(z)}(z).
\]
At length $m$ also add $F(z)(j/m-z)/w_m$, where
\[
 F(z)=I[t\mapsto P_{x(t)}'(t)](z)-P_{x(z)}'(z)=-P_{x(z)}'(z).
\]
Primes here differentiate power in its argument with the row held
fixed. The conditional expectations are now interpolated from the
nodes, the overall size is exact and the derivative vanishes.

We bound the total variation of each correction. On a cell with
row increment $\Delta$, the second derivative along the interpolation
of the function $t\mapsto P_{n,x(t)}^{(l)}(t)$ is bounded by
$M^{l+2}+2M^{l+1}\|\Delta\|_\infty/h$, for $l=0,1$.
The analogous bound holds for the weighted power. The derivative
of a chord differs from the derivative of its function by at most
$h$ times this bound, by the mean value theorem. Each node column
has total variation at most two by \eqref{nodevar}, so
$\sum_{\rm cells}\|\Delta\|_\infty\le2d$. Summation gives
\[
 {\rm TV}(E_n)\le Dh,\qquad {\rm TV}(F)\le MDh .
\]
Both errors vanish at the nodes. The factor $j/m-z$ has norm and
variation at most one. The product variation bound gives $Kh$
for the total variation, and hence also the norm, of the entire
correction to any entry. In particular its initial value is zero.

For the interpolated row, $Q$ is within $M^3h$ of the interpolation
of the two adjacent node quotients at the same $p$. Therefore
$Q\ge-2M^3h$ everywhere, still true after the affine corrections.
Here $C\kappa\ge 2M^3$ because $K\kappa\ge 2MD$.
Mixing the corrected family with \eqref{safe} at the same weight
$\theta$ enforces the cube, unbiasedness and the variation bound.
Indeed the downward variation of each corrected column exceeds
its initial value by at most $Kh$, and the reference column has
slack at least $\eta$. Lemma~\ref{variation} gives an interval for
the resulting family. Relative to the interpolant the power change
is at most $Kh+\theta$.

Finally fix any competitor at an arbitrary $z$ and $p$.
Transport it separately to the adjacent nodes. At either node
the change costs at most $Kh+\theta$ in power. Rounding $p$ to
a grid point costs at most $2Mh$ for the difference of the two
powers. The node inequalities now apply. Averaging with the
interpolation weights, then accounting for the correction and
mixing of the interval, gives the stated upper estimate.
\end{proof}

The constants give a uniform guarantee and can be large. For one or two draws this calculation covers all
$0<q<1$, all $0<\alpha<1$ and every $\delta\ge0$. For the adaptive
problem with at most two draws take
$\mathcal W=\{\pi_B(u):B-1\le u\le\bar u\}$ and $\kappa=B-1$.
The pointwise reduction of Theorem~\ref{transport} and the
simultaneous reduction of Theorem~\ref{thm:pad} justify the two
uses of this polytope. For larger finite independent lengths the
calculation optimizes over all proposed values together, without
assuming pointwise uniformly most powerful tests.

\subsection{Uniformity up to degenerate sampling laws}\label{sec:zeroweight}
\begin{theorem}\label{thm:zeroweight}
The conclusions of Theorem~\ref{thm:mesh} hold for every nonempty
compact polytope of length distributions with no lower bound on
any mass. Use $\kappa=1$ in the constants, regardless of the
polytope. The estimates and attainment also hold for any nonempty
compact set of distributions, though optimization over that
set need no longer be linear.
\end{theorem}
\begin{proof}
Write $r=\sum_{n\ge2}w_n$. In the reference row use
\eqref{safe} at each length $n\ge2$, replacing $m$ by $n$.
Its quotient is $r\eta$. At every such length make the
slope correction $F(z)(j/n-z)/r$, with $F$ the required
change in slope. It adds $F(z)(p-z)$ to total power and
preserves every conditional expectation at $z$.
If $r=0$ omit this correction.

Lengths zero and one contribute nothing to $Q$, and their
slopes are constant in the argument of the power polynomial.
Thus the Lipschitz bounds for $Q$ acquire the factor $r$, as
does the bound $M^2h$ for the change of slope in transporting
one row. In the chord error defining $F$, the contributions of
lengths zero and one cancel identically, even as their entries
vary. Applying the same chord estimate to the other lengths
and summing gives $\TV(F)\le rMDh$. The bound for each $E_n$
is unchanged. After division by $r>0$ the change to any entry
in transport before mixing is at most $(M+M^2)h$ and the
correction in interpolation has variation at most $(1+2M)Dh$.
The quotient deficit is at most $2rM^3h$, covered by mixing at
the asserted weight. For $r=0$ the deficit and slope correction
both vanish. Each argument holds at the fixed law of the family
being corrected. The comparator and common interval may therefore
have different values of $r$, including zero. Compactness still
applies, using normalized columns also at zero mass.
\end{proof}

\subsection{An exact finite certificate at any number of draws}\label{sec:cert}
For a nonempty finite set $F\subset[0,1]$ of nulls retain
the entire interval of alternatives and the tangent convention
at the endpoints. Denote the resulting minimum by $V_F$ and set
$k=|F|$. A sign inequality means $Q_x(z,p)\ge0$.
A comparison means $P_y(p)-P_x(p)\le s$, where $y$ is one
specified feasible competitor with its own law at $z$.
We use the classical Helly theorem. The dimension counts power
coefficients after imposing size and tangency.

\begin{theorem}\label{thm:cert}
For the polytope problem of Theorem~\ref{thm:zeroweight}, at most
$k(m-1)+1$ sign and comparison inequalities in total suffice
to give exactly $V_F$. Keep all size, tangent, interval, box,
law and $s\ge0$ constraints. Each selected competitor must be
feasible against all alternatives. This gives a linear program,
with real data in general. For real algebraic input including
$F$, algebraic witnesses can be chosen and the exact value
is effectively computable.
\end{theorem}
\begin{proof}
For each null retain the $m-1$ coefficients of $Q_x(z,\cdot)$
in the power basis, padded by zeros. Before imposing any sign or
comparison inequalities the vectors form a compact convex
polytope $D$ in dimension $d=k(m-1)$. Indeed, in weighted
variables split each column into nonnegative decreasing and
increasing parts. Their sum is the weighted rejection probability
bounded by the mass. The projection to coefficients is linear.

When $V_F=0$ the empty list suffices, since a constant test meets the retained constraints. Otherwise for
$0<s_i<V_F$ increasing to $V_F$, the closed constraints at $s_i$
have empty intersection in $D$. Compactness and Helly applied
to $D$ intersected with the individual half-spaces give at most
$d+1$ of them with empty intersection. Repeat inequalities if
necessary. On a subsequence types and nulls are fixed, and the
alternatives and competitor tables converge by compactness.
The limiting competitors are feasible by closedness at fixed nulls.

If the limiting list admitted some $s<V_F$, increase $s$
slightly, keeping it below $V_F$, to make all comparisons
strict. Some allowed law has positive mass at lengths at least
two, since otherwise all tangent powers are constant. The
reference family in Theorem~\ref{thm:zeroweight} at this law
satisfies all sign inequalities strictly. Mixing in a sufficiently
small positive amount keeps the selected comparisons strict
and makes every selected sign strict. The resulting vector in
$D$ then works for the approximating lists at $s_i$ for all large
$i$, a contradiction. The full optimizer satisfies the list.

Feasibility at fixed $F$, including the universal conditions on
competitors and alternatives, is expressible over the ordered
real field. Quantifier elimination and algebraic sample points
give the last assertion, without an efficiency guarantee.
\end{proof}

\begin{cor}\label{cor:onlynull}
For the regular grid of Theorem~\ref{thm:mesh}, now with
$\kappa=1$ and unrestricted masses,
\[
 V_G\le V\le V_G+2(Kh+\theta).
\]
For $m\le3$ one further has $0\le V_G-L_h\le M^2h^2/4$.
For $m=2$ this difference is zero.
\end{cor}
\begin{proof}
The first lower bound is restriction. In the interpolation
proof use full node signs and compare at the actual alternative,
omitting both rounding errors. For $m\le3$ the sign tests at
the grid nodes are exact. The second derivative of a difference
of powers is bounded in absolute value by $2M^2$. The error of
linear interpolation between two successive alternatives is
at most $2M^2h^2/8$. Apply this to each fixed competitor before
taking the supremum. The quadratic case follows from
Theorem~\ref{thm:mesh}.
\end{proof}

In particular, along nested dyadic grids $V_G$ increases to $V$
and the displayed error gives a stopping rule. This works for
arbitrary finite mixtures, including the three-draw example of
Theorem~\ref{thm:away}. The bound on the number of inequalities
at fixed $F$ does not bound the number of nulls needed in the
original continuum problem.

\section{Conclusions and open problems}\label{consequences}
\subsection{Bounded observations}
The results extend to a bounded mean in a worst-case sense. Suppose
the observations are i.i.d.\ with arbitrary law $P$ on $[0,1]$ and
mean $p$. Impose the budget and risk requirements for all $P$, the
size constraints for every law of mean $z$, and unbiasedness for all
alternatives. Define power at $p$ to be the infimum over laws of that
mean. For the design results use the same cap of two observations.

\begin{cor}\label{bounded}
In this interpretation the power envelopes of Theorems~\ref{front}, \ref{asym} and~\ref{transport} are unchanged. For independent one-or-two sampling
the threshold and the interval costs in Sections~\ref{invert}--\ref{mix} and Appendix~\ref{endapp} are unchanged as well,
using the worst-case powers in \eqref{loss}. In fact for every feasible
test, overall power has the form $\alpha+D_z(p-z)^2$ simultaneously
for all laws, with $D_z$ independent of the law. The distribution of
$L$ can still vary between laws of the same mean at minimum risk.
\end{cor}
\begin{proof}
Restriction to Bernoulli laws gives upper bounds on power and lower
bounds on loss. In the other direction, given $Y_i$, create
$X_i=\ind_{\{U_i\le Y_i\}}$ with fresh independent uniforms. Apply the
Bernoulli stopping rule and all its decisions to these bits. Their
joint law, including the realized length, depends only on $p$, so
each constraint and each claimed performance is reproduced. This is
the Bernoulli randomization principle of Schlag
\cite[Propositions~4--5]{Schlag} applied before each decision.
This also transfers the restricted-null result when both the null
constraints and the loss are restricted as in \thmref{trim}.

To see the statement for arbitrary feasible tests, let $b(P)$
denote the rejection probability. Take laws $P,Q$ with means on
opposite sides of $z$. Under two independent draws from the mixture
$(1-t)P+tQ$, rejection probability has degree at most two in $t$.
One may generate both draws even if some are ignored. At the
interior mixing weight giving mean $z$ the polynomial has minimum
$\alpha$ by continuity and unbiasedness. Consequently
$(b(P)-\alpha)/(\E_P Y-z)^2$ agrees for $P$ and $Q$.
Comparison with the point masses at zero and one gives a common
coefficient for every nonnull law. Mixing any null law with a point
mass gives size $\alpha$ by continuity.

For the last assertion take $B=1+q$, $0<q<1$, and choose the positive
maximizer $c$ for $R_B(q)$. With independent continuation probability
$q$, use $T=(\sum_{i=1}^L Y_i+c/2)/(L+c)$. Relative to Bernoulli
observations the risk falls by exactly
\[
 \Gamma\,\E_P[Y(1-Y)],\qquad
 \Gamma=(1-q)/(1+c)^2+2q/(2+c)^2,
\]
by subtracting the variances at each length. Now continue with
probability $q-\epsilon Y_1(1-Y_1)$ for $0<\epsilon<\min(q,\Gamma)$.
Using the same uniform draw in both rules changes the length with
probability $\epsilon\E_P[Y(1-Y)]$. Squared loss lies in $[0,1]$,
so the increase is at most this probability. The budget holds,
Bernoulli laws still attain the minimax risk, and a constant test
at level $\alpha$ is feasible. For $0<p<1$, the point mass at $p$
and the Bernoulli law of mean $p$ now give different length laws.
\end{proof}

A useful distinction is the order of the choices. At one fixed null
the designer can adapt the sample-size distribution to that null.
For Bernoulli observations this freedom vanishes at minimum risk. Even then,
optimal tests for different nulls can be incompatible. If disconnected
confidence sets are allowed, the pointwise table \eqref{best} can
simply be compared with a common uniform variable at each $z$. It is
the interval requirement that creates the positive cost in
\eqref{star}. For example, at $\alpha=1/4$ the optimal interval in \eqref{tableall}
has rejection probability $6R_*$ on the one-bit record $1$ at $u=3/8$,
where the best single test would never reject on this record.

The proof of \thmref{global} only uses the interval constraint for
the one-bit record $0$ and the mixed pair. Even replacing all interval
constraints by just \eqref{three} for these two columns leaves the
optimum unchanged. This explains why optimizing the five tests
separately can understate the unavoidable loss.

\subsection{Open problems}
Two difficulties persist beyond the explicit solutions.
First, even one proposed value can have incompatible optimal
tests for different alternatives. Second, a single interval adds
constraints across proposed values. The finite programs of
\secref{mesh} take account of both effects. Their uniform constants
are conservative. In particular the general bounds need not be
practical for high-precision evaluation. The range still lacking a general explicit price at exact
conditional size is contained in $q<\sqrt5-2$,
$\alpha<\chi$, $\lambda>\Lambda(\alpha)$ and $\lambda\alpha<K$
in the notation of Theorems~\ref{thm:lowextension}
and~\ref{thm:longextension}. Indeed the first two exclusions
in \eqref{eq:lowextension} also force $u>\sqrt\alpha$ here. We also lack a single
explicit solution at all intermediate tolerances, for general
joint risk budgets and for arbitrary mixtures with more draws.
The fixed example of Theorem~\ref{thm:smooth} oscillates near
the endpoints. Theorem~\ref{thm:smoothfinite} rules out a
uniform cardinality for families analytic across the endpoints,
but it changes the experiment with the target cardinality.
The connected three-record question remains separate.

\appendix
\section{Evaluating power loss at one endpoint}\label{endapp}
This appendix retains the fair design, level $1/4$, and exact
conditional sizes. We give a finite comparison followed by the
continuum problem. In each case the tests must be unbiased at every
alternative. Here $u=3/8$ and $v=5/8$.

\subsection{A three-point comparison}
Take $Z=\{1/4,2/5,3/5\}$ and impose \eqref{size} only at these nulls.
Then
\begin{equation}\label{threevalue}
 \min_I\max_{z\in Z}\ell_z=1/144 .
\end{equation}
Indeed, from \eqref{early} and $a\le a^*+2zd$ at $1/4$,
$a(1/4)\le1/4+2\ell_{1/4}/3$. At $2/5$ use \eqref{gap} to obtain
$b(2/5)\le8\ell_{2/5}$ and hence
$a(2/5)\ge5/12-16\ell_{2/5}/3$. Reflection gives
$a(3/5)\le18\ell_{3/5}$. Thus \eqref{three} implies
$1/6\le24\max_{z\in Z}\ell_z$. An attaining table is
\[
\begin{array}{c|ccccc}
\toprule
z&a&b&c&d&e\\ \midrule
1/4&55/216&17/72&53/162&1/108&1\\
2/5&41/108&1/18&25/81&0&125/144\\
3/5&1/8&1/3&25/32&0&25/72\\
\bottomrule
\end{array}
\]
Substitution into \eqref{rebuild} and \eqref{gap} gives the three
equal losses, and $c+e\ge2d$. In each column the middle entry
does not exceed the sum of the outer entries. For a uniform variate
let the outer rejection events be initial and final subintervals of
$[0,1)$ of the two specified lengths. Choose the middle rejection event
inside their union with the required length. The convex hull of the
accepted points, empty if none, realizes that column.

\subsection{All interior nulls}
\begin{theorem}\label{endthm}
With \eqref{size} imposed at every interior null,
\[
 \min_I R_1(I)=J:=\frac{7-2\sqrt{10}}{72}
                =0.00938117610\ldots .
\]
\end{theorem}

\begin{proof}
Write $R=R_1(I)$. At $u=3/8$, $b(u)\le6R$. Since $b(z)\to\alpha$
as $z\uparrow1$ by \eqref{rows}, the interval inequality yields
$b(y)\le6R+\alpha$ for every $u<y<1$. For $1/2<y\le v=5/8$,
$b^*(y)=1/(4y)$, and \eqref{gap} gives
\[
 R\ge\frac{2y-1}{4y}\left(\frac1{4y}-\frac14-6R\right),
 \qquad R\ge H_0(y):=\frac{(2y-1)(1-y)}{4y(16y-6)}.
\]
The derivative is $-(18y^2-16y+3)/[8y^2(8y-3)^2]$.
The maximum occurs at $y_0=(8+\sqrt{10})/18$ and equals $J$.

For the upper bound define fresh constants
\[
 P=6J,\quad K=10J,\quad x=u-P/2,\quad
 j=9/20,\quad t=3/4-K/2,\quad C=\frac{\alpha-4Jj^2/(1-2j)}{1-j}.
\]
In particular $0.00938<J<0.00939$, $0.316<C<0.317$,
$0.346<x<0.347$ and $0.703<t<0.704$.
The table below specifies both halves directly. Use \eqref{rebuild} for the other entries.
\begin{equation}\label{tableend}
\begin{array}{c|cc}
\toprule
 z&b&d\\\midrule
 (0,x]&3/4-2z&0\\
 (x,u)&P&0\\
 {[u,j]}&4Jz/(1-2z)&0\\
 (j,1/2)&(\alpha-Ch)/z&0\\
 {[1/2,v]}&\alpha+P&0\\
 (v,t]&\alpha+Kh/z&0\\
 (t,1)&\alpha+Kh/z&1-t/z\\
\bottomrule
\end{array}
\end{equation}
Only the center has a jump. For $z\ge v$ we have $a=\alpha-K$,
and for $z\ge t$ we have $c=1$.

\emph{Loss.} Up to $x$ the loss vanishes. Between $x$ and $u$ it
equals $(1-2z)(z-x)/(2z)$, increasing to $J$ since $x>2u^2$.
On $[u,j]$ it equals $J$. Up to the center the next piece decreases
since $2(C-\alpha)-z(3C-2\alpha)<0$ is the numerator of the derivative
over $4z^3$. On $[1/2,v]$, $\ell_z\le J$ is precisely $H_0(z)\le J$.
For $v\le z\le t$ the loss is $(2z-1)(1-z)(t-z)/(2z^2)$.
Both $(2z-1)(t-z)$ and $(1-z)/z^2$ decrease there, since
$v>(2t+1)/4$. Finally $c=c^*=1$ for $z\ge t$, so reflection of
\eqref{early} gives
\[
 \ell_z=(1-z)^2(z-t)/z^2\le4(1-t)^3/(27t^2)<J .
\]

\emph{One-bit columns.} The column $b$ decreases from $3/4$ to $P$,
increases weakly to $\alpha+P$ with an upward jump at $1/2$, then
decreases weakly to $\alpha$. Thus $V^-_b(1)=3/4$. The first piece
of $a$ has minimum $m_0=2\sqrt3-13/4$ at $1-\sqrt3/2$, after
which $a$ increases up to $u$. On $[u,j]$ the derivative of
$a=(\alpha-4Jz^2/(1-2z))/h$ has the sign of
$\alpha(1-2z)^2-4Jz(2-3z)$, a quadratic positive at $u$ and
negative at $j$ and $1/2$. It changes sign once on $[u,j]$.
Afterwards $a$ is constant at $C$ up to the downward jump at the
center and then decreases weakly to $\alpha-K$.

The intermediate peak is less than $T_0=46/125$. Indeed
\[
 (T_0-\alpha)+(2\alpha-3T_0)z+(2T_0+4J)z^2
\]
has negative discriminant by $J>0.00938$ and positive leading
coefficient. This proves the peak bound after clearing denominators.
Since $T_0-\alpha+K<m_0$, both columns are probabilities and
$V^-_a(1)\le\alpha-m_0+T_0-(\alpha-K)<\alpha$.

\emph{Two-bit columns.} Up to $x$, $c=(1/4-z^2)/h^2$ rises from
$1/4$ to $1/3$ and returns to a value at least $1/4$.
On $[x,j]$, $b$ is nondecreasing with $b\ge P$. Differentiating gives
$ha'\le(\alpha-P)/h\le(\alpha-P)/(1-j)<0.353<3/4-T_0$.
Thus $c'=(3/4-a-ha')/(2h^2)>0$ on the smooth pieces. It continues
increasing up to $t$, including the jump, since $a$ is nonincreasing
and $d=0$. Then $c=1$. Hence $V^-_c(1)\le1/12$. Also $d$ is
nondecreasing from zero to $1-t$.

Finally $e=1$ up to $x$ and decreases on $[x,v]$, by \eqref{rebuild}.
For $v\le z\le t$ it equals
$\alpha/z-Kh/(2z^2)$ with derivative of sign
$K-(\alpha+K/2)z<0$. For $t\le z\le1$ it is
\[
 1-\frac{3/2-K}{z}+\frac{3/4-K}{z^2}.
\]
It falls to $1-(3/2-K)^2/[4(3/4-K)]>0$ and then rises to $1/4$.
Thus its downward variation is at most one. All entries lie in $[0,1]$,
and $c+e\ge2d$ since either $d=0$ or $c=1$ and $2d<0.6$.
Lemma~\ref{variation} applied column by column completes the proof.
\end{proof}

\section{Moving the null in the one-or-three draw experiment}\label{app:three}
At the null $1/16$, Theorem~\ref{thm:away} gives a lower bound
of $5/144$ on the cost of a single randomized interval. We now
vary the null and determine the best such bound on a whole band.
In this appendix $A$ and $B$ denote local coefficients.

\subsection{Two alternatives determine the value on a band}
As in Theorem~\ref{thm:away}, choose the length $L$ independently
of the observations with $w_1=3/4$ and $w_3=1/4$. At a proposed
value $z$ require conditional rejection probability
$1/8$ at each length and unconditional power at least $1/8$ at
every $p\in[0,1]$. Let $H_z(p)$ be the maximum possible power at
$p$. Write $R(z)$ for the minimum over feasible tests of
$\sup_p\{H_z(p)-P(p)\}$, where $P$ is the power of the test.
The test in this definition may depend on $z$.

\begin{theorem}\label{app:band}
For $0<z\le1/8$, put $h=1-z$ and
\[
 d_0=\frac{(1-4z)h}{1-2z},\qquad
 A=\frac{4(1-4z)^3h}{9(1-2z)^2},\qquad B=6zh .
\]
Then
\[
                 R(z)=\frac{AB}{4(A+B)} .
\]
The same value holds if the loss is measured only at
$p=z+2d_0/3$ and $p=1$. All unbiasedness constraints are retained.
\end{theorem}

\begin{proof}
Average over orders within a success count. Let $a,b$ and
$c,d,e,f$ be the rejection probabilities at successive counts,
multiplied by the mass of their length, as in Section~\ref{many}. Thus
\[
 P(p)=a(1-p)+bp+c(1-p)^3+3dp(1-p)^2+3ep^2(1-p)+fp^3 .
\]
The two size equations and $P'(z)=0$ determine
\[
 \begin{split}
 c&=(1/32-3zh^2d-3z^2he-z^3f)/h^3,\\
 b&=3/16-3h^2d-6zhe-3z^2 f,\qquad a=(3/32-zb)/h .
 \end{split}
\]
The derivative vanishes since $P$ is minimized at the interior
null. The coefficients of $d,e,f$ in $P(p)$ all contain
$(p-z)^2$. After division by this factor the three coefficients,
in order, are
\[
 \frac{3(p+z-2)}h,\quad
 \frac{3(1-2z)}{h^2}(d_0-p+z),\quad
 \frac{(1-3z+3z^2)p+z(2-6z+3z^2)}{h^3}.
\]
The first is negative and the last positive on the indicated
domain. At any fixed $e$ a dominating choice is therefore
$d=0$ and $f=1/4$, provided this choice is feasible.

For $0\le e\le1/4$ that choice gives
\[
 0<3/16-3z/2+3z^2/4\le b\le3/16,\qquad
 0<a\le3/(32h)<3/4 .
\]
We have $0<c\le 1/(32h^3)<1/4$ since
$3z^2h/4+z^3/4<1/32$. For unbiasedness it suffices to check
the endpoints because $(P(p)-1/8)/(p-z)^2$ extends to an
affine function. At $p=1$ we have $P(1)\ge1/4$.
At $p=0$ the coefficients of $e,f$ are positive, and the
constant term of $P(0)-1/8$ at $d=e=f=0$ is
$z^2(3-2z)/(32h^3)>0$.

It remains to choose $e$. Its coefficient in the power is
\[
          E(p)=\frac{3(1-2z)}{h^2}(p-z)^2(d_0-p+z).
\]
Here $0<d_0<h$ and $d_0\ge3z$, the latter following from
$1-8z+10z^2\ge0$. For $r=p-z\ge0$, the cubic
$r^2(d_0-r)$ has its maximum at $2d_0/3$.
For $-z\le r\le0$ its value is at most
$z^2(d_0+z)\le4d_0^3/27$. Thus the maximum of $E$ is $A$
and its minimum is $-B$ at $p=1$. The oracle takes $e=1/4$
for $E>0$ and $e=0$ for $E<0$. The maximum loss is precisely
$\max\{A(1/4-e),Be\}$. Equalizing the terms gives
$e=A/[4(A+B)]$ and proves both conclusions.
\end{proof}

\subsection{The strongest bound from this band}
\begin{theorem}\label{app:strong}
The maximum of $R(z)$ on $0<z\le1/8$ is attained at the unique
root $z_*$ in this band of
\[
                   40z^3+21z^2-36z+2=0 .
\]
In particular the full interval cost $V$ satisfies
\[
                V\ge R(z_*)>0.03486309>5/144 .
\]
\end{theorem}
\begin{proof}
The reciprocal of $R$ is
$9(1-2z)^2/[h(1-4z)^3]+2/(3zh)$. Its derivative is
\[
 \frac{(2z-1)(2z+1)(40z^3+21z^2-36z+2)}
 {3z^2h^2(1-4z)^4}.
\]
The cubic is strictly decreasing on the band and changes sign
between $0.05771202$ and $0.05771204$. The reciprocal therefore
has its unique minimum at $z_*$. At the rational null $28/485$,
$R=996074875698/28571043613375>0.03486309$.
Every feasible interval induces a feasible test at each null,
which proves the lower bound.
\end{proof}

The value at $1/16$ is still exactly $5/144$. We leave open
whether any single interval attains $R(z_*)$ simultaneously.

\clearpage
\section*{Verification and reproducibility}
The proofs in the paper are analytic. The directory \texttt{anc}
contains six Python programs and sample output. The programs use
Python 3.10 or later and its standard library. Run without optimization
so that all assertions execute.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
File & Scope\\
\midrule
\texttt{check\_frontier.py} & Risk, size allocation, stability and off-center designs\\
\texttt{check\_offcenter.py} & Projection and reconstruction at 2,317 vertices\\
\texttt{check\_threshold.py} & Both obstructions and the attaining rule in \eqref{good}\\
\texttt{check\_global.py} & Signs over $\mathbb Q(\sqrt6)$, variation and \eqref{threevalue}\\
\texttt{check\_levels.py} & Rational brackets for the value at 29 levels\\
\texttt{check\_endpoint.py} & Pointwise vertices and \eqref{tableend} over $\mathbb Q(\sqrt{10})$\\
\bottomrule
\end{tabular}
\end{center}
For each selected level, decimal computations propose a narrow
bracket. The lower and upper certificates are checked with rational
arithmetic. These calculations supplement the analytic proof over
the whole range of levels.

A Lean~4 development with mathlib v4.19.0 accompanies the paper.
The statement index links the numbered results in the text and
both appendices to their formal counterparts. The proofs in the
text are self-contained with respect to the formal development.

For two observations, \texttt{Both.theorem512} and
\texttt{Mixture.Scalar.theorem61\_full} include the existence of
the relevant roots, the lower bounds and attainment. The declaration
\texttt{Unequal.Low.Long.theorem614\_short} verifies the total
decrease of the first short-sample column. The result
\texttt{Sharp.Three.proposition86} gives the uniform bound for
three nulls in the common-design example.

The declaration \texttt{Mesh.Ordered.word\_count} identifies the
attainable costs for ordered samples and success counts.
For Theorem~\ref{thm:cert}, \texttt{Mesh.Pooled.certificateLP}
verifies the finite reduction. The algebraic part uses a formal
quantifier-elimination procedure. The declaration
\texttt{RCF.Coded.Direct.lengths103} covers algebraic witnesses
and the exact computation of the value from encoded inputs.
There is no efficiency guarantee. The lower bound in
Appendix~\ref{app:three} is verified for the same ordered experiment
as in Theorem~\ref{thm:away}.

The ancillary files include the sources and instructions for
reconstructing the Lean project. The checks concern the formal
statements and their stated hypotheses. Lean does not certify the
Python programs.

\section*{Use of artificial intelligence}
The author made extensive use of AI assistants from OpenAI to
develop mathematical arguments, search the literature, draft and
revise the manuscript, implement formal proofs and perform
computational checks. Automated checks cover only the statements
encoded in the corresponding files. They do not establish priority
or constitute independent peer review.


\clearpage
\begin{thebibliography}{99}
\bibitem{Ad}
K.~Adusumilli,
\href{https://doi.org/10.1086/742418}{Optimal tests following sequential experiments},
\emph{J. Polit. Econ.} \textbf{134} (2026), 2778--2823.

\bibitem{BV}
S.~Berry and K.~Viele,
\href{https://doi.org/10.6339/JDS.2008.06(1).380}{A note on hypothesis
testing with random sample sizes and its relationship to Bayes factors},
\emph{J. Data Sci.} \textbf{6} (2008), 75--87.

\bibitem{BH}
C.~R. Blyth and D.~W. Hutchinson,
\href{https://doi.org/10.1093/biomet/47.3-4.381}{Table of Neyman-shortest
unbiased confidence intervals for the binomial parameter},
\emph{Biometrika} \textbf{47} (1960), 381--391.

\bibitem{Buchheim}
C.~Buchheim,
\href{https://doi.org/10.1007/s10107-024-02162-4}{Extended formulations
for binary optimal control problems},
\emph{Math. Program.} \textbf{213} (2025), 1039--1062.

\bibitem{Cox}
D.~R. Cox,
\href{https://doi.org/10.1214/aoms/1177706618}{Some problems connected
with statistical inference},
\emph{Ann. Math. Statist.} \textbf{29} (1958), 357--372.

\bibitem{Dahl}
G.~Dahl,
\href{https://doi.org/10.1016/j.laa.2011.05.026}{Polytopes related to
interval vectors and incidence matrices},
\emph{Linear Algebra Appl.} \textbf{435} (2011), 2955--2960.

\bibitem{FGS}
C.~H.~T.~N. Felix, N.~L. Garcia, and A.~R. dos Santos Sousa,
\href{https://arxiv.org/abs/2512.23866}{A fuzzy approach for randomized
confidence intervals}, arXiv:2512.23866 (2025).

\bibitem{GM}
C.~J. Geyer and G.~D. Meeden,
\href{https://doi.org/10.1214/088342305000000340}{Fuzzy and randomized
confidence intervals and $P$-values},
\emph{Statist. Sci.} \textbf{20} (2005), 358--366.

\bibitem{He}
K.~He,
\href{https://doi.org/10.1080/01621459.1990.10474946}{An ancillarity
paradox in the estimation of multinomial probabilities},
\emph{J. Amer. Statist. Assoc.} \textbf{85} (1990), 824--828.

\bibitem{JT}
C.~Jennison and B.~W. Turnbull,
\href{https://doi.org/10.1093/biomet/93.1.1}{Adaptive and nonadaptive group sequential tests},
\emph{Biometrika} \textbf{93} (2006), 1--21.

\bibitem{JR}
A.~Jokiel-Rokita,
\href{https://doi.org/10.4064/am29-2-1}{Minimax prediction under random sample size},
\emph{Appl. Math. (Warsaw)} \textbf{29} (2002), 127--134.

\bibitem{LR}
E.~L. Lehmann and J.~P. Romano,
\href{https://doi.org/10.1007/0-387-27605-X}{\emph{Testing Statistical
Hypotheses}}, 3rd ed., Springer, New York, 2005.

\bibitem{Manaka}
Y.~Manaka, What a single minimax risk reveals about a sequential
experiment, \href{https://hexagonmath.org/pdf/2612.11781v1}{Hexagon 2612.11781v1}, 2026.

\bibitem{Medin}
S.~C. Medin, J.~Murray-Bruce, D.~Casta\~n\'on, and V.~K. Goyal,
\href{https://doi.org/10.1109/TCI.2019.2913108}{Beyond binomial and
negative binomial: Adaptation in Bernoulli parameter estimation},
\emph{IEEE Trans. Comput. Imaging} \textbf{5} (2019), 570--584.

\bibitem{Molen}
G.~Molenberghs, M.~G. Kenward, M.~Aerts, G.~Verbeke,
A.~A. Tsiatis, M.~Davidian, and D.~Rizopoulos,
\href{https://doi.org/10.1177/0962280212445801}{On random sample size,
ignorability, ancillarity, completeness, separability, and degeneracy:
Sequential trials, random sample sizes, and missing data},
\emph{Stat. Methods Med. Res.} \textbf{23} (2014), 11--41.

\bibitem{Pratt}
J.~W. Pratt,
\href{https://doi.org/10.1080/01621459.1961.10480644}{Length of
confidence intervals}, \emph{J. Amer. Statist. Assoc.}
\textbf{56} (1961), 549--567.

\bibitem{Schlag}
K.~H. Schlag,
\href{https://homepage.univie.ac.at/karl.schlag/research/statistics/MinimaxRisk.pdf}{How to attain minimax risk with applications to distribution-free
nonparametric estimation and testing}, EUI Working Paper ECO 2007/04,
European University Institute, 2007.

\bibitem{Still}
G.~J. Still,
\href{https://research.utwente.nl/en/publications/discretization-in-semi-infinite-programming-the-rate-of-approxima/}{Discretization in semi-infinite programming: The rate of approximation},
University of Twente, Memorandum 1565, 2001.

\bibitem{YMW}
Y.~Yilmaz, G.~V. Moustakides, and X.~Wang,
\href{https://doi.org/10.1137/S0040585X97T987235}{Sequential joint
detection and estimation},
\emph{Theory Probab. Appl.} \textbf{59} (2015), 452--465.
\end{thebibliography}
\end{document}